\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools,microtype}
\usepackage[width=151mm,height=235mm,headheight=14pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{fancyhdr,xcolor}
\usepackage[numbers,sort&compress]{natbib}
\definecolor{linkink}{RGB}{25,55,88}
\usepackage[colorlinks,allcolors=linkink,pdfdisplaydoctitle,bookmarksnumbered]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{doi:#1}}}
\usepackage{bookmark}
\bookmarksetup{depth=3}
\hypersetup{pdftitle={Monomial size of sum-of-squares refutations of random clique},
 pdfsubject={Proof complexity}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\dom}{dom}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Span}{span}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\sm}{\setminus}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\mB}{\mathcal B}
\newcommand{\mC}{\mathcal C}
\newcommand{\mD}{\mathcal D}
\newcommand{\mG}{\mathcal G}
\newcommand{\mX}{\mathcal X}
\newcommand{\pin}{\mathcal E}
\newcommand{\bt}{\mathbf t}
\newcommand{\bj}{\mathbf j}
\newcommand{\bd}{\mathbf d}
\newcommand{\bone}{\mathbf 1}
\newcommand{\br}{\mathbf r}
\newcommand{\bu}{\mathbf u}
\newcommand{\cK}{\mathcal K}
\newcommand{\cR}{\mathcal R}
\newcommand{\bzero}{\mathbf 0}
\newcommand{\eps}{\varepsilon}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\readmap}{\mathsf T}

\title{\vspace*{-17mm}\bfseries\LARGE Monomial size of sum-of-squares refutations\\[2pt] of random clique}
\author{}
\date{\vspace{-12mm}}
\begin{document}
\maketitle
\thispagestyle{plain}
\begin{abstract}
With high probability, every static sum-of-squares refutation of
the $K$-clique formula on a random graph has monomial size
$n^{\Omega(K)}$ if $K=O(\log_{1/p}n)$ and the edge probability
satisfies $0<p\le1/2$. This includes $p=1/2$ and
$K=\lceil10\log_2 n\rceil$. We allow dual variables, arbitrary real
coefficients and unbounded degree.

A monomial with dual variables can prescribe a different set of
vertices at every position of the clique. Given the monomials of a
putative short refutation, we construct a pseudoexpectation which is
nonnegative on squares of their linear combinations and satisfies
the required equations exactly. The construction uses a truncation by vertex cover
and two applications of the same rank estimate.
\end{abstract}

\section{The lower bound}\label{sec:lower}
Let $G$ be a $K$-partite graph with parts $V_1,\ldots,V_K$ of size
$n$. We call $i$ a \emph{position} and the vertices of $V_i$ its
\emph{labels}. Our task is to prove that no tuple in
$\mX=V_1\times\cdots\times V_K$ is a clique.

For $u\in V_i$ let $X_u$ be the indicator of $x_i=u$ on $\mX$.
Write $\bar X_u=1-X_u$ and $X_e=X_uX_v$ for $e=\{u,v\}$.
On tuples the only equations left to impose are
\[
                      X_e=0\qquad(e\text{ a cross non-edge}).
\]
Indeed, on this domain Booleanity, the equations $X_u+\bar X_u=1$
and the choice of exactly one label at each position hold identically.

A static sum-of-squares refutation is an identity on $\mX$ of the form~\cite{GV}
\begin{equation}\label{eq:sos}
              -1=\sum_j f_j^2+\sum_{e} X_e h_e ,
\end{equation}
where $e$ runs over the cross non-edges. The roots $f_j$ and multipliers
$h_e$ are real polynomials in the variables $X_u,\bar X_u$. Following
Atserias and Hakoniemi~\cite[Sec.~2.2]{AH}, we count all monomial
occurrences in the multipliers and in the roots before squaring.
We call this the \emph{monomial size}. Any polynomial
refutation with the other equations present gives such an identity
by restriction to $\mX$, with no increase in size.

\begin{theorem}\label{thm:main}
Fix $C_0\ge1$. Suppose $0<p=p(n)\le1/2$ and $K\le C_0\log_{1/p}n$.
If the cross edges are present independently with probability $p$,
then with probability $1-o(1)$ every refutation \eqref{eq:sos} has
monomial size $n^{\Omega_{C_0}(K)}$. When $K\to\infty$ the bound
holds even for the number of distinct monomials in the union of the
roots and multipliers.
\end{theorem}

The bound is of interest when the graph typically contains no
clique. For example, take $p=n^{-100/(K-1)}$ with $K\to\infty$ and
$p\le1/2$. The expected number of clique tuples is $n^{-49K}$.
In general, whenever there is no clique, one can obtain a refutation
by assigning each tuple to one of its non-edges $e$. Its indicator
is $X_e$ times the monomial on the remaining $K-2$ positions.
This gives a refutation of size at most $n^K$ and degree $K$.

Lauria and Nordstr\"om proved sum-of-squares size lower bounds for
relativized clique formulas and asked for such bounds without
relativization~\cite[p.~944]{LN}. For random graphs at suitable densities,
Atserias et al.~\cite{ABdR} proved an $n^{\Omega(K)}$ length lower
bound in regular resolution. For planted clique, sum-of-squares
degree lower bounds are known both for the exact cardinality
equation~\cite{MPW,Exact} and for a relaxation~\cite{BHKKMP}. Since
$K=O(\log n)$, the general size--degree trade-off~\cite[Corollary~2]{AH}
alone cannot give the bound of Theorem~\ref{thm:main}.

\paragraph{Dual variables.}
As in~\cite[Sec.~3.1]{DPR}, every monomial is the indicator of
a rectangle $\prod_i A_i$, possibly empty. Conversely
\begin{equation}\label{eq:rect}
                  \one_{\prod_i A_i}
                  =\prod_i\prod_{u\in V_i\sm A_i}\bar X_u.
\end{equation}
Thus a single monomial can depend substantially on every position.
For instance fix $u\in V_i$ and let $R_u$ require all other positions
to choose neighbours of $u$. If a functional $\Lambda$ respects the
non-edge equations with the relevant multipliers, then
$\Lambda(X_uR_u)=\Lambda(X_u)$. Indeed, split $X_u(1-R_u)$ according
to the first position choosing a non-neighbour. Positivity now gives
\[
         0\le\Lambda\big((R_u-X_u)^2\big)
                 =\Lambda(R_u)-\Lambda(X_u).
\]
At $p=1/2$ and $K=\lceil10\log_2 n\rceil$ the uniform probability
of $R_u$ is typically of order $n^{-10}$ for every $u$. Indeed all
the neighbourhood fractions are $1/2\pm n^{-1/3}$ with high probability.
Yet some $u\in V_i$ must have $\Lambda(X_u)\ge1/n$ if $\Lambda(1)=1$.
A monomial using only the neighbours of one vertex thus forces us to
depart substantially from the uniform law.

\paragraph{A stronger statement.}
Partition the positions into $h$ blocks of sizes differing by at most
one. A \emph{block product} is a function $\prod_B f_B(x_B)$ with
arbitrary real factors. Write $U^2=\Span\{fg:f,g\in U\}$.
\begin{theorem}[Moments for a prescribed list]\label{thm:moments}
Fix $C_0\ge1$. There are constants $h\in\N$, $c>0$ and $N_*>0$
depending only on $C_0$ such that, whenever
$0<p\le1/2$, $N=\log_{1/p}n\ge N_*$ and $N/2\le K\le C_0N$,
the following holds with probability $1-o(1)$.
For any such partition and \emph{any} list of at most $n^{cK}$ block products, let
$U$ be their span together with $1$. There exists a real linear
functional on all functions on $\mX$ with
\begin{equation}\label{eq:moments}
 \Lambda(1)=1,\qquad
 \Lambda(f^2)\ge0\quad(f\in U),\qquad
 \Lambda(X_e g)=0\quad(e\text{ a cross non-edge},\ g\in U^2).
\end{equation}
\end{theorem}
We call $\Lambda$ a pseudoexpectation on $U$. Hakoniemi~\cite{Hakoniemi}
considered pseudoexpectations for prescribed sets of monomials.
Here one may choose arbitrary block products after seeing the graph.
The order of the quantifiers is essential. A single functional working
for all lists would give zero to the indicator of each tuple on a
clique-free graph.

\begin{proof}[Proof of Theorem~\ref{thm:main} from Theorem~\ref{thm:moments}]
For $K>C_0N_*$ we have $N>N_*$. If also $K\ge N/2$, use the
distinct monomials of the roots and multipliers as the list.
Each is a block product by \eqref{eq:rect}. If there were at most
$n^{cK}$ of them, applying $\Lambda$ to \eqref{eq:sos} would
give $-1\ge0$.

If $K<N/2$, expose the vertices of a clique one part at a time.
Conditional on success so far, the probability that the next part
offers no choice is at most $\exp(-np^{K-1})\le\exp(-\sqrt n)$.
Finally, for $K\le C_0N_*$ the non-edges with nonzero multipliers
must cover all tuples. Each covers $n^{K-2}$, so at least $n^2$
multipliers occur. This proves the bound with exponent constant
$\min\{c,2/(C_0N_*)\}$.
\end{proof}

One can also count distinct monomials in the roots and in the
\emph{products} $X_e h_e$. The same bound then holds for all $K$.
Indeed a monomial $M$ from $X_e h_e$ satisfies $M=X_e M$ on tuples,
so including $M$ in the list suffices to kill it. For bounded $K$
their supports must again cover all tuples. The distinction matters.
For $K=2$ on an empty graph one can use $h_e=-1$ for every $e$.

\paragraph{Other formulations.}
For the ordinary clique formula on a graph with $n_0$ vertices,
restrict each position to its own part of size $n=\lfloor n_0/K\rfloor$.
Beame, Impagliazzo and Sabharwal~\cite[Lemma~4.5]{BIS} use this
restriction for independent sets.
For the formulation with one variable per vertex send a vertex in part
$i$ to its indicator there and unused vertices to zero. The equation
requiring $K$ chosen vertices holds identically. Both substitutions
take literal monomials to rectangles. As $K=O(\log n_0)$, the logarithms
of $n_0$ and $n$ agree up to a factor $1+o(1)$. We obtain
$n_0^{\Omega(K)}$ under the hypotheses of Theorem~\ref{thm:main}
with $n_0$ in place of $n$. For $p\ge1/2$ the lower bound for
$K=O(\log_2 n)$ follows by adding edges to a graph of density $1/2$.
Any identity for the denser graph still works for the sparser one.

The bound also allows individual literal and clause inequalities
in the usual sum-of-squares rule. On tuples, a square multiplied
by a rectangle indicator $R$ equals $(Rf)^2$ if its root was $f$.
The at-least-one and at-most-one inequalities at each position
give zero or such an indicator. For the cross non-edge inequality use
\[
           (1-X_u-X_v)f^2=((1-X_u-X_v)f)^2-2X_e f^2.
\]
This gives \eqref{eq:sos} with size polynomial in $Kn$ and the
original size. Equivalently, in \eqref{eq:moments} one need only
include the root monomials and their products with the relevant
indicators. The loss is absorbed for large $K$. In the bounded case
the non-edge axioms used must again cover the tuples.

\subsection{Proof overview}
We use the block formulation and the idea of pruning against a
given refutation from Pang~\cite{Resolution}. In a
resolution argument one asks which labels a product can force and
which outside labels leave it with many possible completions. For
squares one has to ask the same questions of an entire linear space.
Two nearly equal products can have a difference supported on a
single tuple. A small error for each pair of products separately
would give no control on the square of this difference.

Building on the pseudocalibration method of Barak et al.~\cite{BHKKMP},
de Rezende, Potechin and Risse~\cite{DPR} truncated the clique expansion
by vertex cover. Their Sherali--Adams bound for polynomially bounded
coefficients allows small errors in the non-edge equations and in
nonnegativity on rectangles. Here the non-edge equations must hold
exactly, as must the cardinality equation in Pang's degree
bound~\cite{Exact}. We adapt the cutoff to the positions already
read and correct the moments on the prescribed span.

\paragraph{A two-dimensional example.}
Consider again the vertex $u$ and its neighbours. Write
$F_0=X_u$ and $F_1=X_uR_u$. These are two representations
of the same event on a clique. The second representation
records the choice of $u$ and tests its edges. We will call
this operation \emph{reading} the position of $u$.

Suppose a candidate functional takes values $a,b$ on $F_0,F_1$.
Since $F_0F_1=F_1$ and $F_i^2=F_i$, its matrix of pairings is
\[
                       \begin{pmatrix}a&b\\b&b\end{pmatrix}.
\]
We might know that $a,b$ are positive and extremely close.
If $a<b$, the square of $F_0-F_1$ still has negative value.
If $a>b$, both eigenvalues are positive, but the equations
fail. Indeed we can multiply the non-edge equations by arbitrary
real multiples of the products in the expansion of $F_0-F_1$.
We need $a=b$ exactly. Once we have this equality the two columns
agree, so retaining just one large positive eigenvalue suffices.

\paragraph{Two uses of the rank lemma.}

We give each test several representations, according to which
positions have been read. The equations saying that these
representations agree define a space $\mC$. We prove two facts about
the matrix of truncated pairings. It has at least $\dim\mC$ positive
eigenvalues above a gap, and its columns are close to $\mC$.

It is tempting to project the matrix onto $\mC$ on both sides.
In the example, include $1$ as a third test and average the
$F_0,F_1$ rows and then their columns. The entry for $1\cdot F_0$
is now $(a+b)/2$, while that for $F_0^2$ is $(a+3b)/4$.
These represent the same function.

We apply the rank lemma again with a smaller error on a longer list
containing all the products in the matrix. We project just the column
of the constant function onto the new space of agreements. Its values
on products define a new matrix on the original list.

The agreements on the longer list have two consequences. First,
they impose the non-edge equations. Second, every column of the
new matrix belongs to the original $\mC$. Thus its rank is at
most $\dim\mC$. The perturbation is small enough to retain all
the large positive eigenvalues from the first application. This
leaves no room for a negative one.

\paragraph{What the rank estimate has to do.}
Suppose for the moment that every block factor of a test has
small norm on every row, even after taking linear combinations
of the tests. Then one can hope to control the effect of the
edges between blocks by cancellation. The assumption fails as
soon as, for example, a test specifies one vertex. To allow a
large norm on a few positions we give each block a set of
positions whose labels are recorded. These positions are its
\emph{tag}. Once we have recorded the labels, we require all
the edges from them to the other blocks.

There are two problems with this proposal. First, the edges
from the recorded labels change the space of possible completions
in a block. This can make another label almost forced. We will
construct spaces indexed both by the tag and by the exterior
labels already recorded. A bound on a weighted sum of dimensions
lets us discard a small set of assignments so that this process
can use only a small fraction of the positions. This is where
the size of the proposed refutation matters.

Second, a vector can have several representations even at one
fixed tag. We give each block a list of maps into its space of
vectors. The maps have small norm after specifying labels off the
tag, and every vector has a representation by coefficients of
controlled norm. Each block then has a Gram matrix on the list
of coefficients. To multiply these matrices we replace the
description of one block at a time, testing its edges to the
labels currently recorded in the other blocks. The order appears
to matter. One of our main estimates says that the products in
all orders are close to the same matrix of truncated pairings.
This allows us to count the large singular values by examining
one block at a time.

\paragraph{Counting signs.}
The preceding argument counts singular values. To see why
the corresponding eigenvalues are positive, consider first
the case when each recorded label stays fixed and every other
label is absent. The matrix then splits into blocks of rank at
most one, one per tuple of recorded labels. Each passing tuple
contributes one positive eigenvalue. In this case we can also
count $\dim\mC$ directly.

We construct a connected family of spaces from this system to the
given tests. Throughout the family the spectrum avoids an interval
around each of two thresholds, one positive and one negative.
To count the exact equations at the other end, we approximate
the spaces by ones with a common basis
at each exterior assignment. In these bases the count is again the
one for fixed labels. Passing to the limit can only increase
the dimension of the space of agreements. The singular value
bound shows that there is no increase.

\clearpage
\pdfbookmark[1]{Guide to the proof}{guide}
\phantomsection\label{sec:guide}
\markboth{Guide to the proof}{}
\begin{center}
\small
\newcommand{\entry}[2]{\noindent
 \hyperref[#1]{\textbf{\makebox[2.1em][l]{\ref*{#1}}#2}\dotfill
                 \makebox[2em][r]{\pageref*{#1}}}\par}
\newcommand{\detail}[2]{\noindent\hspace*{2.1em}\hyperref[#1]{%
 \makebox[2.75em][l]{\ref*{#1}}#2\dotfill
                 \makebox[2em][r]{\pageref*{#1}}}\par}
\begin{minipage}{.97\linewidth}
\noindent
Sections~\ref{sec:reading} and~\ref{sec:rank} give the truncation and
deduce the lower bound from the rank lemma. Section~\ref{sec:boundary}
bounds the truncation error. Sections~\ref{sec:localinput}--\ref{sec:arrgap}
prove the rank lemma using the comparison of Gram products and the
construction of the local spaces in the appendices.\par\medskip
\setlength{\parskip}{.35pt}
\noindent\textsc{The lower bound}\hfill\textit{Page}\par\smallskip
\entry{sec:lower}{The theorem for monomials and for block products}
\entry{sec:reading}{Reading positions and truncating the clique density}
\entry{sec:rank}{Two applications of the rank lemma}
\entry{sec:boundary}{The error at the boundary of the truncation}
\entry{sec:localinput}{Subspaces and columns for a single block}
\entry{sec:arrprune}{A common exclusion list and the reference law}
\entry{sec:arrgap}{Counting singular values, signs and exact agreements}
\detail{sec:apsizes}{Charges, widths and type counts}
\detail{sec:ag0}{The spaces at a reading}
\detail{sec:apwm}{Approximate consistency}
\detail{sec:ag1}{The observations and their corrections}
\detail{sec:ag2}{One Gram matrix per block}
\detail{sec:ag3}{Removing earlier levels}
\detail{sec:ag4}{What consistency implies for the observations}
\detail{sec:apsigns}{The sign count and the exact kernel}
\medskip\noindent\textsc{Estimates and constructions}\par\smallskip
\entry{ang:section}{Comparing products of local tests}
\detail{ang:statement}{The two estimates}
\detail{ang:signs}{An estimate for sign products}
\detail{ang:inverse}{Correcting a link with a positive matrix}
\detail{ang:tests}{Cancellation for a row of operators}
\detail{ang:conditional}{Averaging over internal prescriptions}
\detail{ang:weights}{Keeping the clique weights}
\detail{ang:layout}{Selecting labels to average}
\detail{ang:sum}{Summing the assignments}
\detail{ang:public}{Putting back the excluded assignments}
\detail{ang:application}{Application to the product of Gram matrices}
\entry{app:incidence}{A weighted Gram estimate}
\detail{wi:two}{The pairing of earlier columns}
\detail{wi:cross}{Links across two lists}
\detail{wi:mix}{The sum over intermediate assignments}
\detail{wi:pairproof}{Applying the estimate in both directions}
\entry{sec:localconstruction}{Constructing the local spaces}
\detail{sec:prices}{Levels and prices}
\detail{sec:births}{The subspaces and their private coordinates}
\detail{sec:contact}{Signs and matrix equations}
\detail{sec:first}{The first retained step}
\detail{if:frame}{Representations with bounded coefficients}
\detail{if:pressure}{The row estimates and inclusion of the given tests}
\detail{sec:detectors}{Excluding fixed points}
\detail{sec:budget}{Counting dimensions and bounding the lost mass}
\detail{sec:birth-continuation}{Continuation and passage to the limit}
\detail{if:corrected}{The final columns and their corrections}
\entry{app:parity}{The parity lemma for rational parametrizations}
\smallskip
\noindent\hyperref[sec:notation]{\textbf{Index of notation}\dotfill
        \makebox[2em][r]{\pageref*{sec:notation}}}\par
\noindent\hyperref[sec:references]{\textbf{References}\dotfill
        \makebox[2em][r]{\pageref*{sec:references}}}\par
\end{minipage}
\end{center}
\clearpage

\section{Reading a set of positions}\label{sec:reading}

\paragraph{The graph.}
We prove Theorem~\ref{thm:moments} deterministically from
\eqref{eq:site} for $N=\log_{1/p}n\to\infty$ and $N/2\le K\le C_0N$.
This gives a uniform threshold $N_*$ since otherwise there would
be counterexamples with $N\to\infty$. Put $P=1/p=n^{o(1)}$.
For labels in different parts let
\[
       \chi_{uv}=\frac{\one_{\{u\sim v\}}}{p}=1+\xi_{uv},
       \qquad \xi_{uv}=\kappa\eta_{uv},\qquad
       \kappa=p^{-1}-1 .
\]
Thus $|\eta|\le1$. We require that for every list $Z$ of at
most $16K$ labels outside $V_i$ with some label occurring exactly once,
\begin{equation}\label{eq:site}
       \left|\frac1n\sum_{v\in V_i}\prod_{u\in Z}\eta_{uv}\right|
                            \le n^{-.4}.
\end{equation}
Indeed the $n$ summands are independent, bounded by one in absolute
value and of mean zero. The probability of any failure is at most
$2K(1+Kn)^{16K}\exp(-n^{.2}/2)=o(1)$ by Hoeffding's inequality.
All choices below may depend on the resulting graph.

For $j\le .01N$ distinct labels the mean of the product of the $j$
factors $\chi$ is $1\pm n^{-.39}$. Expand the product and use
\eqref{eq:site}, observing that the sum of the absolute coefficients
is $p^{-j}$. We will often average a product of edge factors by
removing positions one at a time. If at the time of removal each has
at most $.01N$ remaining neighbours, the accumulated multiplicative
error is $1\pm n^{-.38}$.

\paragraph{Labels and rows.}
An assignment $z$ specifies labels at a set $\dom z$ of positions,
and $|z|=|\dom z|$. Write $z\subseteq y$ for extension and $D_z$
for the diagonal
projection keeping the rows extending $z$. A subscript may stand for
a domain or for its assignment when this is clear. Addition of
assignments means compatible union.

Fix the partition into $h$ blocks. Write $k$ for the largest block
size. We choose $h$ large enough that $k<.001N$. Initially a row of
a block is an assignment on it forming a clique. We give such rows the
uniform probability law. Later we allow rows with some labels missing,
and several rows with the same labels. A \emph{clique law} on a block
chooses a subset of its positions according to any distribution and
then a uniform clique on that subset, with arbitrary splitting of mass
among copies. A product of such laws is again called a clique law.
We may add unused copies to complete a law. The preceding averaging
argument shows that a prescribed assignment on $t$ positions in a
block has probability at most
\begin{equation}\label{eq:cliquelaw}
                  2 n^{-t}p^{-\binom t2}.
\end{equation}
Use the normalization of the clique count on the chosen subset,
then remove all its unprescribed positions. We put $\chi=1$ and
$\xi=\eta=0$ at a pair with a missing endpoint. A prescribed label
must always be present.

\paragraph{Exclusions.}
A list $\mB$ of nonempty assignments will be discarded in the course
of the proof. We say a row contains an exclusion if it extends a
member of $\mB$. At a set $Y$ of positions, let $A_Y$ indicate that
no exclusion occurs on $Y\cup B$ for any block $B$. In particular
$A_\varnothing$ tests exclusions within single blocks. At fixed labels
on $Y$ these tests are separate in the blocks.

Let $E$ be the set of pairs of positions in different blocks. We write
$\chi_F,\xi_F,\eta_F$ for the corresponding products on $F\subseteq E$,
and $\partial Y$ for all pairs in $E$ with at least one endpoint in
$Y$. To \emph{read} the positions of $Y$ means to use the weight
\begin{equation}\label{eq:links}
                         L_Y=A_Y\chi_{\partial Y}.
\end{equation}
For example reading a single position tests all its neighbours outside
its block. Reading two positions tests their common pair just once.

\subsection{A truncated density}

Let $\tau_R(H)$ be the minimum size of a vertex cover of $H$ that
contains $R$. Thus $\tau_R(H)=|R|+\tau(H-R)$, with $H-R$ the induced
graph off $R$. Write
\[
       d_R=\sum_{Z\subseteq R}(-1)^{|R\sm Z|}A_Z.
\]
There is a formal expansion
\[
              A_{[K]}\chi_E=\sum_{R\subseteq[K],\,H\subseteq E}d_R\xi_H .
\]
On a clique-free graph its left hand side vanishes on all full rows.
We keep the terms that can be accounted for by reading fewer than $s$
positions. More generally, if we have already read $I$, put
\begin{equation}\label{eq:trunc}
    \mD_s[I]=\sum_{\tau_{R\cup I}(H)<s} d_R\xi_H,
          \qquad \mD_s=\mD_s[\varnothing].
\end{equation}
For singleton blocks and no exclusions, the uniform average of
$\mD_s$ times a rectangle indicator is precisely the measure
of that rectangle in~\cite[Eq.~(3.8)]{DPR} with $d=s-1$.
For instance $\mD_2$ contains all
nonempty stars, each counted once, in addition to the constant.

The next identity writes the truncation using ordinary reads and
graphs of small maximum degree. In particular $\mD_s[I]$ vanishes
wherever $L_I=0$.
\begin{lemma}\label{lem:read}
For $|I|<s$,
\begin{align}
 \mD_s[I]&=\sum_{Y\supseteq I,\,|Y|<s} L_Y K_Y,
 & K_Y&=\sum_{F\subseteq E-Y}c_Y(F)\xi_F, \label{eq:read}\\
 c_Y(F)&=\sum_{Z\subseteq[K]\sm Y}(-1)^{|Z|}
                      \one_{\{\tau_Z(F)<s-|Y|\}}. \notag
\end{align}
The coefficients have absolute value at most
$N_s=\sum_{r<s}\binom Kr$, and vanish unless both the cover number
and the maximum degree of $F$ are less than $s-|Y|$. Moreover
$\sum_{Y\supseteq I} c_Y(\varnothing)=1$, with terms at $|Y|\ge s$
understood to be zero.
\end{lemma}
\begin{proof}
Compute the coefficient of $A_Y\xi_H$ in \eqref{eq:trunc}. If
$i\in I\sm Y$, the terms with and without $i$ in $R$ cancel.
Otherwise the coefficient is $c_Y(H-Y)$, independently of every edge
meeting $Y$. Summing over these edges gives $\chi_{\partial Y}$.

There are at most $N_s$ contributing sets $Z$. Each has to lie in a
cover of $F$ of size less than $s-|Y|$. A vertex of degree at least
$s-|Y|$ lies in every such cover, so toggling it in $Z$ gives
cancellation again. The last assertion follows by putting all $A_Y=1$
and all $\xi_e=0$.
\end{proof}

\paragraph{Cost of exclusions.}
Fix a sufficiently small reciprocal power of two $\sigma$, depending
only on $C_0$, and put
\[
 h=\sigma^{-200},\qquad s=\lfloor\sigma^{20}N\rfloor,\qquad
 \zeta=2\cdot10^{-12}\sigma,\qquad b=\sigma+8\zeta .
\]
All assertions are for sufficiently large $N$ at this fixed choice.
Call an exclusion list \emph{admissible} if, on any fixed domain
with all but $u>0$ labels specified, it contains at most
$2n^{(1-b)u}$ completions. Its cost is
\begin{equation}\label{eq:cost}
                \sum_{z\in\mB} n^{(-1+b)|z|}.
\end{equation}
Under any clique law this bounds the probability of seeing an exclusion,
by \eqref{eq:cliquelaw} and $k\le 2C_0N/h$. We will use at most two
lists, each satisfying the completion bound with constant one.

\subsection{How much truncation costs}

We identify functions with column vectors in counting measure.
In particular $\sqrt\mu$ is a unit vector for a probability law $\mu$.
We use $\|\cdot\|$ for the Euclidean norm and its operator norm. For
one block let $D_{T,z}^{=}$ restrict to rows with \emph{exactly} the
positions $T$ present, with labels $z$ there.

\begin{lemma}[Boundary estimate]\label{lem:boundary}
Suppose $\mB$ is admissible. Let $U=\bigotimes_B U_B$ and
$V=\bigotimes_B V_B$ be two product maps into the rows. Suppose for
each block and each assignment $z$ on $T\subseteq B$,
\begin{equation}\label{eq:rowse}
 \max\big\{\|D_{T,z}^{=} U_B\|^2,\|D_{T,z}^{=} V_B\|^2\big\}
 \le \Lambda_B n^{-|T|}\prod_{i<j\in T}\chi_{z_i z_j}.
\end{equation}
For $\sigma^{800}N\le r\le s$ and $|I|\le r/4$, each of the differences
\[
            \Delta=\mD_r-\mD_r[I]\quad\text{or}\quad
            \Delta=\mD_r-\mD_{r-1}
\]
satisfies
\begin{equation}\label{eq:boundary}
               \|U^*\Delta V\|\le n^{-\sigma^4 r}\prod_B\Lambda_B .
\end{equation}
If only full rows occur, the same estimate holds down to $r=2$.
\end{lemma}

Here and below $\mD_r$ acting on vectors is diagonal. The result also
holds if a block multiplier of absolute value at most one is inserted
in each block, by absorbing it into $V$. We prove the lemma in
Section~\ref{sec:boundary}. There are two reasons for a term to be on
the boundary. Many positions can be needed by the changes in the
exclusions, in which case we use their conditional rarity. Otherwise
the edge set has a large matching, and we use \eqref{eq:site} across
a suitable cut.

For a first application, take the product $\mu$ of the uniform
clique laws on the full blocks and a block product $0\le w\le1$
of factors in $[0,1]$. If $\mu\{w<1\}=o(1)$ and the list costs $o(1)$,
then
\begin{equation}\label{eq:normal}
             \sum_x \mD_s(x) w(x)\mu(x)=1+o(1).
\end{equation}
Indeed take $U=V=\sqrt{w\mu}$, for which \eqref{eq:rowse} holds with
$\Lambda_B=1+o(1)$ by the clique normalization. Sum
\eqref{eq:boundary} down to $\mD_1=A_\varnothing$. The accumulated
error is $o(1)$ by a geometric sum.

\section{From a spectral estimate to exact moments}\label{sec:rank}

If we read $a$ and wish to read $d\supseteq a$, we multiply by
the square root of all new factors. More precisely, put
\[
 J_{ad}=A_d\sqrt{\chi_{\partial d\sm\partial a}},
 \qquad \readmap_a v=\one_{\{L_a>0\}}L_a^{-1/2}v ,
\]
with division by zero interpreted as zero. Then $J_{df}J_{ad}=J_{af}$
for $a\subseteq d\subseteq f$. For $v$ supported where $L_a>0$,
\begin{equation}\label{eq:pull}
                \readmap_dJ_{ad}v=\one_{\{L_d>0\}} \readmap_a v .
\end{equation}
The two sides of an equation identifying $v$ and $J_{ad}v$ therefore
represent the same function wherever the new tests pass.

\paragraph{Arrays.}
Use real spaces $H_a$ of vectors on the rows, supported where the
labels on $a$ are present and $L_a>0$. We allow the same vector at
two different sets. Put
\[
 H=\bigoplus_a H_a,\qquad \readmap v=\sum_a \readmap_a v_a .
\]
For $a\subseteq d$ let $P_{ad}$ be an orthogonal projection onto a
subspace of $H_a$ whose vectors have the labels on $d$ present and
are taken by $J_{ad}$ into $H_d$. Take $P_{aa}$ to be the projection
onto $H_a$. An array $x\in H$ is \emph{consistent} if
\begin{equation}\label{eq:cons}
       \ip{x_a}{v}=\ip{x_d}{J_{ad}v}
          \qquad (a\subsetneq d,\ v\in\im P_{ad}).
\end{equation}
Denote this space by $\mC$. Its orthogonal complement is spanned
by the differences $e_a v-e_dJ_{ad}v$, where $e_a$ denotes insertion
into the $a$ summand.

Consider the symmetric matrix $M$ on $H$ given by
\begin{equation}\label{eq:matrix}
         \ip{v}{Mu}=\sum_{a,d}
          \ip{\readmap_a v_a}{\mD_s[a\cup d]\readmap_d u_d}.
\end{equation}
Both sets have to be read in a pairing. By Lemma~\ref{lem:read}
this has a useful second expression,
\begin{equation}\label{eq:lifts}
      \ip{v}{Mv}=\sum_{|Y|<s}
          \left\langle\sum_{a\subseteq Y}J_{aY}v_a,\,
                   K_Y\sum_{a\subseteq Y}J_{aY}v_a\right\rangle .
\end{equation}
Indeed $\sqrt{L_Y}\readmap_a v_a=J_{aY}v_a$. In \eqref{eq:lifts} we sum over
all row labels at $Y$, including the possibility that a new label
is missing.

\paragraph{Two applications.}
There are three size parameters. The number of input products
will be bounded in terms of $D$. At the empty set we will be
allowed to read any $A_*$ further positions of those products.
Finally $m$ will bound the number of positions in any nonzero
summand. Keep the same partition and the same $s$ in both rows
of the table and use integer parts for lengths.
\begin{equation}\label{eq:scales}
\begin{array}{c|ccc}
 &\text{input budget }D&\text{extra positions }A_*&\text{width }m\\[2pt]\hline
 1&\sigma^{3500}N&0&\sigma^{1100}N\\
 2&\sigma^{350}N&2m_1&\sigma^{100}N
\end{array}
\end{equation}
Use subscripts for the two choices. The inequalities that matter here
are $hD_1\ll m_1\ll D_2$, $hD_2\ll m_2\ll s$. The notation
$u\ll v$ means that the ratio can be made arbitrarily small by
decreasing $\sigma$.

\begin{lemma}[Rank lemma]\label{lem:rank}
Let $\mu$ be a clique law. Give at most $n^{D/1000}$ block products
of vectors on its rows, with span $V$. An earlier list of exclusions
with completion bound $n^{(1-b)u}$ may also be given. One can
adjoin rows to each block and construct an array as above with the
following properties, writing $A=\sigma^{-10}$.
\begin{enumerate}
 \item The exclusions are the earlier list together with a new list
 of cost at most $n^{-.95D}$ and completion bound $n^{(1-b)u}$.
 There is a product $w$ of block factors in $[0,1]$ with
 $\mu\{w<1\}\le n^{-.04D}$. With zero extension to the new rows,
 \begin{equation}\label{eq:input}
     A_\varnothing\sqrt w\,V\subseteq H_\varnothing,\qquad
     D_z A_\varnothing\sqrt w\, V\subseteq
          \im P_{\varnothing,\dom z}\quad (|z|\le A_*).
 \end{equation}
 \item The spaces $H_a$ vanish for $|a|>m$. There is a clique law
 $\nu$ on the enlarged rows with
 \begin{equation}\label{eq:ref}
        |\readmap v(x)|^2\le n^{Am}\nu(x)\|v\|^2 .
 \end{equation}
 There is an orthonormal basis of $H$ of size at most $n^{Am}$,
 each element in a single summand, whose images under $\readmap$ are
 block products.
 \item Let $\Pi$ denote orthogonal projection onto $\mC^\perp$.
 The matrix \eqref{eq:matrix} satisfies
 \begin{equation}\label{eq:rankconcl}
 \#\{\lambda(M)\ge n^{-Am}\}\ge\dim\mC,\qquad
 \|\Pi M\|\le n^{-m/A}.
 \end{equation}
\end{enumerate}
\end{lemma}

The second error in \eqref{eq:rankconcl} can be much larger than
the first threshold. This is why we use the lemma twice. We keep
the positive eigenvalues from the first application and make a
perturbation controlled by the projection estimate from the second.

\subsection{The moment functional}

\begin{proof}[Proof of Theorem~\ref{thm:moments} assuming Lemmas
\ref{lem:boundary} and~\ref{lem:rank}]
In the first application take the uniform clique law $\mu$ on full
blocks, no prior exclusions, and $V=\sqrt\mu\, U$. It suffices to
choose $c$ so that $1+n^{cK}\le n^{D_1/1000}$. Put
\[
          c_1=A_\varnothing^{(1)}\sqrt{w_1\mu}.
\]
Thus $c_1 f\in H_\varnothing^{(1)}$ for every $f\in U$. From now on
write $\readmap$ for the first map. Extend $c_1$ by zero on all new rows.

The second application uses the law $\nu$ supplied by
\eqref{eq:ref} and retains the first exclusion list. Its task
is to evaluate all entries of a matrix on the first array.
Accordingly put
\[
                 \mG=(\readmap H^{(1)})^2 .
\]
Use as input $\sqrt\nu$ and the vectors $G/\sqrt\nu$ for $G\in\mG$,
dividing on the support of $\nu$ and extending by zero. By
\eqref{eq:ref} every $G$ vanishes off this support. By the basis
assertion, $1+n^{2Am_1}$ block products suffice to span this input.
This fits the second budget.

Write $e_0$ for insertion at the empty set in the second array. Set
\[
 c_2=A_\varnothing^{(2)}\sqrt{w_2\nu},\qquad
 F(G)=A_\varnothing^{(2)}\sqrt{w_2}\,G/\sqrt\nu,\qquad
 y=(I-\Pi_2)M_2 e_0c_2 .
\]
Define $\lambda(G)=\ip{y_\varnothing}{F(G)}$ for all functions on
the first rows, extending $F(G)$ by zero on the new rows.
Since $F(\nu)=c_2$, the only column we project is $M_2e_0F(\nu)$.
Ghosh et al.~\cite{GJJPR} likewise project a vector of moments to
enforce exact equations in their work on planted affine planes.

\paragraph{Exact equations.}
Fix $G\in\mG$ and an assignment $z$ on $d$, with $|d|\le2m_1$.
Then
\begin{equation}\label{eq:exactzero}
       L_d^{(1)}D_zG=0\quad\Longrightarrow\quad
                           \lambda(D_zG)=0 .
\end{equation}
Indeed $F(D_zG)=D_z F(G)$ belongs to
$\im P_{\varnothing d}^{(2)}$ by \eqref{eq:input}. Its transport
from $\varnothing$ to $d$ vanishes, since every failed test in the
first application still fails in the second. Now use consistency
of $y$. In particular $\lambda(G)=0$ if $G$ is supported on rows
where the labels on $d$ are present but $L_d^{(1)}=0$. Just sum
over their assignments.

Consider now the matrix $\widehat M$ on the first array given by
\[
                \ip{v}{\widehat M u}=\lambda\big((\readmap v)(\readmap u)\big).
\]
Its kernel contains $\mC_1^\perp$. To see this, take $v$ to be a
generator $e_a v'-e_dJ_{ad}v'$ of this space. By \eqref{eq:pull},
$\readmap v$ is supported where $L_d^{(1)}=0$. The labels on $d$
are present by the defining property of $P_{ad}$.

Also $c_1^2 fg\in\mG$ for $f,g\in U$, using the empty summand
twice. Thus $\lambda(c_1^2 X_e fg)=0$ for every non-edge $e$.
Within a block the function already vanishes on the clique rows.
Across blocks, $X_e$ is an assignment mask on the two positions
of $e$, so \eqref{eq:exactzero} applies directly.

\paragraph{Size of the perturbation.}
We claim
\begin{equation}\label{eq:perturb}
                \|\widehat M-M_1\|<\tfrac12 n^{-Am_1}.
\end{equation}
Take first basis elements $v,u$ as in the rank lemma, at $a,d$, and
put $G=(\readmap v)(\readmap u)$. We have $|G|\le n^{Am_1}\nu$ and
$\|F(G)\|\le n^{Am_1}$. As $\|c_2\|\le1$, removing the projection
$I-\Pi_2$ changes the pairing by at most $n^{Am_1-m_2/A}$. The empty
entry of \eqref{eq:matrix} now gives
\[
          \lambda(G)=\sum_x w_2(x)\mD_s^{(2)}(x)G(x)
                        +O(n^{Am_1-m_2/A}),
\]
since $A_\varnothing^{(2)}\mD_s^{(2)}=\mD_s^{(2)}$ by \eqref{eq:read}.

Compare the displayed sum with $\sum_x\mD_s^{(1)}[a\cup d](x)G(x)$.
Shorten both truncations to $j=\lfloor\sigma^{700}N\rfloor$, first
removing the requirement to read $a\cup d$. The total error by
Lemma~\ref{lem:boundary} is at most $n^{2Am_1-\sigma^4 j}$ for large
$n$. Indeed $\readmap v,\readmap u$ are products. After factoring out a scalar of
absolute value at most $n^{Am_1/2}$ from each, their factors can be
taken pointwise bounded by $\sqrt{\nu_B}$ in absolute value. This
follows by multiplying the single block suprema of the ratios in
\eqref{eq:ref}. Thus \eqref{eq:rowse} holds with $\Lambda_B=2$ by the
clique normalization. The factor $w_2$ is a product and causes no loss.

The shortened expressions agree except where $w_2<1$ or a new
exclusion occurs. This set has $\nu$-probability at most
$2 n^{-.04D_2}$. On the other hand
\[
                     |\mD_j|\le 2^{3K}p^{-Kj},
\]
by choosing a cover, choosing $R$ in it and summing the absolute
coefficients on its incident pairs. The remaining difference is
therefore at most $n^{Am_1+O_{C_0}(j)-.04D_2}$. All three errors are
less than $n^{-3Am_1}$ by \eqref{eq:scales}. Passing from entries to
operator norm costs at most $n^{Am_1}$, proving \eqref{eq:perturb}.

\paragraph{Positivity.}
By \eqref{eq:rankconcl} and \eqref{eq:perturb}, $\widehat M$ is
positive definite on a subspace of dimension at least $\dim\mC_1$.
Its kernel already contains $\mC_1^\perp$, so $\widehat M\succeq0$.
The vector $c_1$ in the empty summand has norm at most one.
Equations \eqref{eq:normal} and \eqref{eq:perturb} give
$\lambda(c_1^2)=1+o(1)$. Finally put
\[
                       \Lambda(f)=\frac{\lambda(c_1^2 f)}{\lambda(c_1^2)} .
\]
Here $c_1^2 f$ is supported on the original full rows. For $f\in U$
the numerator at $f^2$ is the quadratic form of $\widehat M$ on
$c_1 f$ in the empty summand. Together with \eqref{eq:exactzero} this
proves \eqref{eq:moments}.
\end{proof}

\section{The boundary of the truncation}\label{sec:boundary}

Here we prove Lemma~\ref{lem:boundary}. First we give the cancellation
estimate we will also use later. We write $\|\cdot\|_{\HS}$ for the
Hilbert--Schmidt norm and $A\preceq B$ if $B-A$ is positive
semidefinite. All spaces are finite dimensional and real.

As in the bipartite graph matrix bound of Medarametla and
Potechin~\cite[Theorem~21]{MP}, the saving depends on the matching
number. Here the weights on both sides are positive matrices.
\begin{lemma}[A cut]\label{lem:cut}
Let $F$ be a bipartite graph between two disjoint sets of positions
and let $r$ be its matching number. For assignments $x,y$ on the two
sides suppose $M_x,N_y$ are positive matrices. Require on each side
that the sum over assignments extending any prescription of $t$ labels
is at most $n^{-.99t}I$ in positive order, including $t=0$. Then
for $|f|,|g|\le1$,
\[
       \left\|\sum_{x,y}\eta_F(x,y) f(x)g(y)M_x\otimes N_y\right\|
                             \le n^{-.18r}.
\]
There may be repeated rows, extra data on either side and missing
labels. Only the positions incident to $F$ need the prescription
bounds.
\end{lemma}

We give a version for bilinear forms at the same time. It will be
used in Section~\ref{wi:cross}. For a family of positive matrices
$L_{i,x}$, acting on one space per index $i$, put
\[
 [f]_L^2=\sum_i\left\|\sum_x f(i,x)L_{i,x}\right\|_{\HS}^2,\qquad
 \|L\|_D^2=\sum_{z:\,\dom z=D}[\one_{x\supseteq z}]_L^2 .
\]
Thus $\|L\|_D$ measures agreement on the positions $D$ between
a pair of rows in the squared norm. Suppose
$\|L\|_D^2\le n^{-.99|D|}$ for all $D$, and similarly for $R$
on the other side. If a bilinear form satisfies
$|\Phi(f,g)|\le[f]_L[g]_R$, extend it linearly to functions of
both arguments. For $|f|,|g|\le1$ we have
\begin{equation}\label{eq:bilcut}
                   |\Phi(fg\eta_F)|\le n^{-.19r}.
\end{equation}

\begin{proof}
To deduce the lemma, write a unit vector as
$\sum_i b_i e_i\otimes e'_i$ by singular value decomposition,
with both lists orthonormal. In these bases compress the matrices
and sandwich each by $B^{1/2}$, where $B=\diag(b_i)\succeq0$.
Write the results as $L_x,R_y$. The test of $M_x\otimes N_y$ is
$\tr(L_xR_y)$. Trace pairing satisfies the required bilinear
bound with a single index. The two marginal bounds now have $B$
in place of $I$, and $\tr B^2=1$. Thus
\[
  \sum_{z:\,\dom z=D}\tr\left(\sum_{x\supseteq z} L_x\right)^2
    \le n^{-.99|D|}\sum_x\tr(L_x B)\le n^{-.99|D|}.
\]
The same holds on the right.

For \eqref{eq:bilcut}, take a minimum vertex cover with $u$ positions
on the left and $v$ on the right. By K\"onig's theorem
$u+v=r$, and every cover position has a distinct mate off the
cover in a maximum matching. Indeed the alternating paths from
unmatched left vertices give a cover of size $r$, consisting of the
unreached left vertices and the reached right vertices. Each matched
edge must then contain exactly one cover position.

Fix assignments $z,d$ on the left and right cover positions. Apart
from factors on the cover, the sign product now splits into a
factor $M_d(x)$ from $d$ to the left noncover positions and a
similar factor from $z$ to the right. Terms missing a required
endpoint are zero. For the mate $m(j)$ of each position $j$ on the
right of the cover, \eqref{eq:site} gives
\begin{equation}\label{eq:mate}
 \left|\E_d M_d(x)M_d(x')\right|
 \le\prod_j\left(n^{-.4}+\one_{\{x_{m(j)}=x'_{m(j)}\}}\right).
\end{equation}
The average is uniform. A disagreement at a mate gives a label
occurring exactly once. Since $\tr(L_{i,x} L_{i,x'})\ge0$,
expanding the square gives
\[
  \sum_{z,d} [\one_{x\supseteq z} f M_d]_L^2
                   \le n^{v-.99u}(n^{-.4}+n^{-.99})^v .
\]
Indeed each set of additional agreements in \eqref{eq:mate}
contributes the squared norm $\|L\|_D^2$ with the corresponding
mates adjoined to the $u$ cover positions. Interchange $u,v$
for the other side. The product of the square roots is at most
$n^{-.19r}$ by Cauchy--Schwarz over $z,d$, proving the claim.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:boundary}]
In either difference every term has
\[
                   r/2\le\tau_R(H)<r ,
\]
since $\tau_{R\cup I}(H)\le\tau_R(H)+|I|$. It is important to sum
whole families of graphs before estimating. Expanding a star of
unrestricted degree in absolute values could cost $p^{-K}$.

\paragraph{Grouping graphs.}
As in the partition of~\cite[Theorem~4.4]{DPR}, we leave some edges free.
Fix $R$ and inspect the graph $H-R$. Find its first edge $uv$ in a
fixed order. If there is none, stop. Inspect the neighbours of $u$
until finding $4r$ neighbours or exhausting the list. In the former
case declare $u$ a centre and remove it. Otherwise try $v$ in the
same way. If neither is a centre, remove both. Repeat on the remaining
graph, keeping all answers already given. Reject after $r$ removals
of one or two vertices.

Every centre is forced into every cover of size less than $r$. Each
two-vertex removal costs a further position, by the edge $uv$.
Thus rejection is justified. At termination, writing $X$ for the
centres and $Y=R\cup X$, every pair outside $Y$ has been inspected.
This determines both tests for membership in the difference, including
the one with the prescribed set $I$, since $Y$ is forced in either
test below $r$. The sum of $\xi_H$ over graphs with a given record is
\begin{equation}\label{eq:record}
               \kappa^{|F|}\eta_F\chi_J ,
\end{equation}
where $F$ is the set of edges found and $J$ is the set of uninspected
pairs. Here $|Y|<r$, $|F|\le 10r^2$ and each pair in $J$ meets $Y$.
All uninspected choices are independent in the sense of this formal sum.
There are at most $2^{O(r^2\log_2(eK/r)+r\log_2 K)}$ records. In each
round one specifies the first edge and at most $4r$ positive answers
in each of two neighbourhoods.

Split by the sets of present positions. At fixed presence all factors
depend only on the labels, and a missing endpoint in $F$ gives zero.
To apply Lemma~\ref{lem:cut}, replace $U_B,V_B$ on the assignment
$z$ of $T$ by the positive matrix
\[
           \tfrac12[U_B\ V_B]^*D_{T,z}^{=}[U_B\ V_B].
\]
It has the bound \eqref{eq:rowse}, and the desired pairing is an
off-diagonal block of the resulting tensor sum, up to $2^h$.
We account for common factors, including $\prod_B\Lambda_B$, at the
end of the proof. Bounds by absolute values will therefore use uniform
averages on the present labels with all internal clique factors.

Both cases use a small union $W$ of whole blocks. Put
$d=\sigma/100$ and $\theta=d/(100(C_0+1))$. Given a list of directed
pairs in different blocks, there is a $W$ of size at most $dN$
with at least a $\theta$ fraction going from outside to inside.
Indeed include each block independently with probability $2\theta$.
Conditional on retaining a given pair in the required direction the
expected size is at most $k+2\theta K$. Discard choices of size
larger than $dN$ and use Markov's inequality.

\paragraph{Many positions in $R$.}
Let $|R|\ge r/4$. For $d_R$ to be nonzero, each $i\in R$ must occur
in an exclusion visible in $R\cup B_i$ with $i\notin B_i$. Otherwise
toggling $i$ in the sum for $d_R$ gives zero. For each $i$ choose the
block $B_i$ and the domain of such an exclusion, with no labels
specified yet. There are at most $(h2^{k+r})^{|R|}$ choices. Apply
the preceding cut to the pairs from $i$ to a position of $B_i$, and
retain a set $T\subseteq R\sm W$, $|T|\ge\theta |R|$, with
$B_i\subseteq W$ for $i\in T$.

At fixed labels on $(W\cup Y)\sm T$, the fraction of assignments on
$T$ realizing all the retained exclusions is at most
$2^{|T|} n^{-b|T|}$. Process their domains in any order, assigning the
previously unassigned labels at each step. For $u>0$ new labels there
are at most $2n^{(1-b)u}$ choices by admissibility. This covers all
of $T$.

Use $|d_R|\le 2^{|R|}$ and discard the signs in \eqref{eq:record}.
First average off $W\cup Y$. Each removed position sees at most $k+r$
neighbours from the internal factors and $\chi_J$. Bound the remaining
factors incident to $T$ by $p^{-1}$ each, at a cost at most
$p^{-(dN+r)|T|}$. Now use the fraction bound and average the remaining
factors as before. The saving, apart from the common counts, is at
least $n^{b\theta r/8}$.

\paragraph{Few positions in $R$.}
If $|R|<r/4$, the graph off $R$ has cover number at least $r/4$.
There is a matching in $F$ of size at least $r/16$ off $R$, oriented
so that its heads lie outside $Y$. Indeed if $|X|\ge r/8$, take a
fresh neighbour off $Y$ for each centre using its $4r$ witnesses.
Otherwise the graph off $Y$ has cover number at least $r/8$, and
the endpoints of any maximal matching cover it.

Choose $W$ as above and retain $t\ge\theta r/16$ matching edges
going into $W$, with tails $U_0$. Fix the labels on $Y\sm U_0$.
This fixes the labels of $R$, so each term $A_Z$ in $d_R$ factors
over the blocks. Expand the $\chi_J$ factors between $U_0\cap Y$
and $W\sm Y$, at total coefficient cost at most
$p^{-tdN}=n^{dt}$. Every resulting crossing graph of signs contains
the chosen matching, since $J$ is disjoint from $F$.
All unexpanded factors depend on one side of the cut or the other.
Absorb the nonnegative ones from $\chi_J$ into the matrix weights,
assigning each once.

Here is the marginal bound on one side. Let $f$ labels have been
fixed there and let $D$ be the product of the internal factors
between those labels. On prescribing $u$ further labels the total
matrix is at most
\[
    2 n^{-f}D\,p^{-r^2}\big(n^{-1}p^{-k-r}\big)^u I
\]
apart from the common $\Lambda_B$ factors. Use \eqref{eq:rowse},
bound all remaining crossing factors within $Y$ by $p^{-r^2}$ in
total, and charge the additional prescribed positions for at most
$k+r$ factors apiece. Average unprescribed positions outside $Y$
first, then the remaining ones in $Y$, using \eqref{eq:site}.
The same calculation bounds the sum of $n^{-f}D$ over the fixed
labels by two. Since $n^{-1}p^{-k-r}\le n^{-.99}$, Lemma~\ref{lem:cut}
gives a factor $n^{-.18t}$, leaving at most $n^{-.17\theta r/16}$
after the crossing expansion, apart from common costs.

\paragraph{Summing.}
Besides $\prod_B\Lambda_B$, the records, choices of $R$, witnesses,
all powers of two above, the coefficient in \eqref{eq:record} and
the factors $p^{-r^2}$ cost together at most
\[
     2^{O(h+r\log_2 K+kr+r^2\log_2(eK/r))}p^{-O(r^2)} .
\]
The presence split costs a further $2^K$ when needed. The total is
at most $n^{\sigma^5 r}$ by the allowed range of $r$, first taking
$\sigma$ small depending on $C_0$. For full rows the $2^K$ factor
is absent, giving this estimate even for $r=2$. Either saving then
proves \eqref{eq:boundary}.
\end{proof}

\section{The spaces for one block}\label{sec:localinput}

We turn to the rank lemma. We describe first what is needed in each
block. We then assemble the spaces, count dimensions, and prove the
two estimates used in the count. The last part of the paper constructs
the block spaces. This order lets us see the uses of the local
conditions before verifying them.

\paragraph{An example.}
Let $U$ be a space of vectors on the clique rows of one block.
A first guess for the empty summand of the array would use the
tensor product of these spaces over the blocks. Suppose that in one
block $U$ contains all the vectors $\sqrt\mu\,X_v$ at a certain
position. Then $\sqrt\mu=\sum_v\sqrt\mu\,X_v$ can be evaluated either
before or after reading that position. We must record the equality
between these two evaluations. Moreover it has to hold after reading
some positions of other blocks. A vector with many possible internal
labels may have very few left after that operation.

It is thus natural to keep spaces indexed by pairs
\[
                        i=(T,w).
\]
The \emph{tag} $T$ consists of internal positions whose labels we
can already read. The assignment $w$ consists of exterior labels
already read, with $|w|\le s$. More requirements on $T$ make a
space smaller. More labels in $w$ require us to transport a space
to a new one. We use the order
\[
             (T,w)\le(S,y)\quad\Longleftrightarrow\quad
                       T\supseteq S,\quad w\subseteq y .
\]
Splitting by a tag means taking an orthogonal sum over its assignments.
A map preserving the tag operates separately on these summands.

\paragraph{Transport.}
Call the original rows physical. We allow additional rows, called
private, each carrying a clique on some set of positions and requiring
a prescribed exterior assignment. A row is available at $w$ if its
requirement is contained in $w$ and its labels pass all the tests to
$w$. Physical rows have empty requirement.

Recall that $P=1/p$. For $i=(T,w)\le j=(S,y)$ let $V_{ij}=V^T_{w,y}$
multiply a row at $w$ by
\begin{equation}\label{eq:normalV}
              P^{-|T||y\sm w|/2}\!
                 \prod_{v\in y\sm w}\prod_{u\text{ on the row}}
                                      \sqrt{\chi_{uv}} .
\end{equation}
Extend by zero to rows first available later. On a row carrying $T$
the factors to $T$ on success cancel the power of $P$. In particular
transport from a row carrying just its tag has multiplier one on
success. The normalization will also make successive transports agree
when the tag is unchanged.

\paragraph{Levels.}
Keep a nested sequence of spaces at each $i$, with projections
$P_i^l$, $-R\le l\le hR$. Put
\[
 \alpha=2\cdot10^{-8},\qquad \gamma=2\sigma,\qquad
 R=\lceil20(K+1)/\gamma\rceil.
\]
Level zero is for the given tests. Reading a new internal label
costs one level. Some corrections, described just below, will go to
earlier levels. We will bound a sum of levels over the blocks.

Each private coordinate is introduced at some $i=(T,w)$ and level $l$.
It carries exactly the positions of $T$, requires $w$, and has a fixed
assignment on $T$. We refer to $(i,l)$ as its birth. At $(j,r)$ it
is a \emph{pivot} if $i\le j$, $l\le r$ and it is available at the
exterior assignment of $j$. Write $R_i^l$ for the projection onto
the whole private block born at $(i,l)$ and $R_i^{\le l}$ for the
sum of these projections through $l$.

The private coordinates serve two purposes. They give a starting
point at which the rank can be counted exactly, and they allow us to
vary the spaces continuously even when the tests are linearly
dependent. A one-dimensional example is the line spanned by
$\cos\theta\,e+\sin\theta\,v$, where $e$ is a new coordinate and $v$
a physical unit vector. The dimension stays one as $v$ replaces $e$.
At the endpoint, coordinates still separate from the physical
calculation can be removed.

\paragraph{Columns and corrections.}
We describe a space by maps into it, called its columns. A column
may have a coefficient space of any dimension. At $i=(T,w)$ it
preserves $T$ and has image in $\im P_i^l$. Write $C_{T,w}^l$ for
the concatenation of the columns there. Its separate terms will
sometimes be called branches. Superscripts and branch indices are
omitted when clear.
For $y\supseteq w$ use
\begin{equation}\label{eq:column}
       U^l_{T,w;y}=V^T_{w,y} C^l_{T,w}\mathcal R_{y\sm w}
\end{equation}
with a coefficient correction $\mathcal R$ on each branch. We will
use its differences on fresh labels $f$,
\[
 \mathcal R_\varnothing=I,\qquad
 \Delta_{u,f}\mathcal R=
       \sum_{v\subseteq f}(-1)^{|f\sm v|}\mathcal R_{u+v}.
\]
The reason for correcting the coefficients is that a link can have
very large norm on a small part of the input. A correction shrinks
this part. We charge the affected directions to an earlier level so
they remain available when we need to undo the correction.

\subsection{The local assertion}

Here is the precise input to the proof of the rank lemma. A bound
on the positions of a tag is useless unless it can be imposed
simultaneously on all the blocks. To do this we will use prices
$p_{T,w}^l$ satisfying
\begin{equation}\label{eq:weakprice}
 p_{T,w}^l\ge
       n^{(-1+\sigma-\zeta)|T|+(-1+\alpha-\zeta)|w|-\gamma l}.
\end{equation}
Private directions at their own index can have very large total
dimension. We pay only for the dimensions by which the construction
departs from using these directions as separate coordinates. Let
$B_i^l$ be the orthogonal complement, in $\im R_i^l$, of
$\im R_i^l\cap\im P_i^l$, and put
$\widehat C_i^l=(I-R_i^{\le l})C_i^l$. Thus we charge for private
directions no longer available by themselves and for the rank of
the columns outside the private blocks at this index through the
current level.

\begin{lemma}[Local spaces]\label{lem:local}
For either choice of $D$ in \eqref{eq:scales}, fix a clique law
$\mu$ in one block and a space $V$ of physical vectors of dimension
at most $n^{D/1000}$. There is a
connected family of the above projections, from the coordinate
spaces of the pivots to a system in which
\[
       \sqrt w\,V\subseteq\im P_{\varnothing,\varnothing}^0,\qquad
       0\le w\le1,\qquad \mu\{w<1\}\le n^{-.05D}.
\]
Here $w$ is a physical row weight, and the inclusion uses zero
extension on the private coordinates. The following three
conditions hold.
\upshape

\smallskip\noindent\textit{(i) Subspaces.}
Each $P^l_{T,w}$ acts on available rows carrying $T$ and splits by
their assignments. Ranks count the corresponding pivots. The spaces
increase with $l$. For $i\le j$, $V_{ij}$ takes $\im P_i^l$ into
$\im P_j^l$. In particular forgetting a tag requirement gives an
inclusion. Restricting $\im P^l_{T,w}$ to a further internal label by
a diagonal mask takes it into $\im P^{l+1}_{T',w}$, with $T'$ the
enlarged tag. We state level changes whenever the indicated levels
are in range.

At the final system the spaces are simultaneous limits of spaces
with common bases. Namely at each fixed exterior assignment $y$ there
is one list of independent vectors indexed by the available pivots,
and each space has the corresponding sublist as a basis. A basis
vector carries the labels of its pivot, is obtained by transport
from its birth, and has coefficient one there, with other private
entries triangular in a common ordering of the births. These
approximating systems obey the transport and assignment rules.

\smallskip\noindent\textit{(ii) Columns.}
At each system there are contractions $C_i^l$ with at most
$(\log n)^{O(1)}$ branches. Each branch obeys two bounds. Put
\[
 p_0=n^{-1+\sigma+\zeta},\quad p_1=p_0 n^{2\sigma^{17}},
 \quad Q_0=n^{-1+5\cdot10^{-9}}.
\]
For any prescription $x$ off $T$ and fresh exterior domain of
size $r>0$ we require
\begin{equation}\label{eq:localcap}
 \|D_x C_{T,w}\|^2\le p_0^{|x|},\qquad
 \left\|\left[D_x (V^T_{w,w+u})^* C_{T,w+u}\right]_u\right\|^2
                        \le Q_0^{-r}p_1^{|x|}.
\end{equation}
The bracket is a horizontal concatenation over the assignments
on that domain, with the same level and branch index throughout.
The maps in the bracket go back to the rows at $w$. In particular
the bound concerns the sum of their output Gram matrices. Use the
correction of Proposition~\ref{ang:columns} on these branches in
\eqref{eq:column}. There is a common $2\le b_0=n^{o(1)}$ such that
\begin{equation}\label{eq:arrcover}
   P_{S,y}^l\preceq b_0\!\sum_{T\supseteq S,\,w\subseteq y}
        U^l_{T,w;y} U^{l*}_{T,w;y},\qquad
   \|D_x U^l_{T,w;y}\|^2\le b_0^2 n^{(-1+\sigma+3\zeta)|x|}
\end{equation}
on prescriptions $x$ off $T$, including the empty one.
If $y\sm w=u+f$, replacing $\mathcal R_{y\sm w}$ by
$\Delta_{u,f}\mathcal R$ in that column gives a map into
$\im P^{l-2|f|}_{T,y}$. Its norm after $D_x$ satisfies the same
bound with an extra $P^{(1+k)|f|}$ in norm. Indeed each term in the
difference uses the bound with some exterior labels absent and then
adds their links.

\smallskip\noindent\textit{(iii) Prices.}
Throughout the family
\begin{equation}\label{eq:apomit}
            (\sigma-4\zeta)|T|-|w|\le D+\gamma l
                      \quad\text{if } P_{T,w}^l\ne0.
\end{equation}
At the endpoint we have the rank and row estimates
\begin{align}
 \sum_{i,l}p_i^l\big(\dim B_i^l+\rank\widehat C_i^l\big)
        &\le n^{D/50}, \label{eq:aprank}\\
 \sum_{i,l}p_i^l (C_i^l C_i^{l*})_{xx}
        &\le n^{D/10}\mu(x) \qquad (x\text{ physical}),\label{eq:localrow}\\
 p_i^l\|D_{T,z,r,v} C_i^l\|^2&\le
            n^{D-|T|}P^{\binom{|T|}2}\qquad(r>l).\label{eq:laterprivate}
\end{align}
Here $D_{T,z,r,v}$ selects the private coordinates born at $(T,z),r$
with assignment $v$ on $T$.
\end{lemma}

\paragraph{How we will use the lemma.}
We prove Lemma~\ref{lem:local} starting in
Appendix~\ref{sec:localconstruction}. Its main estimate is the
cover \eqref{eq:arrcover}. It says that a vector in a space can be
written in the indicated columns with sum of squared coefficient
norms at most $b_0$ times its squared norm. This follows by taking
the minimum norm solution and using the singular values of the
concatenation. At the same time a column with tag $T$ gives very
little weight to a specified label outside $T$. Thus if reading a
position matters substantially for a vector, we can account for
this using columns whose tags already contain it.

We will apply the lemma separately on all the blocks. The proof
of the rank lemma then has three steps.
\begin{enumerate}
 \item Prune the labels using the rank cost \eqref{eq:aprank}. A
 single list of exclusions suffices for all the spaces. The number
 of positions one can read is then small.
 \item After this pruning, represent the measured matrix on products
 of columns. It is close to a product of nearly commuting Gram
 matrices, one for each block. Subtracting the columns at earlier
 levels makes it possible to count the singular values above a gap.
 \item Use the connected families, one block at a time, to count
 signs. The common bases give the dimension of the exact space of
 agreements in \eqref{eq:cons}.
\end{enumerate}
The product comparison is the other estimate deferred in this argument.
Its proof in Appendix~\ref{ang:section} uses only the graph and the
bounds on the columns. In particular it also supplies the correction
rule used to construct the local spaces.

\section{Discarding labels and private coordinates}\label{sec:arrprune}

The local estimate bounds a weighted sum of ranks. To apply
Lemma~\ref{lem:boundary} we need a bound on the number of positions read at
once. We first exclude rare prescriptions, using a common list in all blocks. We
then discard private directions that have no effect on the physical rows. In the
latter step we must allow for a direction introduced at one level to have been
used in a column at a lower level.

To bound the number of positions set
\[
           c_*=\sigma\alpha/20,\qquad c_0=\sigma c_*/20,\qquad
           t(l)=(D+\gamma l)/c_0.
\]
Our aim is to restrict each origin at level $l$ to $t(l)$ positions,
including its exterior assignment. An individual high level may still
allow a large tag. The point is that $t$ is affine, so an upper bound
on the sum of the levels gives an upper bound on the total number of
positions.

\subsection{A common list}

Mark the prescription $(v,z)$ whenever the corresponding slice of $B_{T,z}^l$ or
$\widehat C_{T,z}^l$ is nonzero and
\begin{equation}\label{eq:apmark}
   D+\gamma l<(\sigma-2\zeta-b)|T|+(\alpha-2\zeta-b)|z|.
\end{equation}
The ranks add over the assignments $v$. Each mark costs at least $n^D
n^{(-1+b)(|T|+|z|)}$ in \eqref{eq:aprank}. For the union $\mathcal B_0$ over all
blocks define
\[
       a(c)=\sum_{f\in\mathcal B_0,\ f\supseteq c} n^{(-1+b)|f\setminus c|}.
\]
We have $a(\varnothing)\le h n^{-.98D}$. Let $\mathcal B$ consist of all
inclusion-minimal prescriptions $c$ with $a(c)\ge1$. Each mark contains an
element of $\mathcal B$, and
\[
 \sum_{c\in\mathcal B}n^{(-1+b)|c|}
       \le 2^{k+s} a(\varnothing)\le n^{-.97D}.
\]
Indeed insert $a(c)$ and sum over the subsets of each mark. For every prescribed
domain and any fixed assignment $u$ on all but $j>0$ of its positions, at most a
fraction $n^{-bj}$ of the completions belong to $\mathcal B$. If $a(u)\ge1$
there are none. Otherwise use $n^{(-1+b)j}\sum_x a(u+x)\le a(u)$, since each
mark has at most one restriction to the prescribed domain. In the second
application take the union with the first list. The conditional bound then has
the factor two allowed in the definition of admissibility.

A slice with $(v,z)$ containing no forbidden prescription is called visible. For
every visible nonzero slice of $B_{T,z}^l$ or $\widehat C_{T,z}^l$ we have
\begin{equation}\label{eq:apwidth}
 D+\gamma l\ge
 \max\{(\sigma-4\zeta)|T|-|z|,\ -10\zeta|T|+(\alpha-2\zeta-b)|z|\}
 \ge c_*(|T|+|z|).
\end{equation}
Use \eqref{eq:apomit} and failure of \eqref{eq:apmark}, then average the two
lower bounds with weights $\alpha/3$ and $1-\alpha/3$.

Let $A_y^{\rm loc}$ keep a row if its present labels together with $y$ contain
no forbidden prescription. Replace $P^l_{S,y}$ by the orthogonal projection onto
$A_y^{\rm loc}\operatorname{im}P^l_{S,y}$, throughout the connected family. On
each original range the nonzero singular values of $A_y^{\rm loc}$ are at least
$1-n^{-2\zeta}$. To prove this, express a vector $u$ in the range using the
cover \eqref{eq:arrcover} before masking, with sum of squared coefficient norms
at most $b_0\|u\|^2$. Separate each column according to whether its internal tag
assignment together with $y$ is already forbidden. The bad part $u_b$ is in the
original range and is killed by $A_y^{\rm loc}$. For the remaining sum $u_g$,
\[
                       \|(I-A_y^{\rm loc})u_g\|\le n^{-2\zeta}\|u\|.
\]
In fact each new failure needs $j\ge1$ labels off the tag. At fixed tag
assignment and forbidden domain its squared norm costs at most a fixed multiple
of
$b_0^2 n^{(1-b)j} n^{(-1+\sigma+3\zeta)j}$ by \eqref{eq:arrcover}. Sum over
forbidden domains and apply Cauchy--Schwarz over the types of origins. These two
counts together with fixed powers of $b_0$ cost at most $n^{\zeta/2}$ for our
parameters. Tag assignments are in orthogonal sum. If $u$ is perpendicular to
the kernel of the restriction of $A_y^{\rm loc}$, then $u_b\perp u$ and hence
$\|(I-A_y^{\rm loc})u\|\le\|(I-A_y^{\rm loc})u_g\|$. This proves the singular value claim.

The new projection is the spectral projection of $A_y^{\rm loc}P^l_{S,y}A_y^{\rm
loc}$ above $1/2$. Thus it is continuous, and by the initial coordinate spaces
its rank counts just the surviving pivots. Compressing the cover gives
\eqref{eq:arrcover} with $A_y^{\rm loc} U$ and a doubled constant. After masking, transport from $w$ to $y$ always means
$A_y^{\rm loc} V^T_{w,y}$ on the masked space. All restriction,
transport and level drop rules persist since
$A_y^{\rm loc} A_w^{\rm loc}=A_y^{\rm loc}$ when $w\subseteq y$.
We call these masks public because the same list of exclusions
is used in every block and at every point of the family.

\subsection{Retaining the private directions used at lower levels}

At a visible private slice $(T,z),r,v$ retain $B^r_{T,z}$ on that slice. In its
pure space retain also the span of the projections there of
\begin{equation}\label{eq:apuse}
       A_w^{\rm loc} C_{U,w}^l,\qquad l<r,\quad U\subseteq T,\quad z\subseteq w .
\end{equation}
Take all assignment slices of these columns. Further exterior transport acts on
the slice by a scalar or by zero. An invisible slice is always killed where it
could occur.

\begin{lemma}\label{lem:apretain}
Every retained slice at $(T,z),r$ has $|T|+|z|\le t(r)$. For $u=t(l)\ge0$ the
total number of retained coordinates through level $l$ is at most $n^{10(u+D)}$.
At both endpoints the discarded directions split off as orthogonal summands,
present exactly at the indices where they are surviving pivots.
\end{lemma}

\begin{proof}
For $B^r_{T,z}$ use \eqref{eq:apwidth}. A nonzero contribution from
\eqref{eq:apuse} comes from $A_w^{\rm loc}\widehat C_{U,w}^l$ because $l<r$. Its
slice must be visible at $(U,w)$, so
\[
             D+\gamma r\ge D+\gamma l\ge c_*(|U|+|w|)\ge c_* |z|.
\]
Together with $(\sigma-4\zeta)|T|\le D+\gamma r+|z|$ this gives the width bound.
Each contributing visible slice through level $l$ has price at least $n^{-2u}$,
by \eqref{eq:apwidth}. Thus all visible ranks in \eqref{eq:aprank} through this
level sum to at most $n^{2u+D/50}$. For each input count its projections to all
$T$, subsets $z$ of its exterior assignment and possible levels $r\le l$, with
at most $n^u$ assignments on $T$. Each costs at most the input rank. The numbers
of domains and levels contribute at most $n^{O(1)}$, proving the claimed count.

Each discarded visible pure direction belongs to every range where it is a
surviving pivot by nesting and transport. It is perpendicular to all earlier
levels by \eqref{eq:apuse} and the cover. At an incompatible index the whole
private block is absent. At the initial endpoint all private directions are
already separate.
\end{proof}

Delete the discarded directions at both endpoints, projecting all output columns
accordingly. Both their masks and their links respect this orthogonal splitting.
At level $l$ the remaining projections vanish if $t(l)<0$, and otherwise have
rank at most $n^{10(t(l)+D)}$. We need only origins with $|T|+|z|\le t(l)$.
Indeed for a larger origin the visible part of $\widehat C^l_{T,z}$ vanishes by
\eqref{eq:apwidth} and all coordinate outputs at its own index through level $l$
have been discarded or masked. This also proves vanishing after any further
transport.

At a fixed initial block use the elementary columns on its retained private axes
with identity correction. These give an exact cover. At a fixed terminal block,
for the comparison before public masks use the original columns with the single
orthogonal deletion applied to their outputs. This projection commutes with the
tests and transports, since it acts within multiplicities with identical labels
and exterior data. In particular the same deletion applies to a whole
concatenation of later origins. Keep the corrections of the original
columns. The deletion is a fixed output projection in the comparison,
whereas the public masks can depend on the later labels and are
handled separately.

\paragraph{Common bases in the limit.}
We record why the terminal spaces after these operations are still simultaneous
limits of spaces with a common basis at each exterior assignment, the prescribed
sublists of pivots giving the spaces of the individual projections. Before
masking the finite approximations have such bases. The columns respect the
assignment of each pivot, are transported from its birth and are triangular in
the private coordinates with identity diagonal blocks. A killed pivot has its
entire column killed, since its labels are present on every row of that column.
The surviving columns remain independent by triangularity. Their spans converge
by the masked rank equality.

It remains to discard the separate pure directions. Fix bases of the private
multiplicities respecting this splitting, using convergent identifications if
the multiplicity spaces vary. A rotation mixing elementary steps of the same
grouped birth slice is allowed here. Make the same change among its columns.
Every sublist uses either the entire slice or none of it. For a discarded
visible pivot $e$ choose a vector $v_e$ in its approximating birth range, in its
assignment slice, tending to $e$. Replace the corresponding basis column by
$v_e$ and transport the replacement from its birth. We can keep all the sublists
independent. Indeed interpolate the proposed replacements with the old columns
using one scalar. Finitely many basis minors nonzero at the old value have only
finitely many roots, so one may approach the proposed value as closely as
needed. For fixed $n$, the transported replacements $v_e(y)$ still tend to $e$
at every surviving pivot.

At exterior assignment $y$ apply the inverse of
\[
           L_y=I+\sum_e (v_e(y)-e)e^*
\]
over these surviving discarded pivots. This tends to identity and preserves all
assignment requirements. It intertwines the transports on available rows, since
the transport of $v_e(y)$ is the scalar on $e$ times $v_e(y')$ by composition
with the birth normalization. A failure on $e$ kills its entire column. Newly
available private directions at $y'$ are absent at $y$. Now project off the
discarded coordinates. In the common basis precisely the replaced columns
disappear, with the other columns still independent. This proves the sublist and
transport assertions on the quotient. The dimensions there agree with the
limiting dimensions by Lemma~\ref{lem:apretain}, so all these finite images
converge.

\subsection{A reference measure}\label{sec:aplaw}

At either fixed endpoint there is a probability law $\nu_B$ in each block, a
mixture of uniform clique laws on subsets with arbitrary splittings among
copies, which gives at least half weight to the physical reference law $\mu_B$.
For the masked and reduced projections, for $|y|\le4m$ and $u=t(l)\ge0$ it
satisfies
\begin{equation}\label{eq:aplaw}
        (P^l_{S,y})_{xx}\le n^{50(u+D)+10km/N}\nu_B(x).
\end{equation}
Dummy rows with zero output may be added. We give the details since a private
multiplicity at a high level may occur already at a much lower one.

Write $L_i^l$ for each endpoint column at origin $i=(U,w)$, after its own mask
and the deletion. A nonzero one has $|U|+|w|\le u$, price $p_i^l\ge n^{-2u}$ and
rank at most $n^{10(u+D)}$. On physical rows the weighted row estimate gives
\[
                  (L_i^l L_i^{l*})_{xx}\le n^{2u+D/10}\mu_B(x).
\]
On private rows with exactly $T$ present labels and assignment $v$, let $D^{\rm
pr}_{T,v}$ be the corresponding coordinate projection. Then
\begin{equation}\label{eq:apinactive}
 \|D^{\rm pr}_{T,v} L_i^l\|^2
       \le n^{3(u+D)-|T|}P^{\binom{|T|}2}.
\end{equation}
For births through $l$ use contraction and $|T|\le u$. For each birth slice
$(T,z),r,v$ at level $r>l$, with projection $D_{T,z,r,v}$, use
\eqref{eq:laterprivate}
\[
 p_i^l\|D_{T,z,r,v} C_i^l\|^2
       \le n^{D-|T|}P^{\binom{|T|}2}.
\]
There are at most $2^s((h+1)R+1)$ possible choices, since its exterior origin
$z$ is contained in $w$. The initial coordinate columns satisfy the same bounds.

For a private row $x$ with present labels on $T$ set
\[
 d(x)=\sum_{l,i:\,t(l)\ge0}
       n^{-25(t(l)+D)+|T|}P^{-\binom{|T|}2}(L_i^l L_i^{l*})_{xx}.
\]
At each fixed $(T,v)$ the sum of $d(x)$ over multiplicities is at most one.
Indeed the trace on this slice is at most the right hand side of
\eqref{eq:apinactive} times $n^{10(u+D)}$. At level $l$ there are at most
$n^{u+O(1)}$ possible nonzero origins, including assignments, by the width
bound. This proves the assertion after summing over levels. Give half the mass
to $\mu_B$. For the other half choose $T$ uniformly among subsets, then a
uniform internal clique on $T$, and distribute among its copies with conditional
probabilities at least $d(x)$. This is possible by the sum bound. The clique
assignment has probability at least $\tfrac12 n^{-|T|} P^{\binom{|T|}2}$ by the
one-site estimate. Hence on all rows
\[
        (L_i^l L_i^{l*})_{xx}\le 2^{k+2} n^{25(u+D)}\nu_B(x).
\]
The squared transport costs at most $P^{4km}$ and the coefficient correction has
norm at most two by \eqref{ang:spread} with identity in place of the column. Sum
the masked cover over $n^{O(1)}$ types to obtain \eqref{eq:aplaw}.

\section{Counting large singular values}\label{sec:arrgap}

We give the argument for one fixed choice of the local spaces. It will apply at
every point of the continuation. We need only two estimates on the measured
matrix $M$. The first says that $M$ nearly satisfies the equations. The second
compares $M$, on suitable columns, with a product of local Gram matrices. The
main point is to count new directions one level at a time. In each block
subtract the projection onto the preceding levels. A local kernel then consists
of combinations already represented at a lower level. We count the directions
nearly orthogonal to all these kernels at once. The count bounds the number
of large singular values of $M$ from below and the dimension of a space of
nearly consistent arrays from above.

\subsection{Charges, widths and type counts}\label{sec:apsizes}

Use the parameters of \eqref{eq:scales}. The distinction between the two widths
matters only when all the blocks are at their endpoints. During either
continuation we allow width $m_2$. In particular we never need the largest block
to fit into $m_1$.

Set $M_0=\lceil4/c_0\rceil$ and $r_*=\lceil3k/\gamma\rceil$. A fixed block is at
either endpoint with the separate private directions deleted. A moving block
retains all its private directions. For the charge in \eqref{eq:arrslots} use
\[
 \varphi_i(l)=
 \begin{cases}
   M_0 l,&\text{in a fixed block, or if }l\ge-r_*,\\
   -M_0 r_*+(l+r_*),&\text{otherwise}.
 \end{cases}
\]
The second slope is used only when one block moves. It limits the extra width in
the other blocks that could be paid for by exterior labels requested in the
moving block.

Consider a reading at $a$ with the labels of $d\supseteq a$ required in the
local spaces. In block $i$ this means the internal tag $d_i$ and the exterior
assignment $a_{-i}$, using subscripts $i$ and $-i$ for the parts inside and
outside the block. For a nonzero product at levels $\ell$ with
$\varphi(\ell)=\sum_i\varphi_i(\ell_i)-M_0 A_*\le0$, put $u=\sum_{i\ {\rm
fixed}}t(\ell_i)$. In the moving block $j$, \eqref{eq:apomit} gives
\[
  -\gamma\ell_j\le D+|a|,\qquad
  -\gamma\varphi_j(\ell_j)/M_0
       \le3k+\gamma+(D+|a|)/M_0.
\]
Consequently the width and depth satisfy
\begin{align}
 |d|\le k+u
    &\le k+\frac{hD+\gamma A_*+3k+\gamma+|a|/M_0}{c_0},
       \label{eq:apglobalwidth}\\
 -\varphi(\ell)&\le
       \frac{M_0}{\gamma}
       \left(hD+\gamma A_*+3k+\gamma+|a|/M_0\right).
       \label{eq:apdepth}
\end{align}
The same argument holds for occupied coefficient tuples, using only non-omitted
origins in the moving block and the width restriction $|T|+|w|\le t(l)$ in fixed
blocks. Since $|a|\le k+u$ and $M_0 c_0\ge4$, we get $k+u=O(\sigma^{148}N)$ and
depth $O(\sigma^{147}N)$ in both applications, below $m_2$. All indicated shifts
in level are available, since $-\gamma\ell_i\le D+K$ and $\ell_i\le(h-1)R+A_*$
for contributing products. When all blocks are fixed we have the sharper
estimates
\[
 |d|\le u\le(hD+\gamma A_*)/c_0,\qquad
 -\varphi(\ell)\le M_0(hD+\gamma A_*)/\gamma .
\]
For the first application these are $O(\sigma^{3298}N)$ and $O(\sigma^{3297}N)$
respectively, below $m_1$. At either endpoint no retained direction occurs below
$-r_*$ by the width bound. Thus changing the charge rule there does not change
the retained spaces.

At any tuple below the coordinatewise maximum of two occupied tuples the sum of the maximal widths
of the fixed blocks is at most $2m$. Keep the moving block unrestricted
internally and permit exterior origins there up to size $4m$. This includes
every origin needed for a local frame since the total assignment size on the box
is at most $2m$ using \eqref{eq:apglobalwidth}. At fixed levels count the
domains of all tags and exterior origins before their values. Up to factors
polynomial in $\log n$ for the levels and branches the product of the numbers of
types is bounded by
\[
                   \sum_{j'\le 8m}\binom{h(K+k)}{j'} .
\]
Here $m=m_2$ in the presence of a moving block, while $m=m_1$ suffices with all
blocks fixed in the first application. The binary logarithm of this sum is
$O_{C_0}(\sigma^{100}(1+\log(1/\sigma))N)$. For a frozen exterior assignment
each type is an orthogonal sum in the internal tag values. The norm of the Gram matrix of such a concatenation
is bounded by the number of types times the number of levels and $b_0^2$. Thus
the product of the bounds $g_i$ on these norms, each taken at least $b_0$, can be bounded by $n^\nu$ with $\nu=\sigma^{15}$.
This is valid also when $b_0=n^{o(1)}$ for fixed $\sigma$.

\subsection{The spaces at a reading}\label{sec:ag0}

We now specify the summand $H_a$ for a reading at $a$ in Lemma~\ref{lem:rank}.
We use $a$ also for an assignment there, and $a_i,a_{-i}$ for its parts inside
and outside block $i$. Valid assignments pass all crossing tests within $a$ and
contain no forbidden prescription. Use the projections with all public masks in
force. On each valid assignment at $a$, for $d\supseteq a$, take the projection
$P_{ad}$ onto
\begin{equation}\label{eq:arrslots}
 \sum_{\ell:\,\varphi(\ell)\le0}\bigotimes_{i=1}^h
   \operatorname{im}P^{\ell_i}_{d_i,a_{-i}},
 \qquad \varphi(\ell)=\sum_i\varphi_i(\ell_i)-M_0 A_*,
\end{equation}
where $A_*$ is the allowed number of extra restrictions. We restrict the
internal assignments to the given values on $a_i$. Take the orthogonal sum over
the assignments at $a$. The levels form a downward closed set, so the projection
is the sum of the corresponding tensor products of successive differences of
projections. Write $H_a=\operatorname{im}P_{aa}$ and $H=\bigoplus_a H_a$.
Take the spaces to be zero if $|a|>s$. The width estimates
give zero already for $|a|>m$. The product of the local masks
at these exterior assignments is $A_a$ on the specified slices.
All tests between the labels in $a$ and the present labels outside $a$
are imposed in their receiving blocks. Thus $H_a$ is supported where
$L_a>0$, as required.

For $a\subseteq d$ the link $J_{ad}$ takes $\operatorname{im}P_{ad}$ into $H_d$.
Indeed, split by the labels in $d\setminus a$ and apply the local transports. On
a passing assignment their product differs from $J_{ad}$ only by a scalar from
the pairs with both ends in $d\setminus a$. More generally, if $a\subseteq
d\subseteq f$, it takes $\operatorname{im}P_{af}$ into $\operatorname{im}P_{df}$
and $J_{df}J_{ad}=J_{af}$ on this space. For $x\in H$ put
\[
 Wx=\big(P_{ad}(x_a-J_{ad}^*x_d)\big)_{a\subsetneq d}.
\]
By \eqref{eq:cons}, $\ker W=\mathcal C$.

\subsection{Approximate consistency}\label{sec:apwm}

We check the estimate on $WM$ throughout the continuation, with $m=m_2$ during a
move. At an endpoint we can use the terminal width in \eqref{eq:scales}.

At a fixed assignment at $a$ and a fixed tuple of levels, use the tensor product
of consecutive projection differences in \eqref{eq:arrslots}. On this product
$\readmap_a$ is a product of diagonal multipliers of absolute value at most one. Indeed
every pair in $\partial a$ has at least one fixed end, and $A_a$ factors over
the blocks. We claim that the product map so obtained satisfies \eqref{eq:rowse}
with $\prod_B\Lambda_B\le n^{O(m)}$. In a fixed block one may sum
\eqref{eq:aplaw} over copies of the specified assignment with exact support $T$,
using the bound of twice $n^{-|T|}P^{\binom{|T|}2}$ on their mass. The diagonal
of a projection bounds the squared norm on a single coordinate, so the sum
bounds the squared norm on all these copies. In the moving block simply use norm
one on all copies together, with $\Lambda_B=n^k$. The exponent bound follows
from \eqref{eq:apglobalwidth}, its sharper version at the endpoints, and
$hk=O(N)$.

Now take $a\subsetneq d$, $v\in\operatorname{im}P_{ad}$ and $u\in H_f$. In the
pairing of $J_{ad}v$ with $u$ in \eqref{eq:matrix}, formula \eqref{eq:pull}
allows us to replace $\readmap_dJ_{ad}v$ by $\readmap_a v$, since $\mathcal D_s[d\cup f]$
vanishes off $L_d>0$. Hence
\[
  \langle e_a v-e_dJ_{ad}v,M e_f u\rangle
      =\langle \readmap_a v,(\mathcal D_s[a\cup f]-\mathcal D_s[d\cup f])\readmap_f u\rangle.
\]
Compare both densities with $\mathcal D_s$ by Lemma~\ref{lem:boundary} and the
preceding product bound. Both reading sets have size at most $2m\le s/4$. The
assignment counts, the polynomial number of level tuples and the sum over sets
cost $n^{O(m)}$ together. Taking suprema over unit vectors gives
\begin{equation}\label{eq:apwm}
             \|WM\|\le n^{O(m)-\sigma^4 s}\le n^{-\sigma^5 s}.
\end{equation}
In particular we can take $c=\sigma^5$ in Theorem~\ref{thm:arrgap}.

\subsection{The observations and their corrections}\label{sec:ag1}

Hereafter $U$ includes the destination mask and any deletion of private
directions. In \eqref{eq:arrcover} we use the weaker bound $\|D_z U\|\le b_0
n^{-.499|z|}$.

At a level tuple $\ell$, let $E(\ell)$ be the direct sum over sets $a$, valid
assignments there and origins $(a_i,w_i,\ell_i)$ with $w_i\subseteq a_{-i}$, of
the tensor products of the coefficient spaces on the assignments $a_i$. This
convention keeps all coefficient axes, including zero columns at the
allowed origins. In a fixed block require $|a_i|+|w_i|\le t(\ell_i)$.
In a moving block require only
\[
      |w_i|\le4m,\qquad (\sigma-4\zeta)|a_i|-|w_i|
                                             \le D+\gamma\ell_i .
\]
By \eqref{eq:apomit} and Section~\ref{sec:apsizes} these tests keep
every needed column and imply the width bounds even for the slots
of zero columns. Before requiring $w_i\subseteq a_{-i}$ the
allowed domains in a block depend only on its level. Write $E=\bigoplus_{\varphi(\ell)\le0} E(\ell)$. At such
a summand the ordinary observation is
\begin{equation}\label{eq:arrordinary}
 y_\ell(x)_{a,w}
    =\left(\bigotimes_i U^{\ell_i}_{a_i,w_i;a_{-i}}\right)^* x_a.
\end{equation}
We will use these observations for the upper bound on the number of large singular values.

For the lower bound, use the corrected map $Q:E\to H$. Its column at $a$ on the
same summand is the product in \eqref{eq:arrordinary}. At $a+F$ with
$F\ne\varnothing$ disjoint from $a$, add
\begin{equation}\label{eq:arrQ}
 J_{a,a+F}\bigotimes_i
 V^{a_i}_{w_i,a_{-i}} C^{\ell_i}_{a_i,w_i}\Delta_{a_{-i}\setminus w_i,f_i}\mathcal R,
 \qquad f_i\subseteq F_{-i},\quad \bigcup_i f_i=F.
\end{equation}
Use the indicated assignment of $F$, and take $f_i=\varnothing$ in a moving
block. The term is zero if any label of $F$ is missing. We use $J_{a,a+F}$ on
the entire row space, before any restriction of its domain to
$\operatorname{im}P_{a,a+F}$. On each assignment the result is a scalar times
the product at the enlarged exterior assignments with the same differences and
the additional internal masks at $F_i$. The scalar removes the duplicate square
roots on crossing pairs within $F$. First transport to $a_{-i}+f_i$ and use the
level drop, then add the remaining exterior labels at no cost. By the one-level
restriction rule the resulting levels are bounded by $\ell_i-2|f_i|+|F_i|$.
Every block receiving a nonempty difference has full charge increment $M_0$,
while every increment is at most $M_0$. Thus the new charge is at most
$\varphi(\ell)-M_0\sum_i|f_i|$. In particular $Q$ takes values in $H$.

Here and below $m$ bounds the total tag size and, up to a constant, the number
of occupied integer charges. In particular $j=\sum_i|f_i|=O(m)$ for every
nonzero term of \eqref{eq:arrQ} by the charge drop. Constants in $O(m)$ are
uniform in the number of
blocks. For \eqref{eq:arrQ}, the preceding spread
estimate, the factors on measured pairs, all assignments on $F$ and all choices
of the $f_i$ cost at most $n^{O(j)}$ together. Indeed $hk=O(N)$, $|F|\le j$, and
the number of patterns is at most $(K2^h)^{|F|}$. The product of the numbers of
origin types, counting domains and branches but excluding values, is at most
$n^\nu$ in the boxes used below. Counts polynomial in $\log n$ for fixed $h$ can
be absorbed in this allowance. At a fixed shape the old assignments are in
orthogonal sum. Consequently
\begin{equation}\label{eq:arrQnorm}
                         \|Q\|\le n^{O(m)}.
\end{equation}

The point of \eqref{eq:arrQ} is an exact identity in \eqref{eq:lifts}.
Take a coefficient vector $u$ in the summand at $a,w,\ell$, and a reading
$Y\supseteq a$. On rows for which the labels present at $Y$ form an
assignment $y$ extending $a$, we have
\begin{equation}\label{eq:arrlifted}
 \sum_{d\subseteq Y} J_{dY}(Qu)_d
 =J_{aY}
 \left(\bigotimes_i V^{a_i}_{w_i,a_{-i}}
       C^{\ell_i}_{a_i,w_i} \mathcal R_{b_i}\right)u,
 \qquad
 b_i=\begin{cases}
 y_{-i}\setminus w_i &\text{in a fixed block},\\
 a_{-i}\setminus w_i &\text{in a moving block}.
 \end{cases}
\end{equation}
Indeed $J_{dY}J_{ad}=J_{aY}$, and the union of any chosen $f_i$ determines
$d=a+\bigcup_i f_i$ uniquely. In each fixed block sum over
$f_i\subseteq y_{-i}\setminus a_{-i}$ using
$\sum_{f\subseteq z}\Delta_{b,f}\mathcal R=\mathcal R_{b+z}$. This also explains why a
missing label contributes no difference.

\subsection{One Gram matrix per block}\label{sec:ag2}

Freeze all origins, levels, coefficient axes and tag assignments outside block
$i$. Let $A$ be their joint tag assignment and $B$ the union of the assignments
they request in block $i$. At level $j$ of this block concatenate the maps
\[
 U_{i,j}=\big[U^j_{T,w;A}: T\supseteq B,\ w\subseteq A\big]
\]
on the specified assignment at $B$ and the valid extensions of $A+B$. Invalid
extensions have zero output by the links and masks. By \eqref{eq:arrcover} the
image of $U_{i,j}$ is the corresponding slice of $\operatorname{im}P^j_{B,A}$.
Its nonzero singular values are at least $b_0^{-1/2}$.

Let $K_i$ be the Gram matrix of the concatenation over the levels in block $i$,
with identity on the frozen coefficient axes. It changes only level $i$. For two allowed level tuples $a,b$ work on their box
$\{\ell:\ell\le a\vee b\}$ with the coordinatewise order and maximum.
This box can contain tuples of positive charge. Its purpose is simply
to allow the coordinates to change in any order.

The norm bounds of Section~\ref{sec:apsizes} give $g_i\ge b_0$ with
$\|K_i\|\le g_i$ and $\prod_i g_i\le n^\nu$. Put $\delta=.4\zeta$.
We use the following comparison, proved in
Section~\ref{ang:application}.
\begin{proposition}[Product comparison]\label{prop:arrcompare}
On each such box, for $i\ne j$, and on the indicated pair of allowed
endpoints, respectively,
\begin{equation}\label{eq:arrcompare}
 \|[K_i,K_j]\|\le n^{-\delta},\qquad
 \left\|(Q^*M Q)_{ab}-(K_1\cdots K_h)_{ab}\right\|\le n^{-\delta}.
\end{equation}
\end{proposition}
In the product each intermediate level is one of the two endpoint
levels in that coordinate. To explain the comparison, fix the reading
sets at the ends of a pairing. Their common labels must agree.
Starting at these common labels, the remaining ones are introduced
in different orders by \eqref{eq:lifts} and by the product. The main
term of each calculation consists of pairing the columns with
corrections evaluated just at the common exterior labels, with an
explicit scalar for the tests within each end. A column requiring
a later label at its birth contributes only to the error. The same
calculation with only two blocks changing gives the first bound.

\subsection{Removing earlier levels}\label{sec:ag3}

Let $L_i^j$ select level $j$ in block $i$, and $D_i^{<j}$ the lower levels
there. Subtract from level $j$ its projection on the earlier columns, using
coefficients of minimum norm. The resulting change of columns and its Gram
matrix are
\begin{align}
 B_i^j&=(D_i^{<j}K_iD_i^{<j})^\dagger,\qquad
 S_i^j=L_i^j-B_i^j K_i L_i^j,\notag\\
 G_i^j&=(S_i^j)^* K_i S_i^j
    = U_{i,j}^*(I-P^{j-1}_{B,A}) U_{i,j}
       \quad\text{on the given slice}.\label{eq:arrgrade}
\end{align}
The dagger denotes the Moore--Penrose inverse, extended by zero. Use zero for a
missing lower level. Since the lower columns span the preceding true range,
$(S_i^j)^*K_iS_i^r=0$ when $j\ne r$. Also $\|B_i^j\|\le b_0$. Compressing
\eqref{eq:arrcover} by $I-P^{j-1}_{B,A}$ gives the same lower frame bound for
the new columns on the difference of the two true ranges. Thus every positive
eigenvalue of $G_i^j$ belongs to $[g_i^{-1},g_i]$.

At each allowed tuple $\ell$ put $G_i=G_i^{\ell_i}$ on $E(\ell)$, let $\Pi_i$ be
the orthogonal projection onto its kernel there, and define
\begin{equation}\label{eq:arrtestspace}
 \mathcal F_\ell=\mathbf 1_{[0,n^{-\delta/2}]}
       \left(\sum_i\Pi_i\right)E(\ell),\qquad
 r_0=\sum_\ell\dim\mathcal F_\ell .
\end{equation}
A vector in $\mathcal F_\ell$ is nearly orthogonal to every local kernel. We
compare $r_0$ with two dimensions, one for $M$ and one for the equations.

\begin{lemma}\label{lem:arrlower}
The $r_0$-th largest singular value of $M$ is at least $n^{-O(m)}$ whenever $r_0>0$.
\end{lemma}

\begin{proof}
Let $S$ on $E$ be given at tuple $\ell$ by $\prod_i S_i^{\ell_i}$ in increasing
order. Each factor can only lower its own level, so $S$ takes values in $E$. The
estimate $\|S_i^j\|\le2g_i^2$ gives $\|S\|\le n^{3\nu}$ after summing over
tuples. We claim
\begin{equation}\label{eq:arrdiagonal}
 \left\|S^*Q^*MQ S-\bigoplus_\ell G_1\cdots G_h\right\|
       \le n^{-\delta/2},\qquad
                 \|[\Pi_i,G_j]\|\le n^{-\delta/2}\quad(i\ne j).
\end{equation}
For a positive matrix $L$ with $\|L^\dagger\|\le g$, one has
$\|[L^\dagger,X]\|\le3g^2\|[L,X]\|$. On the range use the inverse identity, and
on each off-diagonal block between the range and the kernel multiply the
corresponding block of $[L,X]$ by the square of the inverse. Level selectors in
a different coordinate commute with $K_i$ and with all its indicated
compressions and inverses.

For the $(a,b)$ block, the columns of $S$ from $a,b$ land at tuples below $a,b$
respectively. Thus \eqref{eq:arrcompare} applies to every summand in the common
box. Reorder by coordinate to get the product of $(S_i^{a_i})^* K_i S_i^{b_i}$.
It vanishes off the diagonal. For the second estimate use $\Pi_i=I-G_i^\dagger
G_i$ on the indicated tuple, extending each $G_i$ by zero off its own level in
the box. For clarity, if $X$ commutes with the level selectors for block $i$,
the inverse bound gives
\[
 \|[S_i^j,X]\|\le 4g_i^3\|[K_i,X]\|,\qquad
 \|[G_i^j,X]\|\le 20g_i^6\|[K_i,X]\|.
\]
The first estimate follows by expanding $B_i^j K_i L_i^j$, and the second by
expanding the three factors in \eqref{eq:arrgrade}. Applying the latter estimate
on both sides of the basic commutator, then the inverse bound once more for
$\Pi_i$, costs at most $1600(g_i g_j)^9 n^{-\delta}$. The product reordering
uses at most three factors per coordinate. Thus all replacements and
interchanges together cost at most $n^{-\delta+30\nu}$, using $\prod g_i\le
n^\nu$ and polynomially many level tuples. This proves \eqref{eq:arrdiagonal}.

For a unit vector $v\in\mathcal F_\ell$, define $v_{h+1}=v$ and $v_i=G_i
v_{i+1}$ in decreasing order. Since $\|\Pi_i v\|\le n^{-\delta/4}$, commuting
$\Pi_i$ to the right gives
\[
 \|\Pi_i v_{i+1}\|\le n^\nu(n^{-\delta/4}+h n^{-\delta/2}),\qquad
 \|v_i\|\ge g_i^{-1}\big(\|v_{i+1}\|-\|\Pi_i v_{i+1}\|\big).
\]
It follows that $\|v_1\|\ge n^{-\nu}/2$. Thus $S^*Q^*MQ S$ is bounded below in
norm by $n^{-\nu}/3$ on $\bigoplus_\ell\mathcal F_\ell$. In particular $QS$
is injective there, and on its image $M$ is bounded below in norm by
$n^{-\nu}/(3\|QS\|^2)$. Apply \eqref{eq:arrQnorm} and the variational
principle for singular values.
\end{proof}

\subsection{What consistency implies for the observations}\label{sec:ag4}

We now prove the reverse estimate. Consistency permits us to change the set
being read before applying a local Gram matrix. For $t\le0$ define $d_t(x)$ as
follows. At one set $a$ and one tuple of charge at most $t$, take arbitrary
contractions $L_i$ into $\operatorname{im} P^{\ell_i}_{a_i,a_{-i}}$ on the given
assignments, satisfying
\[
           \|D_z L_i\|\le n^{-.498|z|}\qquad (z\text{ off }a_i).
\]
Take the norm of $(\bigotimes_i L_i)^*x_a$ in orthogonal sum over the
assignments there. The choices can depend on the assignment. Take the supremum
over these choices, sets and tuples. Put $d_t=0$ below the occupied charges.
Throughout the proof write
\[
       e_t(x)=\|Wx\|+\sum_{q<t} n^{C(t-q)}d_q(x),
\]
where $C$ is a sufficiently large fixed constant.

At $a\subseteq d$ choose origins $(d_i,w_i,\ell_i)$ with $w_i\subseteq a_{-i}$, and let
\[
                  U_{a,d}=\bigotimes_i U^{\ell_i}_{d_i,w_i;a_{-i}}.
\]
We retain the additional labels in $d\setminus a$ as coefficient labels. At
charge $t=\varphi(\ell)$,
\begin{equation}\label{eq:arrmove}
 U_{a,d}^* x_a=
     \sqrt{\chi_{d\setminus a}}\big(y_\ell(x)_{d,w}+z\big)+z',
 \qquad \|z\|\le e_t(x),\qquad \|z'\|\le b_0^h\|Wx\|.
\end{equation}
Here $\chi_{d\setminus a}$ uses just the crossing pairs within the added labels,
and invalid assignments have zero inside the parentheses. The bounds include the
orthogonal sum over assignments at $a$.

Indeed, $U_{a,d}$ lands in $\operatorname{im}P_{ad}$. Replace $x_a$ in the
pairing by $J_{ad}^*x_d$ at cost $z'$. On passing assignments,
\[
 J_{ad}U_{a,d}
  =\sqrt{\chi_{d\setminus a}}
     \bigotimes_i V^{d_i}_{w_i,d_{-i}} C^{\ell_i}_{d_i,w_i}
                       \mathcal R_{a_{-i}\setminus w_i}.
\]
Each link between new labels is counted once on the left, and the normalized
local links on the right equal one on prescribed passing pairs. The masks
compose. For $b=a_{-i}\setminus w_i$ and $s'=d_{-i}\setminus w_i$ expand
\[
        \mathcal R_b=\sum_{f\subseteq s'\setminus b}(-1)^{|f|}
                        \Delta_{s'\setminus f,f}\mathcal R .
\]
This follows by subset inversion. The empty terms give exactly
\eqref{eq:arrordinary}. When $j=\sum_i|f_i|>0$, the new charge is at most $t-j$
by the level drop, with no internal restriction needed. After rescaling by
$b_0^hP^{(1+k)j}$ these products are admissible for $d_{t-j}$. There are at most
$(hK)^j$ choices. This proves \eqref{eq:arrmove}.

\begin{lemma}\label{lem:arrtests}
For all $\ell$ of charge $t$ and every $i$,
\[
 \|\Pi_i y_\ell(x)\|\le n^C e_t(x),\qquad
 d_t(x)\le n^C\left(\max_{\varphi(\ell)\le t}\|y_\ell(x)\|+ e_t(x)\right).
\]
Moreover $\|x\|\le n^{O(m)}(\max_\ell\|y_\ell(x)\|+e_0(x))$.
\end{lemma}

\begin{proof}
Freeze the other origins as in the definition of $K_i$. In \eqref{eq:arrmove}
use $a=A+B$ and $d=A+T$ over the concatenation $U_{i,j}$, where $j=\ell_i$.
Every new label is in block $i$, so the multiplier is one. The other factors on
the left are identical for every choice of $T,w$, since their exterior requests
were retained at $A+B$. Denote the tensor product of those factors by $V$.
Consequently $y_\ell(x)$ on this slice agrees up to the indicated errors with
\[
              (U_{i,j}^*\otimes V^*)x_{A+B}.
\]
The map $U_{i,j}\Pi_i$ has image in the preceding true range by
\eqref{eq:arrgrade}. Hence $U_{i,j}\Pi_i=U_{i,j-1}Z$ with $\|Z\|\le\sqrt{b_0
g_i}$ by the lower frame bound. If that range is zero take $Z=0$. We may now
apply \eqref{eq:arrmove} to the same left side with the preceding level in block
$i$. Its ordinary observation is bounded by $b_0^h d_{t-1}(x)$. All frozen
assignments are in orthogonal sum, and all remaining domain and level choices
cost $n^{O(1)}$. This proves the first estimate.

For the second estimate lift each $L=L_i$ at its own level using the minimum
norm coefficients in \eqref{eq:arrcover}. In a block with $B=a_i$ and $y=a_{-i}$
write
\[
     L=\sum_{T\supseteq B,\,w\subseteq y}U^\ell_{T,w;y} Z_{T,w},
 \qquad \sum_{T,w} Z_{T,w}^* Z_{T,w}\preceq b_0 I .
\]
Here $\ell$ denotes the local level. These coefficients satisfy
\begin{equation}\label{eq:arrlift}
              \|D_z Z_{T,w}\|\le\sqrt{b_0}\,n^{-.495|z|}
                  \qquad (z\text{ on }X\subseteq T\setminus B).
\end{equation}
In fact the sublist with $T\supseteq B+X$ is minimum norm for its own output.
The inverse on this sublist has norm at most $\sqrt{b_0}$ by the cover at $B+X$
and preserves $X$. Subtract the complementary sublist from $L$ and apply this
inverse after the mask. For $|X|>0$ the resulting norm is bounded by
\[
 \sqrt{b_0}\left(n^{-.498|X|}
    +\sum_{T\not\supseteq X,\,w} b_0 n^{-.499|X\setminus T|}
                        \|D_{z|_T}Z_{T,w}\|\right).
\]
Induction gives \eqref{eq:arrlift}, since there are fewer than $n^{.001}$ types
and $|X\setminus T|\ge1$ in the sum.

Apply \eqref{eq:arrmove} for each product of lifted columns. The coefficient
adjoint now absorbs the potentially large multiplier, since
\[
       \left\|\sqrt{\chi_{d\setminus a}}\bigotimes_i Z_{d_i,w_i}\right\|
                      \le 2 b_0^{h/2}.
\]
To see this, square and expand the product of link factors. The squared marginal
bound for the rescaled coefficients is $n^{-.99|z|}$ by \eqref{eq:arrlift}. 
For a sign graph of matching number $r>0$, choose a cut of the blocks
retaining at least half a matching. On each side, take the row Grams of the
product map, grouping by the assigned labels. Their marginal bounds multiply.
Signs within either side are bounded factors in Lemma~\ref{lem:cut}.
Consequently the graph contributes at most $n^{-.09r}P^{2mr}\le n^{-.05r}$,
where the power of $P$ restores the factors $\kappa$ on at most $2mr$ edges.
There are at most $2^{O(mr)}$ such graphs, by
specifying the endpoints of a maximal matching and all incident edges. This
gives the displayed estimate for $m/N$ sufficiently small. Sum over the types to
obtain the bound for $d_t$.

For the full norm use the decomposition of \eqref{eq:arrslots} into consecutive
differences, bounding each projection by the corresponding tensor product of
covers. Apply \eqref{eq:arrmove} once more, allowing this time the trivial bound
$P^{m^2/2}=n^{O(m)}$ on the multiplier. Summing over sets, levels and types
proves the last assertion.
\end{proof}

\begin{theorem}\label{thm:arrgap}
Suppose $\|WM\|\le n^{-c s}$, with $c>0$ fixed and $m/s$ sufficiently small.
There is a constant $C_1$ for which $M$ has exactly $r_0$ singular values at
least $n^{-C_1 m}$, and all others are at most $n^{-cs/2}$. Moreover $\dim\ker
W\le r_0$. In case of equality, for the orthogonal projection $P_{\mathcal C}$
onto $\ker W$,
\[
                        \|(I-P_{\mathcal C})M\|\le n^{-cs/2}.
\]
\end{theorem}

\begin{proof}
Impose $y_\ell(x)\perp\mathcal F_\ell$ for each $\ell$. These are at most $r_0$
linear conditions. By \eqref{eq:arrtestspace} and Lemma~\ref{lem:arrtests},
\[
 \|y_\ell(x)\|\le n^{\delta/4}
       \left(\sum_i\|\Pi_i y_\ell(x)\|^2\right)^{1/2}
               \le n^{O(1)} e_{\varphi(\ell)}(x).
\]
The same lemma now gives $d_t(x)\le n^{O(1)} e_t(x)$. Substitution from earlier
charges costs at most $n^{O(m)}$ in all, since the decreases sum to $O(m)$ and
an integer $j$ has at most $2^j$ ordered compositions. The full norm estimate
gives $\|x\|\le n^{O(m)}\|Wx\|$.

For a sufficiently large constant $C_2$, the right singular subspace $F$ of $W$
below $n^{-C_2m}$ therefore has dimension at most $r_0$. It contains $\ker W$
and
\[
        \|\operatorname{proj}_{F^\perp} M\|\le n^{C_2m}\|WM\|
                                                     \le n^{-cs/2}.
\]
Apply Lemma~\ref{lem:arrlower}. The two counts agree, and if $\dim\ker W=r_0$
then $F=\ker W$.
\end{proof}

\subsection{The signs and the dimension of the exact kernel}\label{sec:apsigns}

Write
\begin{equation}\label{eq:apeuler}
              r=\sum_a\sum_{d\supseteq a}
                            (-1)^{|d\setminus a|}\operatorname{tr} P_{ad}.
\end{equation}
We now use the connected family from the local construction. The measured matrix
varies continuously with the projections, with the masks and the row labels
fixed. One may extend the matrices by zero to the full row spaces.

\begin{theorem}\label{thm:apsigns}
At the terminal spaces, $M$ has exactly $r$ eigenvalues at least $n^{-C_1m}$,
and all its remaining eigenvalues have absolute value at most $n^{-cs/2}$.
Moreover $\dim\ker W=r$, so the conclusion of Theorem~\ref{thm:arrgap}
concerning the projection onto $\ker W$ holds.
\end{theorem}

\begin{proof}
Begin with the retained pure coordinates in every block. A tensor of coordinates
has a fixed set $t$ of present labels with $|t|<m_2$. At a reading $a$ it occurs
only if $a\subseteq t$, the required exterior labels of every coordinate have
been measured and the visible tests and masks pass. If it occurs, its
contribution to $\operatorname{tr}P_{ad}$ is one for every $a\subseteq
d\subseteq t$ and zero otherwise. Thus \eqref{eq:apeuler} counts exactly the
occurrences at $a=t$.

On each such tensor the measured expansion sums to the full density. Indeed only
present labels can affect a link factor or the activation of an exclusion, and
their number is below the cutoff. If some test or exclusion fails on the full
tuple, the resulting matrix is zero. Otherwise its entries are the products of
the two square roots of the remaining link factors, one for each reading. This
rank-one matrix has diagonal entry one at $t$. Distinct tensors are orthogonal.
Hence the initial large eigenvalues are positive and their number is $r$.

Move one block at a time. At the start of a move restore all its separate
directions, using the charge rule for that move. By Lemma~\ref{lem:apretain}
they give identical orthogonal summands at both ends of the move, for the
measured matrix and for each $P_{ad}$. In fact the other blocks are held fixed,
and the private labels and birth levels at the two ends agree. Along the move
Theorem~\ref{thm:arrgap} with $m=m_2$ gives a common open gap on either side of
zero. The positive and negative counts beyond the gap and all ranks in
\eqref{eq:apeuler} are constant. Remove the identical summands at the two ends.
This preserves the asserted counts between successive retained systems. In the
first application use Theorem~\ref{thm:arrgap} once more on the terminal spaces
with $m=m_1$. There is no change in the count, since the bound on the small
singular values is unchanged and the threshold for large ones has only
increased.

It remains to show $\dim\ker W\ge r$. Work first on the finite approximations
with common bases after deletion. At a fixed reading $a$, tensor those bases,
keeping the allowed assignments and level tuples. Group the resulting basis
vectors by the union $t$ of their internal birth tags. The subspaces so obtained
satisfy
\[
         \operatorname{im}P_{ad}
             =\bigoplus_{t\supseteq d} L_{a,t}.
\]
This is an algebraic direct sum, since the sublists for all $d$ use the same
level cutoff. In particular $r=\sum_a\dim L_{a,a}$ by inclusion and exclusion.

To specify an array in the kernel, choose its evaluations on each $L_{a,a}$
freely. In decreasing order of $|a|$, prescribe on $v\in L_{a,t}$ with
$a\subsetneq t$ the evaluation already defined at $t$ on $J_{at}v$. Every
equation holds, since $J_{ad}v\in\operatorname{im}P_{dt}$ for $a\subseteq
d\subseteq t$ and the transports compose. These choices therefore give exactly
$r$ independent parameters. All ranks of the approximations are fixed and their
projections converge. In convergent orthonormal coordinates the limiting map
cannot have larger rank, so $\dim\ker W\ge r$. The reverse inequality follows
from Theorem~\ref{thm:arrgap}.
\end{proof}

\begin{proof}[Completion of the proof of Lemma~\ref{lem:rank}]
Prescribe the factors of the input products at level zero in their respective
blocks. Their clipped products after the initial mask belong to $H_\varnothing$.
Prescribing any additional $|z|\le A_*$ labels by restriction raises the sum of
the levels by at most $|z|$. The charge cutoff in \eqref{eq:arrslots} therefore
gives \eqref{eq:input}. The new exclusion list has cost at most $n^{-.97D}$, and
summing the clipping losses over the fixed number of blocks gives $\mu\{w<1\}\le
n^{-.04D}$.

Take $\nu=\prod_B \nu_B$ from \eqref{eq:aplaw}. For an orthonormal basis of $H$
use product bases of the level differences on each assignment in
\eqref{eq:arrslots}. Their images under $\readmap$ are products by the factorization
used in Section~\ref{sec:apwm}. Before summing over copies, the tensor bound
from \eqref{eq:aplaw} gives $|(\readmap v)(x)|^2\le n^{O(m)}\nu(x)$ for each such basis
element $v$. There are $n^{O(m)}$ basis elements. Cauchy--Schwarz now gives
\eqref{eq:ref}. All constants in these exponents can be bounded in terms of
$C_0$ alone, since the occupied widths and charge depths are below $m$.

Finally apply Theorem~\ref{thm:apsigns} and \eqref{eq:apwm}. For sufficiently
small $\sigma$, the constant $C_1$ there is less than $A=\sigma^{-10}$ and
$\sigma^5s/2\ge m/A$. This proves both estimates in \eqref{eq:rankconcl}.
\end{proof}

\clearpage
\appendix
\section{Comparing products of local tests}\label{ang:section}

The measured form first lifts both columns to a larger set of
positions. A product of local Gram matrices changes one block at
a time. We show that, up to a small error in operator norm, both
computations can stop at the labels common to the two ends. The
columns may be chosen after seeing all the edge tables.

We first state the two results needed in the main text,
Propositions~\ref{ang:columns} and~\ref{ang:compare}.
The proof of the first constructs a correction for each column.
The proof of the second shows how to sum their pairings. We apply
the two results to the actual product of Gram matrices in
Section~\ref{ang:application}.

\subsection{The two estimates}\label{ang:statement}

We use the site estimate \eqref{eq:site}, with $\eta=0$ at missing
endpoints. All products in this section use pairs between distinct
blocks, and $J$ denotes a square root of a product of $\chi$.
Measured sets, including the fixed exterior data, have size at
most $s$. Put
\[
 \rho=10^{-5},\quad \lambda=\sigma^{17},\quad
 \zeta=2\cdot10^{-12}\sigma,\quad
 k+2s\le\lambda N,\quad s\log_2(eK/s)\le\lambda N .
\]
The two inequalities follow from our choice of sizes. We distinguish
the rates for prescriptions from those for the correction.
\[
 p_0=n^{-1+\sigma+\zeta},\quad p_+=p_0 n^{1000\lambda},\quad
 p_*=n^{-1+\sigma+4\zeta},\qquad
 q=n^{-1+\rho},\quad q_R=n^{-1+4\rho}.
\]

A map $C$ is \emph{spread} at rate $p_0$ on a set of positions if
$\|D_x C\|^2\le p_0^{|x|}$ there, including the empty prescription. A map
preserves a tag if it acts in direct sum over assignments on that tag,
with the same assignment on the input and output. We call
$[T_d]_d$ a row of maps when it acts by $(x_d)_d\mapsto\sum_d T_dx_d$,
and a stack when it acts by $x\mapsto(T_dx)_d$. Their squared
norms are $\|\sum_d T_dT_d^*\|$ and $\|\sum_d T_d^*T_d\|$ respectively.

\paragraph{The local data.}
A column is indexed by its origin $(S,w)$, an internal tag $S$ and
an exterior assignment $w$. Additional indices such as the level
will be fixed throughout each estimate. Let $C=C_{S,w}$ preserve $S$
and be spread at rate $p_0$ off it. Rows are available at $w$ and pass
all tests to $w$ at present endpoints. Use $\pi_w$ for availability.
Private rows have their own exterior prescription, required to be
contained in $w$. Write $F$ for the projection onto the private axes
of this origin through the given level, and $\widehat C=(I-F)C$.
We may include in $F$ any further private axes carrying just $S$
and first available at $w$. A link $J_y$ tests the new exterior
labels $y$ against positions off $S$. Indeed, in the normalized
transport of \eqref{eq:column}, all factors to the tag reduce to
success indicators. We use full links and their restrictions to
subsets of positions, including the links of an ordered product. Allow
$n^{30\lambda}$ choices of domains and restrictions in any one block.
This counts domains, with the assignments allowed to vary freely.
Indeed we only need a fixed number of exterior and internal subsets,
and choices of order on the blocks. The number of subsets of at most
$s$ exterior positions is at most $(eK/s)^s$.

We need one further property, which concerns columns with later origins.
Put $p_1=p_0n^{2\lambda}$ and $Q_0=n^{-1+.0005\rho}$. For each fresh exterior
domain of size $\ell>0$ require the horizontal concatenation
\begin{equation}\label{ang:cap}
 \left[ Q_0^{\ell/2}\pi_w J_u\widehat C_{S,w+u} \right]_u
 \quad\text{to be spread at rate $p_1$ off $S$.}
\end{equation}
After applying $p_1^{-|z|/2}D_z$ at any prescription
off $S$, this row is still spread at rate $p_1$ on the remaining
positions.
The assignments $u$ run over the fresh domain, with level and branch
fixed. Here $+$ denotes disjoint union. The full link is used in
\eqref{ang:cap}. This is precisely \eqref{eq:localcap}, since
on the rows of the later column $(V^S_{w,w+u})^*$ acts by
$\pi_w J_u$ and kills the private coordinates first available
at $w+u$. The assumption holds at every earlier assignment $w$,
including one obtained by fixing just some of the later labels.
We call the labels $u$ used in the origin $w+u$ \emph{birth labels}
relative to $w$. The usefulness of the cap is that $Q_0$ is larger
than $p_*$. Thus replacing $Q_0$ by $p_*$ in this row gives a
gain exponential in $\ell$.

We choose a correction $\mathcal R_y=\sum_{u\subseteq y}\mathcal U_u$ on each coefficient
space, with $\mathcal U_\varnothing=I$. The correction preserves the tag.
Write $\Delta_{y,f}\mathcal R=\sum_{u\subseteq f}(-1)^{|f\sm u|}\mathcal R_{y+u}$ for a
difference on fresh labels.

\begin{proposition}[Corrected columns]\label{ang:columns}
The corrections can be chosen continuously,
equivariantly under changes of orthonormal bases and compatibly with
orthogonal reducing sums. At $C=C_{S,w}$, for any prescription
$x$ off $S$, they satisfy
\begin{align}
 \sum_{u\ne\varnothing} q_R^{|u|}\rank \mathcal U_u
   &\le n^{-.03}\tr C^*(I-F)C ,\label{ang:rank}\\
 \|D_xJ_v C \mathcal R_y\|^2 &\le (1+n^{-\rho})p_+^{|x|},
                  \qquad v\subseteq y,\label{ang:spread}\\
 \sum_{f\ne\varnothing}q^{|f|}
  (\Delta_{y,f}\mathcal R)^* C^*D_x J_{v_f}^2 C\,\Delta_{y,f}\mathcal R
   &\preceq n^{-2\rho}p_+^{|x|} I,\qquad v_f\subseteq y+f .
 \label{ang:diff}
\end{align}
The last two estimates hold also with $D_xJ_v C$ replaced by identity
and $x$ empty. The rank estimate holds on every reducing summand.
\end{proposition}

\paragraph{The two pairings.}
Fix the common positions and their labels. The new tags on the two sides
are $A$ and $B$. Their assignments are $a,b$. A larger measured set can
have further positions $E$ tagged on neither side. Write $X$ for all remaining positions.
At block $i$ the first column uses an origin with exterior
prescription $w_i+v_i$, where $w_i$ is taken from the common
labels and $v_i\subseteq a_{-i}$.
Here $a_{-i}$ omits block $i$. Its tag $S_i$ consists of the common
internal positions and $A_i$. Let $g_i$ be the common exterior labels
beyond $w_i$, and $y_i$ the list of new exterior labels.
There are two choices.
\begin{itemize}
\item In the full pairing $y_i=(a+b+e)_{-i}$. Only present labels are
included. One designated block may omit $b,e$ in its first correction
and $a,e$ in its second.
\item In an ordered pairing $E=\varnothing$ and
$y_i=b_{<i}+a_{>i}$, in the specified order of the changing blocks.
Treat the measured labels of unchanged blocks as common and use
only the rows of the changing blocks.
\end{itemize}
We require $v_i\subseteq y_i$ and likewise
$v'_i\subseteq b_{-i}\cap y_i$ for the second column. A later birth
means that some $v_i$ or $v'_i$ is nonempty. All these domains are
fixed before taking the matrix on assignments. Put
\[
 U_i=J_{g_i}\Lambda_{v_i}\pi_{w_i} C_{S_i,w_i+v_i}
 \mathcal R_{g_i+(y_i\sm v_i)},\qquad U=\bigotimes_i U_i ,
\]
on the assignment slice $a_i$, with the stated omissions. Define $V$
on the second side in the same way. Here $\Lambda_{v_i}=p^{t/2}$
on rows with $t$ present pairs
from $v_i$ off the tag in block $i$. This cancels one square root at
each already tested pair. We allow a fixed diagonal contraction in
each block, independent of $a,b,e$. The coefficient lists at the two
endpoints may be restricted separately. At the outset one can require all
labels of $A+B$ present on both maps. Each such label is already
required by one of the two tags.

Write $\chi_A,\chi_B$ for the internal products on $A,B$.
Let $\chi_{\rm new}$ test all pairs across $A,B$, from $E$ to $A+B$
and within $E$, and from $A+B+E$ to $X$. In the ordered case keep
only the pairs $A_j,B_i$ with $j>i$ and those from $y_i$ to $X_i$.
On $X$ allow a polynomial $\mathcal P=\sum_H c_H\eta_H$ supported on
graphs of maximum degree at most $s$, with coefficients independent
of $a,b,e$ and $|c_H|\le\kappa^{|H|}$.
Finally $\mathcal A$ excludes a fixed sublist of the public
failures. Each uses measured positions and at most one further
block. The sublist is chosen before varying $a,b,e$. The public
list is admissible in the sense of \eqref{eq:cost} and the common
labels alone contain no exclusion.

\begin{proposition}[Comparison]\label{ang:compare}
The corrections in Proposition~\ref{ang:columns} can be chosen with the
following additional property. The matrix on
the assignment spaces $a,b$ with entries
\begin{equation}\label{ang:pair}
 \sqrt{\chi_A(a)\chi_B(b)}
 \sum_e U^*D_e^{=}\,\mathcal A\,\chi_{\rm new}\,\mathcal P\, V
\end{equation}
differs in norm by at most $n^{-\zeta}$ from zero if any later birth
is used. Otherwise it differs by at most $n^{-\zeta}$ from
\begin{equation}\label{ang:stop}
 c_\varnothing\sqrt{\chi_A(a)\chi_B(b)}\,
 (U^0)^* V^0 ,
\end{equation}
where both columns retain just their earlier arguments $g_i$ in the
corrections. In \eqref{ang:pair} the sum is over all outcomes on
$E$, with $D_e^{=}$ selecting the exact outcome, including absence. No public row factor is needed in
\eqref{ang:stop}.
\end{proposition}

\paragraph{Why require spread of a whole row?}
Consider two single positions at $p=1/2$. Write $E_{ab}$ for their
edge table and take arbitrary signs $s_{ab}$. On the first side use
$e_a$ on the first position and the vector
$(s_{ab}E_{ab}/\sqrt n)_b$ on the second, born at the exterior label
$a$. On the other side use $(s_{ab}E_{ab}/\sqrt n)_a$ on the first
position and $e_b$ on the second. Every individual column has the
required spread. The ordinary link estimates hold with identity
corrections since the only link to an untagged position has already
been tested at birth.

In the full pairing the two birth factors cancel the normalization
of the edge. The result is the matrix $(E_{ab}/n)_{a,b}$, of norm
at least $1/2-o(1)$ by testing on constant vectors. But at a fixed
$b$ the squared norm of the row in \eqref{ang:cap} is
$Q_0\deg(b)/(pn)$, much larger than $p_1$. This violation persists
even if the row without the prescription is a contraction.
Indeed with independent random signs the expected trace of the
squared Gram matrix of $(s_{ab}E_{ab}/\sqrt n)_{a,b}$ is at most
$2n$, since products from four distinct corners have mean zero.
Thus signs can be chosen so that before prescribing $b$ the
squared norm in \eqref{ang:cap} is at most $Q_0\sqrt{2n}/p=o(1)$.

\paragraph{Where cancellation is needed.}
Take $r$ measured positions with assignment $d$
in the first column, each with a sign to a distinct position in a
receiving block. The second column pays $p_+^{r/2}$ for its masks
at $d$. Simply summing the squared norms of the resulting stack
costs $(np_+)^r>1$. Instead, if the signs $M_d$ multiply a receiving
column $Z$, the squared norm we need to estimate has the form
\[
       \left\|\sum_d p_+^r M_d Z Z^* M_d\right\|.
\]
A large norm would mean that many of these images point in the
same direction. We will use the corrections to rule this out, even
when several receiving blocks use the same $d$. At later births
\eqref{ang:cap} supplies a similar gain. The remaining task will
be to find enough labels of these two kinds and to keep the gain
through the clique weights.
\subsection{An estimate for sign products}\label{ang:signs}

In a sign expansion count a graph $H$ with weight $\kappa^{|H|}$.
The total weight of choices from $t$ possible edges is $p^{-t}$.
We use repeatedly the following two counts. On at most $aN$
positions, graphs of matching number $j\ge1$ have total weight at most
$n^{3aj}$. On $K$ positions, if all degrees are at most $s$, the
corresponding bound is $n^{5\lambda j}$. Indeed the two ends of a
maximal matching form a cover. Per cover vertex the first count costs
$p^{-aN}$, the second at most
$p^{-s}(eK/s)^s$. The choices of the vertices cost $K^{2j}$.
We use these bounds for fixed $a>0$ and $N$ sufficiently large.

A signed cut controls averages over spread assignments. We need a
pointwise version in which a large value is charged to a partial
assignment. Semidefinite duality gives exactly this statement.

\begin{lemma}[Sign certificates]\label{ang:signed}
Let $W$ be spread at rate at most $n^{-.999}$ and let $M_y$ be a
bipartite sign product from exterior labels $y$ to its rows, of matching
number $j>0$. Put $\omega=n^{-1+60\rho}$. There are positive matrices
$T_u$ at partial assignments, including the empty one, with
\begin{equation}\label{ang:sg}
 \pm W^* M_y W\preceq\sum_{u\subseteq y}T_u,\qquad
 \sum_u\omega^{|u|}T_u\preceq 2n^{-.18j}I.
\end{equation}
Alternatively, with an added $3n^{-.02j}I$ on the first right side,
the second right side can be replaced by $2n^{-.14j}W^*W$.
The choices have the regularity of Proposition~\ref{ang:columns}.
\end{lemma}

\begin{proof}
Minimize the scalar in the second bound. Strict feasibility holds by
using positive scalar matrices. The semidefinite dual maximizes
\[
 \sum_{y,\epsilon=\pm1}\epsilon\,\tr X_y^\epsilon W^*M_yW,\qquad
 \sum_{y\supseteq u,\epsilon}X_y^\epsilon\preceq
 \omega^{|u|}\Omega,\qquad
 X_y^\epsilon,\Omega\succeq0,\quad \tr\Omega=1.
\]
Write $X_y^\epsilon=\Omega^{1/2}B_y^\epsilon\Omega^{1/2}$ on the
support. If $\Omega=\sum_i t_i e_i e_i^*$, take
$\psi=\sum_i\sqrt{t_i}\,e_i\otimes e_i$. Then the objective is
the quadratic form at $\psi$ of
\[
 \sum_{x,y,\epsilon}\epsilon M_y(x)\,
               (W^*D_x^{=}W)\otimes B_y^\epsilon ,
\]
where $D_x^{=}$ selects a complete row outcome $x$, including
which labels are absent. Both families obey the
prescription bound in Lemma~\ref{lem:cut}. The lemma gives the
bound $n^{-.18j}$, which is attained or improved by the primal
since its sublevel sets are compact.

For clarity, equality of the two optimal values here follows
directly from separation. For any scalar below the minimum,
separate the cone of tuples
\[
       \left(\left(\sum_{u\subseteq y}T_u\right)_{y,\epsilon},
                    -\sum_u\omega^{|u|}T_u\right),\qquad T_u\succeq0,
\]
from the open set of tuples strictly dominating
$\big((\epsilon W^*M_yW)_{y,\epsilon},-tI\big)$, where $t$
is that scalar. The separating functional is positive in every
coordinate. Its value on the cone is nonpositive, giving exactly
the displayed dual inequalities. The last matrix $\Omega$ is
nonzero since the inequality at the empty assignment would
otherwise force every $X_y^\epsilon$ to vanish. Divide by its
trace and let $t$ increase to the minimum.

To choose continuously, allow twice this bound and minimize
$\sum_u\tr T_u^2$. The feasible sets are compact and there is strict
slack after adding sufficiently small positive scalar matrices to a
solution at the original bound. Approximating any competitor by a
strictly feasible one proves continuity by subsequences and uniqueness.
Uniqueness gives
equivariance and, by reflection in a reducing space, block diagonality.
The objective and constraints then separate over the blocks.
For the relative estimate compress on both sides by
$L=\phi(n^{.04j}W^*W)$, where $\phi(t)=\min(1,(t-1)_+)$.
Use $\|W(I-L)\|\le\sqrt2 n^{-.02j}$ and $L^2\preceq n^{.04j}W^*W$.
\end{proof}

Two consequences will be used. First, for product maps spread on all
endpoints and a graph $H$ between blocks of matching number $j$,
\begin{equation}\label{ang:cut}
 \left\|(\bigotimes_i U_i)^*\eta_H
                  (\bigotimes_i V_i)\right\|\le 4 n^{-.09j}.
\end{equation}
Choose a cut of the blocks retaining at least half a matching. The
internal signs on each shore are diagonal contractions that preserve
spread. On each shore use the horizontal concatenation of the two
maps divided by $\sqrt2$. Apply Lemma~\ref{lem:cut} to the positive
row effects of these concatenations and take the desired submatrix.

Second, \eqref{ang:sg} applies to $M_dM_{d'}$ for $d,d'$ differing at
every incident position, including further links from disjoint
exterior positions. Give the two copies disjoint alphabets by independently
coloring the labels red or blue at each position. In the squared sums
the averaged cover labels can first be restored to their full alphabets
by positivity. Distinct colors at noncover positions ensure the singleton
in \eqref{eq:mate}. Extend the certificates by zero outside their
alphabets, average, and multiply by $4^{|\dom d|}$, the inverse probability
of the prescribed colors on the two copies. This costs at most
$n^{2\lambda}$ in the weighted sum when $|\dom d|\le s$.
We may symmetrize in the copies.
\subsection{Correcting a link}\label{ang:inverse}

A link to a fixed exterior assignment $y$ may greatly enlarge
a column on a few coefficient directions. We first put the tests
that detect such directions into a positive matrix $N_y$. Its inverse
would correct the links. To pay for the additional column ranges
we also need \eqref{ang:rank}. We therefore truncate the coefficients
while solving the inverse equation.

Fix an origin and an assignment of its tag. We collect positive
matrices $\Gamma_u$ at nonempty exterior assignments with
\begin{equation}\label{ang:budget}
 \sum_{u\ne\varnothing}\omega^{|u|}\Gamma_u
    \preceq n^{-.035}\widehat C^*\widehat C .
\end{equation}
For the ordinary links we can arrange
\begin{equation}\label{ang:ord}
 C^*D_x J_y^2 C\preceq(1+n^{-.01}) p_+^{|x|}
                  \left(I+\sum_{\varnothing\ne u\subseteq y}\Gamma_u\right)
\end{equation}
using only $n^{-.1}\widehat C^*\widehat C$ of this budget.
Indeed, apply the relative sign certificate to
$p_0^{-|x|/2}D_x\widehat C$ in the expansion off $\dom x$ for graphs
of matching number $j\ge j_0=\max(1,100|x|)$. Add the nonempty
certificates with their weights. For the budget use
$\sum_x p_0^{-|x|}\widehat C^*D_x\widehat C
 \preceq n^{|x|}\widehat C^*\widehat C$ on each fixed domain,
$n^{3\lambda j}$ for the graphs and $n^{O(\lambda)}$ for domains.
The empty certificates and scalar errors sum to at most $n^{-.015j_0}I$
at a fixed prescription. For $x=\varnothing$ the constant term is
$C^*C\preceq I$ and every other term kills $F$. For $|x|>0$ the
smaller graphs cost at most $n^{4\lambda j_0}$, and restoring the
pairs at $x$ costs $p^{-s|x|}\le n^{\lambda|x|}$. This proves
\eqref{ang:ord}. We reserve the rest of \eqref{ang:budget} for two
tests described below.

For any such collection set
\[
 A_u=\sum_{v\supseteq u,\,v\ne\varnothing}
                  \omega^{|v\sm u|}\Gamma_v,\quad
 N_y=I+\sum_{\varnothing\ne u\subseteq y}A_u,\quad
 W_y=\big(I,(\one_{\{u\subseteq y\}} A_u^{1/2})_{u\ne\varnothing}
                                           \big)^{\mathsf T}.
\]
Thus $W_y^*W_z=N_z$ whenever $z\subseteq y$. Each charge at $v$ also contributes to every smaller assignment $u$.
This will pay for the differences of the inverse. Put $Q=n^{-1+12\rho}$.
Counting subsets of each $v$ gives, even for $u=\varnothing$,
\begin{equation}\label{ang:growth}
 \sum_{|d|=j}Q^j A_{u+d}\preceq
 \binom{s}{j}(Q/\omega)^jA_u\preceq n^{-47\rho j} A_u
 \qquad(j\ge1).
\end{equation}
All extension sums use fresh positions.

\paragraph{An energy estimate.}
At a base $y$ put $v_f=\Delta_{y,f}v$ for a vector-valued function
of the assignment. The following calculation works also for arbitrary
vectors $v_f$, since they specify that function by subset summation.
We have
\begin{align*}
 \Delta_{y,f}(Wv)&=W_{y+f}v_f+e_f,\\
 \Delta_{y,f}(Nv)&=N_{y+f}v_f+W_{y+f}^*e_f .
\end{align*}
The second equality follows from the first by multiplication by
$W_{y+f}^*$. For any $0<b\le Q$,
\begin{equation}\label{ang:energy}
 \sum_f b^{|f|}\|e_f\|^2\le n^{-44\rho}
 \sum_e b^{|e|}\sum_{u\subseteq y+e}\|A_u^{1/2}v_e\|^2 .
\end{equation}
Indeed the coordinate $u+g$ of $e_f$, for $u\subseteq y$ and
$\varnothing\ne g\subseteq f$, is
$A_{u+g}^{1/2}\sum_{e\subsetneq f,\,e\cup g=f}v_e$.
All other coordinates vanish. Apply Cauchy--Schwarz at cost $2^s$.
For fixed $e$, write $g=g'+d$ with $g'\subseteq e$ and
$d=f\sm e\ne\varnothing$. Sum first on $d$ by \eqref{ang:growth}
and then on $g',u$. This proves \eqref{ang:energy}.

For example, write $\|x\|_N^2=x^*Nx$. If $A_\varnothing\preceq I$
then the inner sum on the right is at most $\|v_e\|_{N_{y+e}}^2$.
For $v(z)=N_z^{-1}a$ the nonempty differences of $Nv$ vanish, so
$\|v_f\|_{N_{y+f}}\le\|e_f\|$ for $f\ne\varnothing$. Absorbing in
\eqref{ang:energy} gives
\begin{equation}\label{ang:shift}
 \sum_{f\ne\varnothing} Q^{|f|}
 \|(\Delta_{y,f}N^{-1})a\|_{N_{y+f}}^2
 \le 2 n^{-44\rho}\|a\|_{N_y^{-1}}^2 .
\end{equation}

\paragraph{Truncating the inverse.}
Start with $\mathcal U_\varnothing=I$ and go in order of increasing $|f|$.
The inverse equation would set the nonempty differences of $Nv$
equal to zero. Accordingly, at $y=\varnothing$ set
$\mathcal U_f^\circ x=-N_f^{-1}W_f^* e_f$, using $v_e=\mathcal U_e x$ for $e\subsetneq f$.
Only those earlier coefficients enter $e_f$. Put
\[
 T_f=(\mathcal U_f^\circ)^*N_f \mathcal U_f^\circ,\qquad
 \mathcal U_f=\mathcal U_f^\circ\phi(n^{6\rho |f|}T_f),\qquad Z_f=\mathcal U_f-\mathcal U_f^\circ .
\]
Then $\mathcal U_f^*N_f\mathcal U_f\preceq T_f$,
$\|N_f^{1/2}Z_f\|^2\le 2n^{-6\rho|f|}$ and
$\rank \mathcal U_f\le n^{6\rho|f|}\tr T_f$. Apply \eqref{ang:energy} to
$v_e=\mathcal U_e x$ and sum over an orthonormal basis of $x$. As before,
$\|\mathcal U_f^\circ x\|_{N_f}\le\|e_f\|$. Absorbing gives
$\sum_{f\ne\varnothing}Q^{|f|}\tr T_f
 \le 2n^{-44\rho}\tr A_\varnothing$. This proves \eqref{ang:rank}.

For $\mathcal R_y=\sum_{u\subseteq y}\mathcal U_u$ the difference of $N\mathcal R$ at the empty
base on $f$ is exactly $N_fZ_f$, with $Z_\varnothing=I$. Thus
\[
 \mathcal R_y=N_y^{-1}\sum_{u\subseteq y} N_u Z_u .
\]
In particular $\|N_y^{1/2}\mathcal R_y\|\le1+n^{-2\rho}$ by monotonicity.
For $T_{y,f}=\Delta_{y,f}\mathcal R$ we also have
\begin{equation}\label{ang:both}
 \sum_{f\ne\varnothing}q^{|f|}T_{y,f}^*N_{y+f}T_{y,f}\preceq n^{-3\rho}I,
 \qquad
 \sum_{f\ne\varnothing}q^{|f|}N_y^{1/2}T_{y,f}T_{y,f}^*N_y^{1/2}
       \preceq n^{-3\rho}I .
\end{equation}
Indeed the summands of $T_{y,f}$ are
\[
  (\Delta_{y+g,f\sm g}N^{-1}) N_{u+g} Z_{u+g},
                   \qquad u\subseteq y,\quad g\subseteq f .
\]
For the first bound apply \eqref{ang:shift} at $y+g$. For the transpose
use the same estimate with input $N_y^{1/2}x$, since
$N_{u+g}\preceq N_{y+f}$. An empty remaining difference costs one
by monotonicity. In either case the bound after Cauchy--Schwarz is at
most
\[
 4^{s}\sum_{u\subseteq y} 2 n^{-6\rho |u|}
 \left(2n^{-44\rho}+2\sum_{j\ge1}K^j n^{-5\rho j}\right).
\]
Here a nonempty $g$ of size $j$ costs at most $K^jn^j$ choices, with
weight $q^j n^{-6\rho j}$. This proves \eqref{ang:both}. Together
with \eqref{ang:ord} these estimates prove
Proposition~\ref{ang:columns} for every allowed enlargement of the
collection. All the operations respect the stated regularity.

We record a convention for products of difference estimates. Suppose
several factors take differences on overlapping domains with union
of size $t$. Give every position to its first occurrence and sum in
reverse order. At one factor expand the difference on the positions
already assigned elsewhere as a sum at alternative bases. By
monotonicity the original base metric in the second bound of
\eqref{ang:both} can be retained, and so can the original base metric
in the first. Thus for either squared effect the weighted positive sum
for a tensor product costs at most $3^h4^{ht}$, using $q$ just once
per label, with empty differences allowed. Each step is a positive
operator inequality before tensoring with the earlier factors.
\subsection{Two estimates for a row of operators}\label{ang:tests}

Here we finish specifying $\Gamma$. Suppose we prescribe some positions
$z$ at a receiving block and want a gain for $\ell$ incoming labels. Using
a separate test at every $z$ might cost $n^{|z|}$. We instead include
the average test, and later estimate the exceptional part in the same
average.

For each $1\le \ell\le s$ and $z$ we construct positive matrices $K_{\ell,z,u}$
at nonempty assignments with
\begin{equation}\label{ang:kb}
 \sum_u\omega^{|u|}K_{\ell,z,u}
 \preceq n^{-.06\max(1,\ell/10)}p_0^{-|z|}
          \widehat C^*D_z\widehat C .
\end{equation}
Let $B_{\ell,z,y}$ be formed from them just as $N_y-I$ is formed
from $\Gamma$. Add $\sum_{\ell,z} n^{.002\ell}p_0^{|z|} K_{\ell,z,u}$ to
$\Gamma_u$. This fits \eqref{ang:budget} by summing $D_z$ on each
domain and counting the $2^k$ domains. Thus, on each fixed domain,
\begin{equation}\label{ang:small}
 \sum_z p_0^{|z|} B_{\ell,z,y}\preceq n^{-.002\ell}N_y.
\end{equation}
Use the notation
\[
 L_{\ell,z,y}=(N_y+B_{\ell,z,y})^{-1/2},\qquad
 Z_{\ell,z,y}=p_+^{-|z|/2} D_z J_g C L_{\ell,z,y},\quad g\subseteq y.
\]
All such maps have norm at most $\sqrt2$ and the corresponding
spread bound on further positions, by \eqref{ang:ord}.
The same holds with $B=0$. Both tests below add to the same
$K_{\ell,z,u}$. Their construction uses only the given columns, before
$N$ or $\mathcal R$ has been chosen.

\begin{lemma}[Matched signs]\label{ang:rotation}
In several blocks take fixed prescriptions $z_i$, bases $g_i$ and
origins. Let $r$ new exterior positions be matched to distinct
unprescribed internal positions off the tags. Write $\ell_i$ for their
matching counts by block, keeping only blocks with positive count.
At assignment $d$ of these $r$ positions let $M_{i,d}$ be a sign
product into block $i$ containing the designated edges, with all
internal ends off the tag and the prescription. Set
\[
 Z_d=\bigotimes_i M_{i,d}\, Z_{\ell_i,z_i,g_i+d_i},
\]
where $d_i$ includes the incident labels and may ignore the others.
Each $J_{g_i}$ may use a subset of its links. We can ensure
\begin{equation}\label{ang:rot}
 \left\|\sum_d p_*^r Z_d Z_d^*\right\|\le n^{-\rho r}.
\end{equation}
\end{lemma}

\begin{proof}
The squared row norm is also the norm of its Gram matrix on the
assignments $d$. An off-diagonal entry involves two copies of the
sign graph. We first estimate an entry for fully differing assignments.
To do this we allow a further inverse on each side depending on
the other assignment. We then show that inserting these inverses
changes the whole Gram matrix very little.

Fix $\ell,z$ and an incident
graph of matching number $j\ge\max(1,\ell/10)$. Apply the two-copy
certificate to $W=p_0^{-|z|/2}D_z\widehat C$ and the two copies of
this graph. Include the expansion of $J_g^2$ off $\dom z$, with
the link on these remaining positions denoted by $J'_g$.
For $d,d'$ differing throughout their incident domain this gives
\begin{align}
 \pm W^*(J'_g)^2 M_d M_{d'} W
 &\preceq 4 n^{-.019j}I+
    \sum_{u\subseteq d,\,v\subseteq d',\,w\subseteq g} T_{u,v,w},
       \label{ang:two}\\
 \sum_{u,v,w}\omega^{|u|+|v|+|w|} T_{u,v,w}
 &\preceq n^{-.12j} W^*W .\nonumber
\end{align}
Indeed a common graph of matching number $j'$ gives a combined
matching of size at least $\max(j,j')$. The cost of summing its
weight is at most $n^{3\lambda j'}$ for $j'>0$, besides the coloring
cost $n^{2\lambda}$. The terms are symmetric in $u,v$. Add
\[
                 n^{.05j}\sum_v\omega^{|v|} T_{u,v,w}
      \quad\text{to }K_{\ell,z,u+w}\quad (u+w\ne\varnothing).
\]
The $n^{3\lambda j}$ graph count and $n^{O(\lambda)}$ choices
of domains leave room in \eqref{ang:kb}.

Write $L_d=L_{\ell,z,g+d}$ for this block. For fixed $d$ put
\[
 H_v(d)=n^{.02j}
        \sum_{u\subseteq d,\,w\subseteq g} L_d T_{u,v,w}L_d .
\]
The sum with weights $\omega^{|v|}$ is at most $n^{-.029j}I$.
Indeed the part with $u+w\ne\varnothing$ is bounded by
$n^{-.03j} L_d B_{\ell,z,g+d} L_d\preceq n^{-.03j}I$.
The part with $u+w=\varnothing$ uses \eqref{ang:two} directly. Use $H_v(d)$,
$v\ne\varnothing$, in place of $\Gamma_v$ to form a new metric
as in Section~\ref{ang:inverse}. Denote its inverse at $d'$ by
$S_d(d')$. This is an auxiliary inverse, with no rank truncation.
With $Z_d^{\rm loc}=M_d Z_{\ell,z,g+d}$ we get
\begin{equation}\label{ang:rotloc}
 \| S_d(d')^*(Z_d^{\rm loc})^* Z_{d'}^{\rm loc} S_{d'}(d)\|
       \le n^{-.017j}.
\end{equation}
Indeed if $\pm S\preceq T$ then $|x^*S y|^2\le(x^*T x)(y^*T y)$.
Compress the right side of \eqref{ang:two} by $L_d$ on the first
argument and by $L_{d'}$ on the second. On the first it is bounded
by $5 n^{-.019j}S_d(d')^{-1}$, and on the second by the reverse
bound. The missing link factors at $z$ cost at most
$p^{-s|z|}(p_0/p_+)^{|z|}\le1$. The nonempty sign product kills $F$.

We next control the errors from the extra inverses. An error on
a few labels will be bounded by the Gram matrix with just those
labels fixed. Normalize the local maps by $\sqrt2$ to be contractions. Restrict the original graph to any subset of
$v$ of the $r$ exterior positions, keeping the original $\ell_i$ and
dropping deleted labels from the metrics. Form the positive Gram matrix
$G_{d,d'}=p_*^v Z_d^*Z_{d'}$ for this restriction. Put
\[
 a=\lfloor r/10\rfloor,\qquad H(v)=(np_*)^v n^{-2\rho(v-a)_+}.
\]
Choose the subset maximizing $\|G\|/H(v)$.
Suppose this maximum exceeds one, so $v>a$ by counting.
For any prescription $u$ on these positions let $\Pi_u$ project
onto assignments extending it. Then
\begin{equation}\label{ang:pin}
 \|\Pi_u G\Pi_u\|
 \le p_*^{|u|}\frac{H(v-|u|)}{H(v)}\|G\|
 \le n^{(-1+2\rho)|u|}\|G\|.
\end{equation}
In the sum of outer products the signs at the fixed positions are a
common output contraction. Deleting these positions from each metric
only increases the positive square of its inverse square root.

Use \eqref{ang:rotloc} in every block whose remaining matching number
is at least $\ell_i/10$. The other blocks account for at most $a$ of
the surviving assigned edges. Write $\mathcal S_d(d')$ for the tensor
product of the auxiliary inverses, using identity elsewhere, and put
\[
 G'_{d,d'}=\mathcal S_d(d')^* G_{d,d'}\mathcal S_{d'}(d).
\]
On entries differing everywhere the norm is at most
$p_*^v n^{-.017(v-a)}$. Consequently the matrix retaining just
these entries has norm at most $n^{-.01}H(v)$.

To compare $G'$ with $G$, write
$\mathcal S_d(d')=\sum_{w\subseteq d'} T(d,w)$, and let $T_w$
act diagonally on slots $d$ by these coefficients.
For each fixed domain, including the empty one,
\[
 \sum_w T_w^*T_w\preceq b^{-|w|}I,\qquad b=n^{-1+6\rho}.
\]
Indeed expand the product by the union of its difference domains.
Use \eqref{ang:shift} and the reverse summation following
\eqref{ang:both}, with $Q$ in place of $q$. For a nonempty union
the $2^{O(h|w|)}$ factors are absorbed by $(Q/b)^{|w|}$.
For the empty domain $T_\varnothing=I$.
At two fixed domains not both empty the corresponding term in the
pairing of $G'-G$ on unit vectors $x,y$ is
\[
 \sum_{u,w}\langle\Pi_u T_w x,G\,\Pi_w T_u y\rangle .
\]
By positivity and \eqref{ang:pin},
$\|\Pi_u G\Pi_w\|\le n^{(-1+2\rho)(|u|+|w|)/2}\|G\|$.
Cauchy--Schwarz and orthogonality of the two partitions of assignments
bound this term by $n^{-2\rho(|u|+|w|)}\|G\|$.

The map retaining only fully differing entries has norm at most
$2^v$, since it is a product of identity minus a diagonal pinching
at each position. The preceding sum over domains still costs at most
$n^{-\rho}\|G\|$ after this map. By inclusion and exclusion and
\eqref{ang:pin} the discarded part of $G$ costs at most
$\sum_{j>0}\binom vj n^{(-1+2\rho)j}\|G\|$. This contradicts
$\|G\|>H(v)$. At $v=r$ the resulting bound $H(r)$ gives
\eqref{ang:rot} even after restoring the factors $2^h$.
\end{proof}

\begin{lemma}[Later origins]\label{ang:later}
At one block vary $\ell>0$ labels $u$ in its origin $(S,w+u)$.
With all other data fixed, we can ensure
\begin{equation}\label{ang:late}
 \left\|\sum_u p_*^\ell (\pi_w Z_{\ell,z,g})(\pi_w Z_{\ell,z,g})^*\right\|
       \le n^{-.0004\rho \ell},
\end{equation}
where each term uses that origin's column and metric. A still earlier
availability projection may be imposed in addition.
\end{lemma}
\begin{proof}
Use the horizontal concatenation $W=[W_u]_u$ in \eqref{ang:cap},
after applying $p_1^{-|z|/2}D_z$.
Expand $W^*(J'_g)^2W$ off $\dom z$. For graphs with matching number
$j\ge1000\ell$ use the relative sign certificate. Multiply its nonempty
terms by $n^{5\ell}$ and add their diagonal blocks to $K_{\ell,z,\cdot}$
at the corresponding origins. The weighted cost per block is at most
\[
 n^{5\ell+O(\lambda)}
 \sum_{j\ge1000\ell} 2n^{(3\lambda-.14)j} W_u^*W_u
       \preceq n^{-100\ell} W_u^*W_u .
\]
Since $W_u^*W_u\preceq Q_0^\ell p_1^{-|z|}p^{-k\ell}\widehat C^*D_z\widehat C$,
this fits the remaining budget in \eqref{ang:kb}, including all
splittings into fixed and varying birth labels.
A positive matrix with at most $n^\ell$ diagonal blocks is bounded by
$n^\ell$ times its block diagonal part. Thus after compression by
$\bigoplus_u L_{\ell,z,g}$ the nonempty certificate contribution is at
most $n^{-4\ell}I$. The scalar errors and empty terms cost less than
$n^{-3\ell}$, while the smaller graphs together cost at most
$n^{4000\lambda \ell}$.

Restore the links at $z$ using $p^{-s|z|}(p_1/p_+)^{|z|}\le1$.
The $J_u$ in $W_u$ is removed by a common diagonal contraction.
On supported rows it is $p^{-t/2}$ for $t$ present pairs, independent
of their values. The projection $\pi_w$ kills the private axes first
available at $w+u$. Finally $(p_*/Q_0)^\ell$ gives \eqref{ang:late}.
\end{proof}

The two tests complete the choice of the corrections. Every
operation used in choosing them is continuous on the stated
domain. The construction also respects reducing summands for
the data. For the later origins this follows by applying the
common reducing projection on the rows of \eqref{ang:cap} and
the direct sum of the corresponding projections on its inputs.
Taking the diagonal blocks of the certificates preserves this
property. Unused coefficient spaces can be present with zero
columns. On them the correction is identity by \eqref{ang:rank}.

\subsection{Averaging over the internal prescriptions}\label{ang:conditional}

We show why the averaged tests \eqref{ang:small} suffice. For fixed
$\ell,z$ write $B_y=B_{\ell,z,y}$ and split the actual correction as
\[
 \mathcal R_y=G_y+H_y,\qquad G_y=(N_y+B_y)^{-1}N_y \mathcal R_y .
\]
In $N_y^{1/2}$ coordinates the two parts apply $(I+T)^{-1}$ and
$T(I+T)^{-1}$ with $T=N_y^{-1/2}B_yN_y^{-1/2}$. Thus
\begin{equation}\label{ang:gh}
 G_y^*(N_y+B_y)G_y\preceq \mathcal R_y^*N_y\mathcal R_y\preceq 2I,\qquad
 \sum_z p_0^{|z|}H_y^*N_yH_y\preceq 2n^{-.002\ell} I .
\end{equation}
The second assertion follows from $T^2(I+T)^{-2}\preceq T$ and
\eqref{ang:small} with $y$ fixed. We need it when several blocks use
one another's prescriptions.

\begin{lemma}\label{ang:joint}
In several blocks use disjoint local prescriptions $z_i$, and let
each $y_i$ consist of fixed data and a restriction of the other
prescriptions. Set $L=\sum_i \ell_i>0$ and $z=\bigcup_i z_i$. Then
\begin{equation}\label{ang:average}
 \left\|\E_z\bigotimes_i H_{y_i}^*N_{y_i}H_{y_i}\right\|
       \le n^{-10^{-5}\rho L}.
\end{equation}
Here the average is uniform over the prescribed values. Up to
$10^{-5}L$ of these values may be fixed in advance.
\end{lemma}
\begin{proof}
First keep one $z$ fixed. The lifted maps $Y_y=W_y H_y$ satisfy
\begin{equation}\label{ang:lifted}
 \sum_f q^{|f|}(\Delta_{y,f}Y)^*\Delta_{y,f}Y\preceq 100I.
\end{equation}
Indeed both metrics $N$ and $N+B$ obey \eqref{ang:energy},
since \eqref{ang:kb} and \eqref{ang:budget} bound their empty
coefficients by $I$. Take differences in $(N+B)G=N\mathcal R$ on a unit input.
In the weighted sum of squares with weights $q^{|f|}$, let $M$ be the
norm of the differences of $G$ measured in $N+B$. By
\eqref{ang:both} the corresponding norm for $\mathcal R$ in $N$ is at most
$\sqrt2$. Apply the second identity preceding \eqref{ang:energy}
and measure both sides in the inverse of $N+B$. The triangle
inequality gives
$M\le\sqrt2+n^{-22\rho}(M+\sqrt2)$.
Subtracting gives the bound for $H$ in $N$, and the first identity
there gives \eqref{ang:lifted}.

Regard \eqref{ang:average} as the squared norm of a stack of tensor
products of $Y$. Expand each $Y$ in differences in its varying
exterior arguments. Let $t$ be the union size for one choice of
difference domains. If $t\le .0002L$, fix their values and expand the
differences into values. The remaining internal prescriptions now
occur independently. By \eqref{ang:gh} their average costs at most
$2^h4^{ht}n^{t+10^{-5}L-.002L}$ in squared norm. Each fixed value
costs at most $n$ because the sum of effects is positive and $p_0\ge1/n$.

If $t>.0002L$, choose a set of receiving blocks so at least $t/4$
of the labels occur in differences there and have owners outside.
For each label choose one recipient, then include each block with
probability $1/2$. Fix the other values and bound the unselected
factors pointwise. The selected internal prescriptions are now fixed.
Apply \eqref{ang:lifted} in reverse order of first occurrence.
The squared bound is at most $100^h4^{ht} n^{-\rho t/4}$, since
$(nq)^{-1}=n^{-\rho}$. There are at most $(K2^h)^t$ choices.
Summing square roots proves \eqref{ang:average}.
\end{proof}
\subsection{Keeping the clique weights}\label{ang:weights}

The two factors $\sqrt{\chi_A}$ and $\sqrt{\chi_B}$ in
\eqref{ang:pair} can be large. We place each on the map spread
on its labels. We give details because an estimate for a single
assignment would lose the gain in \eqref{ang:rot}.

First let $V$ be a product of maps spread at rate $p_*$ on positions
$H$ with $|H|\le s$. Then
\begin{equation}\label{ang:weight}
        \|D_x\sqrt{\chi_H}V\|^2\le 2(p^{-s}p_*)^{|x|}.
\end{equation}
The prescription can use any positions of joint spread.
Bound the incident links by $p^{-s|x|}$ in squared norm, normalize
the prescribed maps, and use \eqref{ang:cut} for every nonempty
sign graph in the remaining expansion. The count $n^{3\lambda j}$
at matching number $j$ makes the sum less than one.
This argument allows two groups of blocks as two factors when using
only the links across the groups.

Two refinements will be useful. All rates in this subsection may be
increased by $n^{O(\lambda)}$ while staying below $n^{-.999}$.
\begin{enumerate}
\item If $Z$ is a horizontal concatenation $[p_*^{r/2}V_d]_d$
or the mean $\E_d V_d$ of such products on assignments of length
$r\ge1$, then
\begin{equation}\label{ang:insert}
 \|\sqrt{\chi_H}Z\|^2
 \le n^{5\lambda r}\|Z\|^2+n^{-.06r}.
\end{equation}
Indeed expand $Z^*\chi_H Z$. Below matching number $r$ each term
costs $\|Z\|^2$. At matching number $j\ge r$ apply \eqref{ang:cut}
at each $d,d'$ and use the block matrix bound, costing at most
$(np_*)^r$ besides the signed estimate. Each $V_d$ may have an
extra contraction on its input. Diagonal contractions on its rows
must factor over the blocks used for the cut. A common diagonal
contraction on the whole row space may be applied after the
estimate, using $\|Z\|$ before this contraction.

\item Split the positions into two groups $I,J$. For maps $V_I,V_J$
jointly spread within their respective groups on $H_I,H_J$, the map
\[
      \sqrt{\chi_{H_I,H_J}}\,(V_I\otimes V_J)
\]
can be approximated within $n^{-.04r}$ by
\begin{equation}\label{ang:condition}
 \left(\bigoplus_{a} I_{D_a}\otimes C_{J,a}\right)(V_I\otimes I),
 \qquad \|C_{J,a}\|\le n^{3\lambda r},
\end{equation}
where $a$ runs over assignments on $H_I$ and $C_{J,a}$ preserves
any further tags of $V_J$. Indeed put $J_a=\sqrt{\chi_{a,H_J}}$.
In the expansion of $V_J^*J_a^2 V_J$, use \eqref{ang:sg} for
matching numbers at least $r$ and bound smaller graphs by one.
This gives
\[
 V_J^*J_a^2 V_J\preceq cI+T(a),\qquad
 c=n^{5\lambda r},\qquad
 T(a)=\sum_{u\subseteq a}T_u,\qquad
 \sum_u\omega^{|u|}T_u\preceq n^{-.1r}I .
\]
Take $S_a=(I+T(a))^{-1}$ and $C_{J,a}=J_a V_J S_a$.
The squared error at $a$ is at most $cT(a)$ by functional calculus.
Sum this with the effects $V_I^*D_a V_I$ and use their prescription
bounds on $u$. This proves \eqref{ang:condition}. The construction
acts separately on any preserved tag.
\end{enumerate}

We also need the following consequence of \eqref{eq:mate}. If $M_d$
is a sign product matching all $r$ positions of $d$ to distinct mates,
$V$ is spread on the mates and $B_d$ are arbitrary contractions, then
\begin{equation}\label{ang:free}
       \|\E_d M_d V\otimes B_d\|\le n^{-.19r}.
\end{equation}
To see this, test on two unit vectors, regarded as matrices of
Hilbert--Schmidt norm one. By polar decomposition and trace duality
the absolute pairing at $d$ is at most
$\|T M_d L\|_1$, where $T$ is positive of Hilbert--Schmidt norm
at most one and $L=(V\Omega V^*)^{1/2}$ for a density matrix
$\Omega$. Both are independent of $d$. For any contraction $U$, Cauchy--Schwarz gives
\[
 |\tr(U T M_d L)|^2
 \le \tr(U T U^* L)\tr(T M_d L M_d)\le\tr(T M_d L M_d).
\]
Take the supremum over $U$. By \eqref{eq:mate},
\[
 \|\E_d M_d L M_d\|_{\HS}^2\le (n^{-.8}+n^{-.999})^r.
\]
Indeed expand entrywise. For agreements on $j$ specified mates use
$L=V\Omega^{1/2}K$ with $K$ a contraction. The sum of the squared
entries there is bounded by
\[
 \sum_x\|D_x L D_x\|_{\HS}^2\le n^{-.999j}
        \sum_x\|\Omega^{1/2}K D_x\|_{\HS}^2\le n^{-.999j}.
\]
Taking a fourth root proves \eqref{ang:free}.

\begin{lemma}[Two weighted pairings]\label{ang:weighted}
On two groups of blocks $I,J$, let $U_d,V_d$ be products over
the individual blocks preserving $A,B$ respectively and spread
at rate $p_*$ off those tags. Assume $A+B$ present
and $|A+B|\le s$. The labels $d$ have length $r\ge1$.
In each group we allow a joint coefficient contraction preserving the
corresponding tags before its product map. We may apply a joint
diagonal contraction after the map in $J$. In $I$ such a contraction
must be common to all $d$, and in the first assertion the hypothesis
on the row is imposed before applying it.
\begin{enumerate}
\item Suppose $V_I$ is fixed and $V_{J,d}$ may vary on a common input.
If $\|\sum_d p_*^r U_{I,d} U_{I,d}^*\|\le\varepsilon$, the vertical
stack with entries
\[
       p_*^{r/2}(\sqrt{\chi_B}U_d)^*(\sqrt{\chi_A}V_d)
\]
has norm at most $n^{20\lambda r}\sqrt\varepsilon+n^{-.02r}$.
\item Suppose $U_I,V_I$ are fixed, with both maps on $J$ allowed
to vary. If signs $M_d$ at $I$ match all $r$ labels to distinct
positions off $B$, then
\[
  \left\|\E_d (\sqrt{\chi_B}U_d)^* M_d
                            (\sqrt{\chi_A}V_d)\right\|\le n^{-.02r}.
\]
One may exchange the two sides if the mates are off $A$.
\end{enumerate}
\end{lemma}
\begin{proof}
Absorb the clique weights internal to the groups by
\eqref{ang:weight}, rescaling by constants. In the first case use
\eqref{ang:insert} on $U_{I,d}$, so its squared row bound
becomes at most $n^{5\lambda r}\varepsilon+n^{-.06r}$.
The joint diagonal contractions commute with the internal clique
weights. Apply them at this point, using the fact that the one
on $I$ is common in its row estimate. We keep the same letters for
the resulting maps, which need only factor across $I,J$ from now on.

For the first assertion use \eqref{ang:condition} on the $A$ cross
factor on $V_d$. The error on the stack costs at most
$O(1)(np_*)^{r/2}n^{-.04r}$ by \eqref{ang:weight}.
Remove the fixed contraction $V_I\otimes I$ from the input. The rest
splits by $a$ on $A_I$, since $U_{I,d}$ preserves those labels.
In the adjoint stack, $C_{J,d,a}^*$ passes through the $B$ cross
factor because it preserves $B_J$. We obtain
\[
  \sqrt{\chi_{B_I,B_J}}
  \left[ p_*^{r/2} U_{I,d}|_a \otimes (C_{J,d,a}^*U_{J,d})\right]_d .
\]
After extracting $n^{3\lambda r}$ the second factor is contractive
and still spread on $B_J$. Before the cross factor the squared norm
is thus at most the row bound on $I$. Apply \eqref{ang:insert} once
more, now with two groups, to get the assertion.

In the second case approximate the $B$ cross factor on $U_d$ and
split by $b$ on $B_I$. Move $C_{J,d,b}^*$ through the $A$ cross
factor. The remaining operator is
\[
 \sqrt{\chi_{A_I,A_J}}\,
       \E_d (M_d V_I|_b)\otimes(C_{J,d,b}^*V_{J,d}).
\]
After the same rescaling its unweighted norm is small by
\eqref{ang:free}, and \eqref{ang:insert} again suffices.
\end{proof}
\subsection{Finding the labels to average}\label{ang:layout}

We turn to \eqref{ang:pair}. First omit $\mathcal A$. Expand
the new links in signs, retaining some long stars as full links.
We seek a matching across a cut of the blocks. We will fix enough
labels that every other crossing sign has a fixed end. On the two
shores we can then apply Lemma~\ref{ang:weighted}. A later birth can
interfere with the matching by making a receiving column depend on
a label we wish to average. In that event we will use the birth
estimate instead.

Fix which positions of $E$ are present, using the corresponding local
diagonal masks. There are at most $2^s$ choices. On the present
positions the $D_e^{=}$ simply identify the common row values. We use
$Y=A+B+E$ for the new measured positions.

Some positions can also be prescribed permanently in advance. This
will allow us to reinsert $\mathcal A$. Remove those positions from
the following graph calculation. On the polynomial $\mathcal P$
first specify the lists of incident edges there, leaving individual
diagonal sign factors. Links within $Y$ meeting a fixed position,
and links to a fixed position of $X$, cost at most $p^{-O(s)}$ per
fixed position and likewise leave individual factors. From a fixed
measured label to the remaining $X$ keep the two square roots, one
on each map, in the fixed bases. When such a label was used at the birth of a column, its
corresponding square root cancels against $\Lambda$ on the rows
of that column. In the distinguished block where an argument is
omitted simply pay $p^{-k}$ per such label. A fixed
birth label now forms part of the fixed origin. The earlier availability
projection can still be applied. The total cost apart from the
prescription masks is $n^{O(\lambda)}$ per permanent position, by
the degree bound on $\mathcal P$.

\paragraph{Long products.}
Expand $\mathcal P$, the new links inside $Y$, and any links into
the distinguished block's $X$ into individual sign graphs. Leave the
two factors $\sqrt{\chi_A},\sqrt{\chi_B}$ alone. The remaining
products, from $Y$ into $X$, can have stars of degree comparable to
$K$. Expanding even one such star costs up to $p^{-K}$.

Group the blocks into $L=O_{C_0}(\sigma^{-1/4})$ groups of at most
$\vartheta N$ positions each, where $\vartheta=\sigma^{1/4}$. This is
possible by greedy filling. For each measured position and each group
split the product on its star into the terms of degree at most $s$
and the tail. For any choice of tails let $j$ be their largest number
in one group.
\begin{itemize}
\item Expand the $j$ tails in that group. Each has degree greater than
$s\ge j$, so all $j$ sources can be matched greedily to distinct
positions there.
\item In every other group write each chosen tail as the full product
minus the terms of degree at most $s$. Keep the full products as links.
Expand all the terms of degree at most $s$ in signs.
\end{itemize}
This is an identity, including when $j=0$. No edge is repeated.
Write $Y_0\subseteq Y$ for the sources of the retained links, so
$|Y_0|\le Lj$. Let $F_0$ consist of all labels used at later births,
and let $f_0$ be the largest number of distinct such labels on one
side in one group. Thus $|F_0|\le2Lf_0$.

Prescribe $Y_0\cup F_0$. Write $g$ for the matching number of the
individual sign graph outside these prescriptions, and set $m_0=g+j+f_0$.
The full matching number is at most $g+Lj+2Lf_0$. Apart from the $j$
tails each graph in one group has maximum degree at most $s$.
For the distinguished block one uses its size $k+s\le\lambda N$
instead. The graph counts of Section~\ref{ang:signs} therefore bound
the total weight at these parameters by
\begin{equation}\label{ang:graphcount}
       n^{O(\lambda L(1+Lm_0)+\vartheta j)} .
\end{equation}
The choices of stars and of terms at the tails cost at most $3^{Ls}$.
For the expanded tails use $p^{-j\vartheta N}$ directly. All counts
in this proof refer to positions. They make no choices based on the
values of the labels.

If $m_0=0$ the remaining graph is empty and no later birth
labels remain outside the permanent prescriptions.
For $m_0>0$ we next find a set $D$ of $r$ varying labels, called
centres, and split the blocks into recipients $I$ and the remaining
blocks $J$. Every owner of a centre lies in $J$. Put
$\tau=\lceil\log_2(2h)\rceil$. In all cases
\begin{equation}\label{ang:size}
       r\ge c\,m_0/\tau,\qquad
       \text{total number of prescriptions, including $D$, }
                    \le O(Lm_0),
\end{equation}
for an absolute $c>0$, apart from the permanent prescriptions.
There are two possibilities.
\begin{itemize}
\item Untagged centres lie in $E+X$ and are matched to distinct free
positions at $I$ off one of the two tags.
\item Tagged centres lie, after possibly interchanging sides, in
$A$. Their recipients will use either Lemma~\ref{ang:rotation} or
Lemma~\ref{ang:later}.
\end{itemize}
No retained link into $I$ has a centre as its source. Every crossing
sign has a prescribed end, possibly a centre. We call an unprescribed
position free. Once the prescriptions other than the centres are
fixed, the only crossing signs still coupling the two shores go
from a centre into a free position of $I$. The signs inside each
shore are a joint diagonal contraction, independent of the centres
on $I$.

\paragraph{A large remaining matching.}
If $g\ge\max(j,f_0)/100$, cut the blocks so at least half of a maximum
remaining matching crosses. Take a minimum cover of the crossing
graph and prescribe its vertices. Its matching pairs each cover
vertex to a distinct vertex outside the cover. Keep one orientation
and one of the four classes of cover vertices, namely $A$, $B$, or
untagged with mates off the first or second tag. This gives at least
$g/16$ centres. All other cover vertices remain prescribed.
No centre occurs in a retained link or birth. For tagged centres
in $A$, every sign into $I$ at a free end is off the first tag and
its source is available to the first correction there. This follows
from the lists $y_i$, also in the ordered case.

\paragraph{A large group of tails.}
Otherwise prescribe both ends of a maximal remaining matching, covering
all remaining edges. Suppose $j\ge10f_0$. In the matching of the $j$
expanded tails delete the edges meeting this last cover and those
whose source occurs in a birth in the chosen group. At least
$j-2g-2f_0$ edges remain. Their sources are prescribed and their mates
are unprescribed positions of $X$. Keep the largest class of sources
in $A,B,E$. Choose recipient blocks within the group, retaining at
least a quarter of these edges with recipient inside and owner
outside, by independent fair choices. No full links were retained
there. Centres in $E$ are untagged, since both corrections there may
be expanded in these labels. Tagged centres have the required
arguments on their own side.

\paragraph{Many later births.}
In the remaining case $j<10f_0$. Choose the group and side attaining
$f_0$, say the first. Give each birth label one recipient where it
occurs. As above select blocks so at least $f_0/4$ labels have their
recipient inside and owner outside. Write $D_0$ for these labels.
Expand all retained links from $D_0$ into the selected blocks. This
adds at most $n^{\vartheta f_0}$ to the multiplicative cost. Every
remaining sign has a prescribed end. We need to prevent a label
averaged at one birth from changing the estimate at another.

Put the selected blocks at the leaves of a binary tree of depth at
most $\tau-1$. At each node we have a set $D'$ of labels each born
somewhere below it. At a leaf assign all of them to that birth.
At an internal node split $D'$ into those with a birth in the left
child and the rest, $D''$. Look at signs from $D''$ into unprescribed
positions of the left child.
\begin{itemize}
\item If the matching number is at least $|D'|/(10\tau)$, take the
matched labels as one group of centres for Lemma~\ref{ang:rotation}
and stop at this node. They have no birth among those recipients.
\item Otherwise prescribe a minimum cover. Fix the labels of $D''$
in it. Continue with the first set on the left and the remaining
labels of $D''$ on the right.
\end{itemize}
Empty sets may be ignored. The sets at one depth are disjoint, so
the small covers together cost at most $|D_0|/10$ positions. The
terminal groups account for at least $.9|D_0|/(10\tau)$ centres.
Keep the more numerous of the two kinds and fix the rest. The groups
of recipients are disjoint. In left-to-right order a later centre
has no birth and no sign to a free position at an earlier group.
Indeed at their first separating node this centre was in $D''$
and survived the small cover. Thus when summing assignments
right-to-left each step leaves the factors still to be averaged
unchanged.
At a birth itself signs from its assigned labels are one on supported
rows with present endpoints and zero otherwise. They give a common
diagonal contraction. This proves all assertions in \eqref{ang:size}.

Finally split each retained full link equally between the columns.
At a birth its square root cancels the corresponding part of
$\Lambda$. Every leftover multiplier from $\Lambda$ depends only on
the positions present. All retained links on either column now have
their arguments in the corresponding correction.
\subsection{Summing the assignments}\label{ang:sum}

We estimate a term from the preceding expansion. We separate the cost
of prescribing labels from the gain for the centres. Throughout, a
constant depending on the fixed number of blocks is harmless.

\paragraph{The basic cost.}
Write $\alpha,\beta,x$ for prescriptions in $A,B,E+X$ respectively,
with $t$ positions in total. At fixed values, the first column
pays $p_+^{1/2}$ per label of $\beta,x$, the second per label of
$\alpha,x$. Indeed, writing $y$ for the available arguments of a
correction, take out its coefficient factor in the metric $N_y$.
The remaining physical map $D_z J_g C N_y^{-1/2}$ has the claimed
bound up to $\sqrt2$ by \eqref{ang:ord}, with all further spread
bounds after normalization. A smaller base containing the link
arguments suffices by monotonicity. The factors of
$\sqrt{\chi_A},\sqrt{\chi_B}$ meeting a prescribed label cost at most
$p^{-st/2}$. After dividing out this cost, any factor meeting a
prescribed label of $A$ can be placed on the first assignment space
as a diagonal contraction, since the first column preserves $A$.
Do the same on the second side for $B$. This keeps a varying label
out of the opposite column. The remaining clique factors are placed
on the opposite columns and bounded by \eqref{ang:weight}.

This argument applies as soon as the coefficient factors depend
only on the prescriptions and their own assignments. For example,
if $y_0$ omits the unprescribed own arguments and $g\subseteq y_0$,
use
\[
 D_z J_g C \mathcal R_y=(D_z J_g C N_{y_0}^{-1/2})(N_{y_0}^{1/2}\mathcal R_y).
\]
The first factors give a fixed product map over the blocks.
The second factors act jointly on the input, in direct sum over
the whole own assignment. Their norm is bounded by the pointwise
metric estimate. All unprescribed positions of $E$ absent from the
arguments are just row positions.

For clarity, summing these costs uses the bound for a rectangular
block matrix on $\alpha,\beta$ and the triangle inequality on $x$.
Equivalently apply Cauchy--Schwarz to
\[
  \sum_{\alpha,\beta,x}
     \langle U_{\alpha,\beta,x} u_\alpha,\,
                    T_{\alpha,\beta,x} V_{\alpha,\beta,x}v_\beta\rangle ,
        \qquad \|T_{\alpha,\beta,x}\|\le1 ,
\]
where $T$ may contain all the signs. The first stack sums in squared
norm over $\beta,x$ at fixed $\alpha$, and the second over $\alpha,x$
at fixed $\beta$. The squared costs before summation are bounded
by constants times $p_*^{|\beta|+|x|}$ and $p_*^{|\alpha|+|x|}$
respectively, allowing also the incident clique factors. Thus the
cost after summation is at most $O_h(1)n^{2\sigma t}$.
A specified subset of the labels can instead be kept fixed,
retaining the corresponding mask factors. We will use both versions
for the public restriction.

\paragraph{Removing unwanted arguments.}
We must reach the situation of the basic cost while preserving the
estimate for the centres. The first difficulty is an unprescribed label of $B$ entering the
first column. The second is a coefficient in one group controlled by
own labels in the other group. We remove both dependencies by the
identity $\mathcal R_{y+f}=\sum_{e\subseteq f}\Delta_{y,e}\mathcal R$. Use the following
arguments for $f$ in each correction, always intersecting with its
actual list. Keep the other arguments in the base $y$.
\begin{enumerate}
\item Expand in all unprescribed opposite labels and unprescribed
labels of $E$. For untagged centres include the centre arguments on
both sides at $I$. For tagged centres $D\subseteq A$ include the
centre arguments on the second side at $I$.
\item At $J$ expand also in unprescribed own labels coming from
$I$, on both sides. At $m_0=0$ instead expand in all unprescribed
own arguments on both sides.
\end{enumerate}
No retained link uses an expanded argument at its recipient.
In particular the centres are expanded at $I$ only on the sides
where they occur neither as a birth nor in a retained link.
For a choice of differences, prescribe their union of size $w$.
This leaves only own assignments free in any coefficient factor.

We claim that for $w>0$ this term gains
\begin{equation}\label{ang:large}
                      n^{-c_1 w}
\end{equation}
beyond the basic cost, for an absolute $c_1>0$. We prove this
without using the matched signs or the later origins. In particular
all the original centres can be counted as ordinary prescriptions.
The number of choices at union size $w$ is at most $(K4^h)^w$.
The distinction in the next two paragraphs is whether we sum
over a label on a common coefficient space, or on a direct sum
of spaces indexed by the label.

If the first item accounts for at least $w/4$ labels, take a side
and a class, in $D$ or outside $D$, accounting for at least $w/16$.
In that side's stack fix the entire own assignment. After the
physical map estimate of the basic cost, retain the squared
coefficient effects of the differences on these labels.
Their masks have already paid $p_*^{1/2}$ each. Use the first
bound of \eqref{ang:both} in reverse order of first occurrence.
For each selected label this costs $q^{-1}$ in place of $n$
in the squared sum. This works also at centres. Only the factors
in $I$ then need be retained, as the other factors can first be
bounded pointwise. In $I$ the selected labels occur in no base or
birth on the side taking these differences. Differences on fixed
labels can be expanded at alternative bases, at squared cost
$4^{O(hw)}$. Thus $(nq)^{-w/32}$ in norm suffices.

Otherwise at least $3w/4$ labels occur only in own differences.
For $m_0>0$ these are labels owned in $I$ acting in $J$.
Keep the side accounting for at least half of them.
At $m_0=0$ take one side and a cut retaining at least $w/16$ of
these labels with an occurrence across the cut. This is possible
by selecting one recipient per label and using a random cut.
Interchanging the sides if needed, write $d$ for the chosen
labels of $B_I$, of length $u\ge w/16$, with recipients in $J$. Fix all other prescriptions.
No crossing sign from $d$ ends at a free position in $J$, since
every crossing edge already had a prescribed end before taking
differences. The signs within $J$ are independent of $d$.
Insert them only after the estimate for the row below and its
internal clique weights, as in Lemma~\ref{ang:weighted}.

In this case $d$ acts on its own column, so its values index
different input spaces. Take the adjoint to make them output slots.
At $J$ on this side factor off a physical map $V_J$ at bases $y_i^0$
independent of $d$ and the free labels in $B$. In the notation of
the difference expansion the remaining coefficient map is
\[
 H_d=\bigotimes_{i\in J} N_{y_i^0}^{1/2}\Delta_{y_i,d_i+f_i}\mathcal R_i,
 \qquad
 \sum_d q^u H_d H_d^*\preceq 3^h4^{O(hw)} I.
\]
Here $d_i$ is the part of $d$ used by this difference, $f_i$ is
fixed and $y_i^0\subseteq y_i$. The tensor product is taken on
each assignment of the free labels in $B_J$. Indeed any remaining
free labels of $B_I$ have disappeared from the arguments at $J$.
For the displayed estimate fix $B_J$, expand on $f_i$, use reverse
summation with the transpose bound of \eqref{ang:both} at the actual
bases, then decrease the metric to the fixed base. Thus the row
$[p_*^{u/2} V_J H_d]_d$ has squared norm at most
$O_h(1)4^{O(hw)}(p_*/q)^u$.
The first side is independent of $d$ at $J$, after moving its joint
coefficient contraction to its input. In the owner blocks the first
side supplies the mask factor $p_*^{u/2}$.
Apply the first part of Lemma~\ref{ang:weighted} with sides exchanged
and recipients $J$. Its stack is exactly over the output assignment
$d$ of the adjoint pairing. Pointwise coefficient costs are at most
$O_h(1)2^{O(hw)}$, absorbed in the gain. This proves
\eqref{ang:large} since $p_*/q\le n^{-.9\rho}$.

For $m_0=0$, with no permanent prescriptions, the term $w=0$ is
exactly \eqref{ang:stop}. Summing the masks for the different
presence patterns on $E$ restores identity. If $m_0>0$ use
\eqref{ang:large} whenever $w\ge10^{-7}r$. Otherwise fix the
new prescriptions, expand their differences into values, and drop
any centre affected at itself or its mate. Retain the dropped
centres among the ordinary prescriptions. At most $2w$ are lost.
We again write $r$ for the surviving number. The counts
$2^{O(hw)}(K4^h)^w$ are $n^{o(r)}$ at fixed $\sigma$.

\paragraph{Untagged centres.}
For $D\subseteq E+X$, fix all other prescriptions. The centre labels
$d$ have masks on both sides in $J$. In $I$ neither column has these
labels in its arguments. The physical maps can be taken at the fixed bases, allowing
$d$ at $J$ only. The remaining coefficient factors at $J$ act only
on this group, since the own arguments coming from $I$ have been
expanded. Those at $I$ are independent of $d$ and can be placed
at the inputs, since the factors at $J$ preserve their tags.
After removing the masks on $d$, the average now has the second
form of Lemma~\ref{ang:weighted}. It gains $n^{-.02r}$ besides
the ordinary cost $(np_*)^r$.

\paragraph{Tagged centres.}
Now $D\subseteq A$. At each recipient let $\ell_i$ count the surviving
assigned matches or births, so $\sum_i \ell_i=r$. Use \eqref{ang:gh}
on the first column at recipients with $\ell_i>0$, with $z_i$ all
internal prescriptions off the tag. Blocks of zero count stay in
$I$ and use just the pointwise bounds. In the resulting product let $\ell$ be the sum of $\ell_i$ at the
blocks using $H$.

If $\ell\ge r/2$ use the basic stack estimate. On the first side,
with the whole own assignment fixed, keep the effects
$H_{y_i}^*N_{y_i}H_{y_i}$ at these blocks and bound all other
coefficient factors pointwise. Apply \eqref{ang:average} in the
uniform average over their $z_i$ values. The exterior bases use only
restrictions of these labels and fixed data. The $w$ new values from
differences may be fixed first since $w\le10^{-5}\ell$. The masks and
the number of assignments have already been charged in the basic
cost. Thus this case gains $n^{-10^{-5}\rho \ell/2}$ in norm.

Suppose $\ell<r/2$. Fix the prescriptions other than $d$.
At a block using $G$ retain the normalized map
\[
 p_+^{-|z_i|/2} M_{i,d} D_{z_i} J_{g_i'}\Lambda_{v_i}
       \pi_{w_i} C_{S_i,w_i+v_i} L_{\ell_i,z_i,y_i'} .
\]
Here $g_i'$ denotes all retained links and $M_{i,d}$ the signs
from the centres to free positions. In the metric $y_i'$ keep
the fixed part of the base and the available arguments from this
and preceding groups of centres, omitting any unprescribed own
labels. This factorization follows from \eqref{ang:gh} and
monotonicity. In the other blocks use just $N^{-1/2}$ and its
pointwise bounds. The extracted first-side coefficient factors
go to the output of the pairing in direct sum on the full first
assignment. Signs from centres to fixed values are scalars.

Before inserting the common diagonal signs within $I$, the
resulting row $[p_*^{r/2}U_{I,d}]_d$ has squared norm at most
$n^{-c_2 r}$ for some absolute $c_2>0$. To see this, fix the
labels assigned to the $H$ blocks. Discard those blocks by their
pointwise bounds in the sum of positive outer products. In the
remaining groups sum the assignments in reverse group order. At a
group with $u$ assigned labels use \eqref{ang:rot} or \eqref{ang:late}.
The chosen labels enter no earlier group, except in scalars of
absolute value at most one. The signs from earlier groups are
fixed contractions during this step. For \eqref{ang:late} the
other birth labels are fixed, and we may insert availability at
that intermediate origin on the rows already projected to
$\pi_{w_i}$. Thus each step gains at least $n^{-.0004\rho u}$.
At most $(np_*)^{r/2}$ is spent on the labels fixed first.
This proves the row estimate.

On the second side at $I$ the factors are independent of $d$.
They can still use free labels of $B_J$ as own arguments.
Take out the physical maps at fixed bases as above. The remaining
coefficient factors at $I$ can be placed jointly at the input.
Indeed the factors at $J$ preserve $B_J$ and use no free labels
of $B_I$ by the second item in the difference expansion. Thus on
each assignment of $B_J$ the extracted factors act on disjoint
tensor coordinates and commute.
Consequently the first part of Lemma~\ref{ang:weighted} applies,
with the masks on $d$ in the second column supplying its stack
weight. This gives a gain $n^{-c_3r}$ for some absolute $c_3>0$.

Combining these estimates, for $m_0>0$ we have a gain
$n^{-c_4m_0/\tau}$ beyond the ordinary costs, by \eqref{ang:size}.
Here and below positive constants $c_i$ are independent of $\sigma$.
The exponent lost to graph counts and ordinary prescriptions, apart
from permanent ones, is at most
\begin{equation}\label{ang:charge}
 O_{C_0}\big(\lambda L(1+Lm_0)+\vartheta (j+f_0)+\sigma Lm_0\big)
                 \le \sigma^{1/5}m_0 \qquad(m_0>0).
\end{equation}
For the terms with many differences, sum geometrically using
\eqref{ang:large} after paying $n^{2\sigma w}$ for the new
prescriptions. The other terms have just the additional
$n^{o(r)}$ cost already noted. For $m_0=0$ the nonconstant differences
give $n^{-c_5}$ after these sums. This proves the comparison without
the public restriction.
\subsection{The public restriction}\label{ang:public}

We finish the proof of Proposition~\ref{ang:compare}. For a set $S$
outside the fixed common labels, let $f(S)$ indicate that some
tested failure occurs using only those common labels and $S$. Write
\[
  1-\mathcal A=\sum_R \gamma_R,\qquad
  \gamma_R=\sum_{S\subseteq R}(-1)^{|R\sm S|}f(S).
\]
The empty difference vanishes. For $|R|=t>0$ we have $|\gamma_R|\le2^t$. If nonzero, every position of $R$ is present and belongs
to a forbidden prescription contained in $R$ together with the common
labels. Otherwise the terms with and without that position cancel.

Given all but $u$ labels of $R$, the support of this coefficient
allows at most
\[
       \big(O(h)2^{k+s} n^{1-\sigma-8\zeta}\big)^u
\]
completions. Indeed take the first unknown position and choose a
witness containing it. There are at most $h2^{k+s}$ choices of
its domain. Apply the public count to all its unknown labels, then
repeat. This proves the bound by induction on $u$.

Use $R$ as the permanent prescriptions of Section~\ref{ang:layout}.
We have two bounds on the sum at given $t,m_0$. First, at fixed
values on $R$ use only the basic cost, summing the nonempty
differences by \eqref{ang:large}. If $R$ has $i,j,\ell$ labels in
$A,B,E+X$, respectively, the mask gain retained is
$p_*^{(i+j)/2+\ell}$. Sum the $\ell$ values absolutely in each block of
the matrix on the first two sets. Take the geometric mean of its
maximum row and column sums of block norms. The support counts have
$u=i+\ell$ and $u=j+\ell$, respectively. Together with the mask gain
this gives $n^{-2\zeta t+O(\lambda t)}$, including the $2^t$
and the earlier costs for incident edges. By \eqref{ang:charge}
the first bound is at most
\[
                  n^{-1.9\zeta t+\sigma^{1/5}m_0}.
\]

Second, when $m_0>0$ ignore the support count, keep the angular gain
and pay the ordinary cost for $R$. Its coefficient divided by $2^t$
is a scalar contraction at the given prescriptions. When the
stack argument uses \eqref{ang:average}, the values in $R$ on
the opposite side must be included in that average. This is
legitimate because the first side's origins are fixed by its own
assignment, and any opposite labels enter its bases only by
restriction. Likewise on the other side. Thus the second bound,
for some absolute $c_6>0$, is
\[
                   n^{3\sigma t-c_6m_0/\tau}.
\]
Take the geometric mean of the bounds with weight $\sigma^{1/10}$
on the second. Since $\tau=O(\log(1/\sigma))$, for sufficiently
small $\sigma$ this is at most $n^{-1.8\zeta t-\sigma^{.15}m_0}$.
At $m_0=0$ the first bound suffices. The choices of $R$ cost at
most $K^t$, the presence patterns at most $2^s$, and all integer
parameters have polynomially many choices in $K$. Summing gives
an error at most $n^{-1.5\zeta}$. Combining it with the estimate
without public masks proves Proposition~\ref{ang:compare}.
\hfill$\square$
\subsection{The common operator}\label{ang:application}

\begin{proof}[Proof of Proposition~\ref{prop:arrcompare}]
Fix the endpoint types, including their levels, branches and origin
domains. Denote the endpoint tag sets by $T_1,T_2$.
Disagreement on $D=T_1\cap T_2$ gives a zero entry by preservation
of the tags. Fix their common assignment $d$ by orthogonal splitting.
Put $A=T_1\sm D$, $B=T_2\sm D$.

In \eqref{eq:lifts}, for $Y\supseteq T_1\cup T_2$ put
$E=Y\sm(T_1\cup T_2)$. The identity \eqref{eq:arrlifted} gives
exactly the full lists of exterior arguments in \eqref{ang:pair},
with the exception in the moving block. The public factors on
both sides reduce to $A_Y$.
A pair within $A$ was required on the first side and enters as
one new square root on the second. The reverse holds within $B$.
Every other new tested pair gives two square roots. At a later
origin the missing root is exactly compensated by $\Lambda$.
A private row shared by the two columns has exterior
birth contained in both origins and hence in the common earlier
labels. This justifies the projections $\pi_{w_i}$ in that formula.
Deletion of a separate private summand is a fixed row contraction,
diagonal in a common basis within each private multiplicity space.

For an ordered product of the $K_i$ number the changing blocks from
left to right, fixing all the other data. For given endpoints there
is exactly one sequence of
intermediate types and assignments. At the step for $i$ the other
blocks carry the second endpoint to the left and the first to the
right. The exterior is thus the common labels together with
$b_{<i}+a_{>i}$. A birth needed while a block retains its type
must be available at this step and at its original endpoint.
These two conditions suffice because each other block changes once.
If they fail, the entry is zero and there is a later birth.
Otherwise, on this path the identity factors in the $K_i$ leave precisely the
tensor product of the local pairings, one per changing block.
Each pair within $A$ gives one square root, on the
second side in its earlier block. Each pair within $B$ gives one
on the first side in its later block. Mixed pairs $A_j,B_i$ with
$j>i$ give two, and no other mixed pairs occur. Those very tests
ensure all intermediate edge conditions. Each exterior label at a
step contributes both roots to the remaining positions of the
changing block. All intermediate public restrictions, including
the assignment restrictions, are a sublist of the failures allowed
in \eqref{ang:pair}. We obtain the ordered instance of that formula
with $\mathcal P=1$.

Consequently every order has the same comparison matrix, zero for
later births and otherwise \eqref{ang:stop} with coefficient one.
By Lemma~\ref{lem:read}, each $K_Y$ in the measured form has
degree at most $s$ at each vertex, with coefficient bound
$N_s\kappa^{|H|}$ on $\eta_H$ and $N_s=\sum_{j<s}\binom Kj\le n^\lambda$.
Its constant coefficients sum to one over these $Y$. Applying
Proposition~\ref{ang:compare} after division by $N_s$ gives the same
matrix with error at most $N_s^2 n^{-\zeta}$. Passing to the direct
sum over $d$ costs nothing. By Section~\ref{sec:apsizes} the number
of types on each side of
a box is at most $n^{\zeta/100}$. Summing gives error at most
$n^{-.5\zeta}$ for the difference with an ordered product. Taking
two changing blocks in the two orders gives the same bound on their
commutator, proving \eqref{eq:arrcompare}.
\end{proof}
\clearpage
\section{A weighted Gram estimate}\label{app:incidence}

The rest of the paper proves Lemma~\ref{lem:local}. We start with
the estimate needed to avoid counting the same column many times.
A map at one index can be transported to every larger index.
Suppose we are choosing columns at $j$ and would like to use
what we have already constructed at $i<j$. Even when these maps
are isometries there can be many linear dependencies. For example,
a vector introduced at $i$ can occur again at each of the indices
strictly between $i$ and $j$.

Here we estimate the Gram matrix of all earlier columns at once.
Pairs of comparable indices include the repetitions just described.
We will subtract their contributions explicitly. The estimate is
on the remaining matrix, tested against a positive matrix $X_j$
which will select directions of small singular value. There are
two hypotheses, one on $X_j$ and one on the columns. Each limits
the contribution through any one intermediate index. We will see
that essentially the same argument controls both sides.

\subsection{The Gram pairing}\label{wi:two}
We will use two disjoint lists of positions, with downward
closed families $\cA,\cB$ of allowed domains. Write $k,m$ for
the maximum domain sizes in the two families. Throughout this appendix
$k,m$ refer to these two sizes. Fix $v=10^{-7}$ and a small constant $\upsilon>0$ with
\[
  \log_2(|\cA||\cB|)\le\upsilon N,\qquad \upsilon\le 10^{-12}.
\]
In particular $k+m\le\upsilon N$. A graph here is bipartite
with its two supports in the two families.

For the Gram estimate take $\cA$ to consist of all subsets
of $k$ internal positions. Use any downward closed family of
exterior domains $\cB$, with all assignments allowed on them. Write
\[
 i=(S,w)\le \ell=(I,z)\ \Longleftrightarrow\
 S\supseteq I,\ w\subseteq z,\qquad
 d(i,\ell)=(|S\sm I|,|z\sm w|).
\]
For a displacement $\bt=(t_1,t_2)$ write $t=t_1+t_2$, and likewise
for other bold letters. The prices are
\[
 q_i=\tau_1^{|S|}\tau_2^{|w|}
          L^{-\binom{|S|}2-\binom{|w|}2+|S||w|},
 \qquad \tau_1 L^m,\ \tau_2 L^k\le n^{-1+v/2},\quad L\ge P^{10000}.
\]
A row has an exterior birth assignment and internal labels on
some subset. At $w$ retain rows born at a subassignment of $w$
whose labels pass to $w$. For $w\subseteq y$ let $J_{y\sm w}$ be the square root of the
product of $\chi$ from all present internal labels to $y\sm w$.
Use $V^S_{w,y}=P^{-|S||y\sm w|/2}J_{y\sm w}$ from rows at $w$ to
rows at $y$, inserting zeros on new rows.
Let $C_i$ be a contraction into rows at $w$ from a space $H_i$
split by assignments on $S$. The columns respect their labels.
Let $\widehat C_i$ be obtained from $C_i$ by setting to zero any
selection of the private rows born at $w$ carrying exactly $S$.
For either row or coefficient spaces write
\[
             \pin_H A=\sum_{x:\,\dom x=H} D_x A D_x .
\]
This operation keeps the entries where both arguments carry the
same labels on $H$.

At $\beta=(T,y)$ use the list
$\cK_\beta=\bigoplus_{i\le\beta}H_i[y]$, retaining assignments
passing to $y$. For $\ell\le\beta$ the map
$D_{\ell\beta}:\cK_\beta\to\cK_\ell$ restricts the list to
$i\le\ell$, extends by zero and multiplies block $i$ by
$d_{\ell\beta}(i)=P^{|S\sm I||y\sm z|/2}$. Let $U_\beta$
have columns $V^S_{w,y} C_i$ for $i<\beta$ on the surviving
blocks. Form $B[\beta]$ from $U_\beta^*U_\beta$ by subtracting
at $i\le j=(S',w')<\beta$ the blocks
\[
 d_{j\beta}(i) C_i^* (V^S_{w,w'})^* C_j
\]
and their transposes, subtracting the diagonal only once.
The row and column of the last index $\beta$ are set to zero.

Take weights $D_i\succ0$ on $H_i$ and $X_\beta\succeq0$ on
$\cK_\beta$ vanishing at its last block, both preserving their
index labels $S,T$, respectively. Use a subscript $\bt$ at $\ell$
for compression to $i\le\ell$ with $d(i,\ell)=\bt$. In particular
the subscript $\bzero$ keeps just the block $\ell$. Put
\begin{align*}
 K_\ell&=\pin_I\sum_{\beta\ge\ell} q_\beta D_{\ell\beta}
            X_\beta D_{\ell\beta}^*,&
 L_i&=D_i+K_{i,\bzero}/q_i,\\
 \mathcal D_\ell&=\bigoplus_{i\le\ell} L_i,&
 Y&=\sum_i q_i\tr\widehat C_i D_i\widehat C_i^*,
 \qquad Z=\sum_\beta q_\beta\tr X_\beta .
\end{align*}
Here and below the direct sums use the passing assignments.
Notice that $\sum_i\tr K_{i,\bzero}=Z$, by summing the diagonal
blocks of each $X_\beta$. For $a,\bar a\ge1$ bounded by fixed powers
of $P$, assume the two inequalities
\begin{align}
 K_{\ell,\bt}&\preceq \bar a^t q_\ell\mathcal D_{\ell,\bt},
 \label{wi:dc}\\
 \sum_{i\ge b:\, d(b,i)=\bt} q_i
 \pin_H\big[(V^H_{u,w})^*\widehat C_i\widehat C_i^* V^H_{u,w}\big]
 &\preceq a^t q_b I,\qquad b=(H,u).
 \label{wi:pc}
\end{align}
We call \eqref{wi:dc} the coefficient cap and \eqref{wi:pc}
the row cap. Both bound a sum over extensions of a fixed index.
The first bounds the coefficients from earlier indices after a
test at a later index. The second bounds the columns from later
indices pulled back to the earlier rows.

\begin{theorem}\label{wi:pairtheorem}
With $C$ a fixed power of $P$, \eqref{wi:dc} alone gives
\begin{equation}\label{wi:dual}
 \sum_\ell q_\ell^{-1}\tr \widetilde K_{\ell,\bt}^2
     \le (C\bar a)^t Z,\qquad
 \widetilde K_\ell=\mathcal D_\ell^{-1/4}K_\ell
                                   \mathcal D_\ell^{-1/4} .
\end{equation}
With both caps, for fixed $\eps>0$ we have
\begin{equation}\label{wi:coupled}
 \Big|\sum_\beta q_\beta\tr X_\beta B[\beta]\Big|\le\eps(Y+Z)
\end{equation}
when $L$ is a sufficiently large power of $P$ depending on the
exponents in $a,\bar a$ and on $\eps$, and $\upsilon$ is sufficiently
small.
\end{theorem}

The point of \eqref{wi:dual} is the absence of a factor such as
$\binom{k+m}{t}$. Even at $t=1$ that factor could be unbounded for
fixed $P$. We will prove a general estimate for intermediate
assignments that removes this factor. Applying it in the order
of the indices gives \eqref{wi:dual}. Applying it with the two
lists reversed gives the corresponding estimate on rows.
Cauchy--Schwarz then lets us pair them in \eqref{wi:coupled}.

\subsection{Links across two lists}\label{wi:cross}
We recall two estimates. For the bilinear form and the positive
families of \eqref{eq:bilcut}, suppose
\[
 |\Phi(f,g)|\le[f]_A[g]_B,\qquad
 \|A\|_D^2\le A_*^2n^{-.99|D|},\qquad
 \|B\|_D^2\le B_*^2n^{-.99|D|}.
\]
Then for a graph $H$ of matching number $j>0$,
\begin{equation}\label{wi:sign}
                     |\Phi(\xi_H)|\le n^{-.18j} A_* B_* .
\end{equation}
Indeed apply \eqref{eq:bilcut} and restore
$\kappa^{|H|}\le P^{(k+m)j}\le n^{\upsilon j}$.
There are at most $n^{2\upsilon j}$ possible graphs. To see
this choose a minimum cover and the domains of the neighbours
of its vertices, using the two families.

\paragraph{A positive link correction.}
Suppose $V$ is a contraction into rows carrying first-list labels
with $\|D_x V\|^2\le n^{(-1+3v)|x|}$ for any prescribed labels,
where $D_x$ selects rows extending $x$ and $v=10^{-7}$.
Let $J_w$ multiply each row by the square root of the product
of $1+\xi$ to a second-list assignment $w$. For $\rho=10^{-5}$
and $q_*=n^{-1+\rho}$ we can take symmetric matrices satisfying
\begin{equation}\label{wi:inv}
 0\preceq R(w)\preceq I,\quad R(0)=I,\quad
 \|J_w V R(w)\|\le2,\quad
 \sum_{c\ne0}q_*^{|c|} (\Delta_{s,c} R)^2\preceq n^{-2\rho} I .
\end{equation}

Here $\Delta_{s,c}R=\sum_{d\subseteq c}(-1)^{|c|-|d|}R(s+d)$
and the sum runs over extensions off any fixed $s$.
To prove this, expand $J_w^2-I$ using the nonempty graphs.
Apply Lemma~\ref{ang:signed} to each graph and multiply its
certificate by $\kappa^{|H|}$. Extend each certificate to the
allowed partial assignments by zero. The preceding counts give
positive matrices $\Gamma_c$, including $c=0$, with
\[
 V^*(J_w^2-I)V\preceq\sum_{c\subseteq w}\Gamma_c,\qquad
 \sum_c \omega^{|c|}\Gamma_c\preceq n^{-.15}I,
                  \qquad \omega=n^{-1+60\rho}.
\]
Use the construction of Section~\ref{ang:inverse} with the nonempty
$\Gamma_c$, taking $R(w)=N_w^{-1}$. Then
$V^*J_w^2V\preceq N_w+\Gamma_0$. This proves the link bound.
The difference bound is \eqref{ang:shift} since $N_w\succeq I$
and $q_*\le Q$. The calculation of \eqref{ang:growth} and
\eqref{ang:energy} uses only downward closure and the bound on
the number of subdomains, which here is at most $2^{\upsilon N}$.
The same statements hold with the two lists interchanged.

\subsection{Intermediate assignments}\label{wi:mix}
A column may occur at many intermediate assignments. Even at
distance one the number of choices can grow with the number
of positions. To bound the total squared Gram norm we group
pairs of occurrences by their meet and join. The prices decrease
in geometric mean as these move apart.

For assignments $T=(x_T,z_T)$ on the two lists, take the order
\[
 T\le D \quad\Longleftrightarrow\quad x_T\supseteq x_D,\ z_T\subseteq z_D .
\]
Fix starting sizes $s,b_0$ and use nonnegative levels
$\bt=(a,b)=(s-|x_T|,|z_T|-b_0)$. Write $T:\bt$ and $t=a+b$, and
use the same convention for $\bj,\bu,\bd$ and their totals.
The origins $h$ have level zero. Use a direct sum of coefficient
spaces on the origins, with $D_T$ selecting $h\le T$ and $Q_y$
selecting $h$ with all pairs from $x_h$ to $y$ successful.
For every endpoint $\beta=(x_\beta,y)$ take a matrix
$B_\beta=B_\beta D_\beta Q_y$. Put
\begin{align}
 W_T&=(P^{a(|y|-|z_T|)/2}B_\beta D_T)_{\beta\ge T},
 &K_T&=W_T^*W_T,\qquad Y=\sum_\beta\|B_\beta\|_{\HS}^2 .\label{wi:W}
\end{align}
This is a vertical stack of row blocks indexed by $\beta$.
Thus $W_T$ is the portion of the original matrix $(B_\beta)_\beta$
whose origin and endpoint lie on either side of $T$, with a
scalar on each row block. We assume $K_T\preceq q_\bt I$ and
\begin{equation}\label{wi:q}
 q_{a-1,b},q_{a,b+1}\le n^{-1+v} q_{a,b},\qquad
 q_{\bt-\bd}q_{\bt+\bd}\le P^{-10000d^2}q_\bt^2
\end{equation}
at available levels, $\bd\ge0$. Each $q_\bt$ is positive.

\begin{lemma}\label{wi:wm}
For an absolute constant $C$ and any positive block diagonal
$D$ on the origins,
\begin{equation}\label{wi:wt}
 \sum_{T:\bt}\tr\big((W_T D W_T^*)^2\big)
       \le P^{Ct}q_\bt \sum_\beta \|B_\beta D\|_{\HS}^2 .
\end{equation}
\end{lemma}

A difficulty in the lemma is that the same entry of $B_\beta$
can occur in many $W_T$. To see where a saving can come from,
consider the entries common to $W_T$ and $W_{T'}$. Their origins
lie below both indices and their endpoints above both. Thus they
also occur at the meet and join. For indices at the same level,
the meet and join lie at equal displacements on opposite sides
of that level. The last inequality of \eqref{wi:q} gives a saving
quadratic in this displacement. Making this argument for the
large singular directions requires two extra steps. We have to
keep the links present on the common entries, and we have to
bound the number of ways to pass through a given meet and join.

\begin{proof}
We first prove, for $r=3/2,2$,
\begin{equation}\label{wi:mom}
  q_\bt^{1-r}\sum_{T:\bt}\tr K_T^r \le P^{Ct}Y .
\end{equation}
Level zero follows by the cap and $\sum_h\tr K_h=Y$.
Assume $Y>0$. At level $\bt$ fix a band
$[\theta q,P\theta q)$ with $q=q_\bt$, $\theta=P^{-\ell}$
and $\ell$ a nonnegative integer. Let $V_T$ be an isometry
onto this spectral subspace of $K_T$, and put
\[
 H(\bt,\ell)=\sum_{T:\bt}\tr V_T^* K_T V_T,\quad
 \varphi(\bt,\ell)=\log_P\max(1,H(\bt,\ell)/Y),\quad
 w(t,\ell)=1+t+\sqrt\ell/32 .
\]

Each band contributes at most $(P\theta)^{r-1}H$ to the left
side of \eqref{wi:mom}. We describe first the common calculation
for all bands.

Write $T-x$ for $T$ with an internal prescription $x$ inserted,
and $T+z$ for $T$ with an exterior prescription $z$ added. On
origins below $T$ use as labels $x_h\sm x_T$ and on endpoints
above $T$ use $y\sm z_T$. Let $D_x,\pi_z$ select the corresponding
prescriptions. Directly from \eqref{wi:W},
\begin{equation}\label{wi:prescriptions}
 D_x K_T D_x\preceq P^{m|x|}K_{T-x},\qquad
 W_T^*\pi_z W_T=P^{a|z|}D_T K_{T+z}D_T ,
\end{equation}
with zero for unavailable prescriptions. The first change
enlarges the endpoint list. The second keeps the old selector.

\paragraph{A first bound.}
Put $O_T=W_T V_T/\sqrt{\theta q}$ and consider the block matrices
\[
 A_T(\beta,h)=\sqrt{\theta q}\,O_T[\beta] V_T[h]^*
       \prod_{\substack{i\in x_h\sm x_T\\j\in y\sm z_T}}
            (1+\xi_{ij})^{1/2}\qquad(h\le T\le\beta).
\]
Extend by zero outside the indicated interval. On nonzero
entries the product is the multiplier of \eqref{wi:W} times the
indicator that $x_h$ passes to $y$. Pairing their sum against
$B_\beta D_h$ therefore gives $H$. For
$\cR_0=\sum_{\beta,h}\|\sum_T A_T(\beta,h)\|_{\HS}^2$ this proves
$H^2\le Y\cR_0$.
We claim
\begin{equation}\label{wi:rough}
 H/Y\le
 \begin{cases}
  2\binom ka\binom mb,&\theta\ge n^{-v},\\
  \theta^{-.02},&\theta<n^{-v},
 \end{cases}
 \qquad
 \sum_{T:\bt}\tr K_T^2\le n^{2\upsilon}qY .
\end{equation}

For a single $T$ the sum of squared norms of its blocks is
$\theta q$ times the trace pairing of the positive arrays
$V_T[h]^* V_T[h]$, $O_T[\beta]^*O_T[\beta]$ against
the product of $1+\xi$. The empty graph gives
$H_T=\tr V_T^* K_T V_T$. By \eqref{wi:prescriptions} and
\eqref{wi:q}, sums of either array with $l$ labels prescribed
are at most $\theta^{-1} n^{(-1+2v)l} I$.
Thus in \eqref{wi:sign} we may take the squared constants to
be $\theta^{-1}$ times the respective total traces, by bounding
one copy of each sum. Since $\theta q\rank V_T\le H_T$,
each nonempty graph of matching size $j$ costs at most
$\theta^{-1}n^{-.18j}H_T$. It also costs at most
$n^{\upsilon j}H_T$ by absolute values.
Summing the first estimate for $j>20\log_n(1/\theta)$ and
the second up to that cutoff gives at most $2H_T$ including
the empty graph when $\theta\ge n^{-v}$, and
$3\theta^{-.001} H_T$ otherwise. There are at most
$\binom ka\binom mb\le n^\upsilon$ intermediates at any entry.
Cauchy--Schwarz now proves the bounds on $H$, and summing with
weights $\min(1,P\theta)$ gives the last assertion.

Put $\lambda=1+\log_P(2N)$. We use two refinements. For
$t\le\lambda^2$ we need to remove the cost of choosing even one
position. For $t>\lambda^2$ we can afford a cost $P^{O(\lambda^2)}$
but must control link multipliers of size $P^{O(t^2)}$.

\paragraph{Testing an earlier level.}
For $\bj\le\bt$ and $J:\bj$, define $A_{J,T}(\beta,h)$
by the formula for $A_T$ on $h\le J\le T\le\beta$, using
$x_J\sm x_T$ in the product in place of $x_h\sm x_T$.
The product now tests $x_J$ against $y$ on the support of
the two factors. Thus
\begin{align}
 \cR_{\bj}
 &=\sum_{J:\bj,\beta,h}\Big\|\sum_T A_{J,T}(\beta,h)
                                      \Big\|_{\HS}^2 \notag\\
 &=\sum_{J:\bj,\beta\ge J}
 \Big\|\sum_{J\le T\le\beta:\,T:\bt}
 P^{(2a-j_1)(|y|-|z_T|)/2}
 B_\beta V_T V_T^* D_J\bone_{\{x_J\text{ passes to }y\}}
                  \Big\|_{\HS}^2 .\label{wi:R}
\end{align}
At $\bj=0$ this agrees with $\cR_0$. Write
$\cR=\max_{\bj\le\bt}\cR_\bj$. The advantage of varying $\bj$
is that we can bound the overlap of the large singular subspaces
on all origins below $J$, by the very quantity we are estimating.
Specifically,
\begin{equation}\label{wi:F}
 \sum_{J:\bj}\tr F_J^2\le q_{\bj}\cR/(\theta q)^2,
 \qquad F_J=\sum_{T\ge J:\,T:\bt}D_J V_T V_T^*D_J .
\end{equation}
Indeed let $C_J$ be the vertical stack of the inner sums
over $\beta$ in \eqref{wi:R}. Multiplication by $W_J^*$ makes
the passing test automatic, and gives
\[
 W_J^* C_J=P^{j_1(b-j_2)/2}
       \sum_{T\ge J}D_J K_T V_T V_T^* D_J
              \succeq \theta q F_J .
\]
The inequality uses the fact that $V_TV_T^*$ is a spectral
projection of $K_T$. Consequently
$(\theta q)^2\tr F_J^2\le \|W_J^* C_J\|_{\HS}^2
\le q_\bj\|C_J\|_{\HS}^2$. Sum over $J$.

\paragraph{Correcting a pair.}
Consider two indices $T,T'$ in the square,
with meet $U$ and join $D$ of levels $\bu=\bt-\bd$ and
$\bt+\bd$. Thus $x_U=x_T\cup x_{T'}$, $z_D=z_T\cup z_{T'}$
and the other two assignments are intersections. Write
$u=x_U\sm x_T,\ z^+=z_D\sm z_T$.
We work with $\theta\ge n^{-v}$ and use two choices.
For the short calculation take all $\bj\le\bt$ and assume
$t+\sqrt\ell$ bounded by a fixed power of $\lambda$.
Then $P^{O(t^2+\ell)}=n^{o(1)}$. For the long calculation
take $\bj=0$ and $t>\lambda^2$.
In each case we correct the links to the positions on which the
two indices differ. The cost will first be bounded on the
individual terms $A_{J,T}$, where all positions can be counted
without a loss depending on the link multipliers.

Write $X_T=W_T/\sqrt{\theta q}$ and
$U_T=\sqrt{\theta q}\,W_T K_T^\dagger V_T$, using the inverse
on the range. Thus $U_T$ is a contraction and
\[
             O_T=X_T V_T,\qquad V_T=X_T^* U_T.
\]
Both $X_T$ and $X_T^*$, on their respective output rows, have
squared norm at most $\theta^{-1} n^{(-1+2v)l}$ after prescribing
$l$ labels, by \eqref{wi:prescriptions}. In particular $U_T$
and $V_T$ admit corrections by \eqref{wi:inv}. For $U_T$ the
factor to the right of $X_T$ is $\theta q K_T^\dagger V_T$, a
contraction. Denote the corrections for $V_T$ and $U_T$
by $R^{\rm out}_T$ and $R^{\rm in}_T$ respectively.
Use $R^{\rm in}_T=I$ throughout the short calculation, where
we will only need the outer correction.

The two corrections act on the same band space. We will use
the one for the origin side on the endpoint side, and conversely.
What makes this possible is the following bound. For a set $B$
of output positions of $M=O_T$ or $V_T$ replace each row block
carrying labels $y$ by
\[
                 M_B[y]=M[y] R(y|_B),
\]
using the corresponding correction, out for $O_T$ and in for
$V_T$. Only present labels are used. We have
\begin{equation}\label{wi:selective}
 \|M_B-M\|\le n^{-\rho/2},\qquad
 \|D_x M_B\|^2\le 2\theta^{-1} n^{(-1+2v)|x|}.
\end{equation}
Here $D_x$ denotes prescription on the relevant side. Indeed on
these rows use the subset expansion of $R$ based at $s=x|_B$.
The constant term is $D_x M R(s)$. On a fixed fresh domain
of size $l>0$ the terms $D_{x+c} M\Delta_{s,c}R$ have orthogonal
ranges for distinct assignments $c$. Their sum has squared norm
at most
\[
 \theta^{-1} n^{(-1+2v)(|x|+l)} q_*^{-l} n^{-2\rho}
\]
by \eqref{wi:inv}. Relative to
$\theta^{-1/2}n^{(-1+2v)|x|/2}$ the sum of these norms is at most
$n^{\upsilon-\rho-(\rho-2v)/2}$. This proves \eqref{wi:selective},
taking $x$ empty for the first claim. The same estimates hold with absolute constant factors when
using $R^2$, by applying the argument twice.
In each pair write $R_o=R^{\rm out}_T(z^+)$,
$R_i=R^{\rm in}_T(u)$. In $A_{J,T}$ use the replacements
\[
 O_T[\beta]\longmapsto O_T[\beta]R_o^2,\qquad
 V_T[h]\longmapsto V_T[h]R_i,
\]
and likewise on the second member.
All the required labels are present since $h\le U$ and
$\beta\ge D$. We claim that the total change in the expanded
sum is at most $n^{-\rho/4}H$.

Indeed fix $T$, the two domains of correction and the domain
of $x_J\sm x_T$. Use the latter fixed domain in the link product
and sum over all $\beta,h$ where the prescribed positions are
present. The sum of squared errors is at most $n^{-.8\rho}H_T$.
To see this, change one factor at a time and repeat the trace
pairing proving \eqref{wi:rough}. The empty graph now costs at
most $O(\theta^{-1} n^{-\rho}H_T)$ by \eqref{wi:selective}.
All other graphs together cost at most $n^{-.16}H_T$ by
\eqref{wi:sign}, since a difference still satisfies the
prescription bound up to absolute factors and $\theta^{-1}\le n^v$.
The same squared sum before or after the changes is at most
$4H_T$. There are at most $n^{2\upsilon}$ choices of the three
domains. At fixed $\beta,h,T$ there are at most $n^\upsilon$
choices of $J$ and at most $n^\upsilon$ partners $T'$.
Cauchy--Schwarz now proves the claim since $\upsilon\ll\rho$.

\paragraph{Expansion.}
At fixed $\bd$ write
\[
 L_{TD}=P^{ad_2/2} Q_{z_D} V_T R_o^2,\qquad
 I_{TU}=D_U V_T R_i .
\]
We have $\|L_{TD}\|\le2$ by \eqref{wi:inv}.
For functions of $(U,h)$ and $(D,\beta)$ put
\begin{align*}
 G_D(f)&=\sum_{T\vee T'=D}L_{TD} I_{TU}^* f_U I_{T'U} L_{T'D}^*,
 & K_D(g)&=\sum_{\beta\ge D}g(D,\beta)W_{D,\beta}^*W_{D,\beta},\\
 \Phi(f,g)&=\sum_{D:\bt+\bd}\tr G_D(f)K_D(g).
\end{align*}
Here $f_U$ is diagonal with values $f(U,h)$ and both members
of a pair have level $\bt$, with a common predecessor.
For a fixed pair, $U$ is determined by $T,T'$ and $D$ is their
join. With this notation we claim that the corrected sum at the
given displacement is a sum over graphs. A graph $H'$ on
$x_h\sm x_U$ and $y\sm z_D$ with $l$ incident internal positions
contributes
\begin{equation}\label{wi:term}
 \binom{u_1-l}{j_1}\binom{u_2}{j_2}
          P^{(a-j_1)d_2}\Phi(\xi_{H'}) .
\end{equation}

Put $e=|y|-|z_D|$. The multiplier in \eqref{wi:R} squares to $P^{(2a-j_1)d_2}P^{(a+d_1)e}P^{(u_1-j_1)e}$.
The first two factors supply the scalars in \eqref{wi:term},
$L_{TD},L_{T'D}$ and $K_D$. The projection onto $Q_{z_D}$
is automatic on the outer factors against $K_D$.
Both outer origins ensure $x_U$ passes to $y$.
The middle origin $h\le J$ ensures $x_h$ passes to $z_D$,
as it passes to $z_T$ and $z_{T'}$. Consequently the last
factor together with the passing test equals the product of
$1+\xi$ on $x_J\sm x_U$ and $y\sm z_D$. Expand in graphs.
For a given graph, the choices $h\le J\le U$ are counted by the
two binomials, by choosing the labels to delete from $x_h$
and to add to $z_h$.

In particular a needed endpoint absent from these differences
gives zero. For both calculations put
$F_U'=\sum_{T\ge U} I_{TU}I_{TU}^*$ and use the arrays
\[
 \mathcal M_{U,h}=(F_U')^{1/2}D_h(F_U')^{1/2},
     \qquad \mathcal N_{D,\beta}=W_{D,\beta}^*W_{D,\beta}.
\]
Their labels are the two assignment differences in the graph.
We have
\begin{equation}\label{wi:pair}
 \sum_D\|G_D(f)\|_{\HS}^2\le 16\cdot 2^{4t}[f]_{\mathcal M}^2,
 \qquad |\Phi(f,g)|\le4\cdot2^{2t}[f]_{\mathcal M}[g]_{\mathcal N}.
\end{equation}
Each outer entry has at most $2^{4t}$ pairs, as an origin below
$D$ allows at most $\binom{\bt+\bd}{\bt}\le2^{2t}$ intermediates
of level $\bt$. Apply Cauchy--Schwarz there and remove the two
outer factors in squared norm at cost $16$. Enlarge the resulting
sum of squared norms of $I_{TU}^* f_U I_{T'U}$ to all pairs
above $U$. The result is $\sum_U\tr F_U' f_U F_U' f_U$, proving
\eqref{wi:pair}.

\paragraph{Short levels.}
Here $F_U'=F_U$. For fixed domains $X,Z$,

\begin{align*}
 \|\mathcal M\|_X^2
     &\le n^{-.99|X|} q_{\bu}\cR/(\theta q)^2,&
 \|\mathcal N\|_Z^2
     &\le n^{2\upsilon-.99|Z|}q_{\bt+\bd}Y .
\end{align*}
Indeed prescribing $x$ in $x_h\sm x_U$ compresses $F_U$
to the origins below $U-x$, obtained by inserting $x$ into $x_U$.
The compression is dominated by $F_{U-x}$, and $U-x$
determines $U$ for fixed $X$. Now use \eqref{wi:F} and
\eqref{wi:q}. Prescribing $z$ in $y\sm z_D$ gives
$P^{(a+d_1)|Z|}D_D K_{D+z}D_D$, with $z$ added to $z_D$.
Apply the rough second moment in \eqref{wi:rough}.
Combining with
$P^{2k|Z|}\le n^{2\upsilon |Z|}$ and \eqref{wi:q} gives the bound.
Impossible domains contribute zero.

Summing \eqref{wi:term} for all nonempty graphs via
\eqref{wi:sign}, \eqref{wi:pair} and curvature in \eqref{wi:q}
gives at most $n^{-.15}\sqrt{\cR Y}$ at each displacement.

The empty graph contributes
$\binom{\bu}{\bj}P^{-j_1d_2}\sum_D\tr K_D G_D^0$
with $G_D^0=P^{a d_2}G_D(1)$. We have
\begin{equation}\label{wi:G}
 \|G_D^0\|\le 16\cdot 2^{4t},\qquad
 q_{\bt+\bd}\sum_D\|G_D^0\|_{\HS}^2
       \le P^{\beta}\cR,\qquad \beta=2\ell+12t^2-8000d^2.
\end{equation}
The second bound follows from \eqref{wi:pair}, \eqref{wi:F} and
\eqref{wi:q}. For the first, insert $Q_{z_D}$ also at the
middle origin. Thus $G_D^0=\sum_{T\vee T'=D} Z_{TD} Z_{T'D}^*$
where
\[
 Z_{TD}=P^{ad_2}Q_{z_D}V_T R_o^2 V_T^* Q_{z_D}.
\]
Indeed the supports of $V_T$ and $V_{T'}$ already impose $D_U$
on their common origins. By \eqref{wi:inv},
$\|Z_{TD}v\|\le4\|D_T v\|$. At every middle coordinate there
are at most $2^{2t}$ choices of $T$. Apply Cauchy--Schwarz to
the quadratic form there and then use the same count in summing
$\|D_T v\|^2$ over $T\le D$, as required.

\paragraph{Closing the estimate.}
Take
\[
 M=\max_{\bd\le\bt,\,u\ge0}
 \big(\varphi(\bt+\bd,u)-\tfrac12 [u-\beta]_+\big)
\]
over available levels and integer bands, with $\beta$ as in
\eqref{wi:G}. The maximum is nonnegative. For each band of
$K_D$ with $u\le\beta$, the first bound of \eqref{wi:G} gives
a contribution at most $16\cdot 2^{4t}P^M Y$ to
$\sum_D\tr K_D G_D^0$. For $u>\beta$ the second bound and
Cauchy--Schwarz give
\[
 \sqrt{P^{1-u+\beta}\cR H(\bt+\bd,u)}
       \le P^{-(u-\beta)/4}\sqrt{P^{1+M}\cR Y}.
\]
Sum the geometric tail. There are at most $1+2\ell+12t^2$
earlier bands and at most $(1+t)^2$ displacements. Including
the binomial factors and the errors gives
\[
 \cR\le P^{O(w)}(P^M Y+\sqrt{P^M\cR Y}),
 \qquad 2\varphi(\bt,\ell)\le C_4 w+M ,
\]
using $H^2\le Y\cR$ both for the correction error and for the
second inequality. Here and above $t>0$ suffices.

To bound the recursion set
\[
 \delta=\lambda^{-1/2},\qquad
 S=\sup_{\ell\le vN,\,\bt}
       (\varphi(\bt,\ell)-A w-\delta w^{6/5})_+
\]
for a sufficiently large absolute $A$. The extra term in the
barrier keeps every positive excess in our range. Indeed
\eqref{wi:rough} gives $\varphi\le 1+t\log_P(2N)$ on these bands,
so at a positive excess $w\le O(\lambda^{15/2})$.
In particular $\beta=o(N)$ in \eqref{wi:G}. A candidate with
$u>vN$ cannot attain $M$, by the tail in \eqref{wi:rough}.
For any remaining candidate put $e=[u-\beta]_+$. Then
\[
 w(t+d,u)\le 1+t+
 \sqrt{32^{-2}+8000^{-1}}\sqrt{2\ell+12t^2+e}
 \le 1.6 w(t,\ell)+.04\sqrt e .
\]
Consequently $w(t+d,u)^{6/5}\le 1.9 w^{6/5}+O(e^{3/5})$
by convexity. Substitution gives
\[
 2(\varphi(\bt,\ell)-Aw-\delta w^{6/5})
       \le (C_4-.4 A)w+S+O_A(1)
\]
since the penalty $e/2$ absorbs the powers of $e$.
Thus $S=O_A(1)$. For $1\le t\le\lambda^2$ we have
$\delta t^{6/5}\le t$. Summing the bound on $H$ with weights
$(P\theta)^{r-1}$ now proves \eqref{wi:mom} on these levels.
Indeed the residual series has exponents at most
$O(1+\ell^{3/5})-\ell/2$, and the tail $u>vN$ is covered by
\eqref{wi:rough}.

\paragraph{Long levels.}
Take $A_*$ a large absolute constant and put
\[
 \Gamma=\max\Big(1,\max_{\bt}
  \frac{\sum_{T:\bt}\tr K_T^2}{q_\bt P^{A_*(1+t)}Y}\Big),
 \qquad Y_t=\Gamma P^{A_*(1+t)}Y .
\]
Here we use $\cR_0$ and $I_{TU}=D_U X_T^* U_T R_i$.
To estimate the compressions of $F_U'$ let $x$ prescribe
$g$ additional internal labels off $x_U$. Then
\begin{equation}\label{wi:fresh}
 D_x F_U' D_x\preceq
 \frac{4(2N)^d}{\theta q}
          P^{-u_1d_2+mg} K_{U-x}.
\end{equation}
In fact on these rows replace the exponent $a$ in $X_T$
by $u_1$ and insert $J_u$ on $U_T R_i$.
This preserves every entry because the tests from $u$ to
$y\sm z_T$ have passed. The latter product with $J_u$ has
norm at most two. Each endpoint now occurs for at most
$(2N)^d$ intermediates between $U$ and the endpoint at level
$\bt$. The squared multiplier ratio to $K_{U-x}$ is at most
$P^{-u_1d_2+mg}$. Indeed, for $b'=|y|-|z_T|$, the exponent of
the squared ratio is
\[
 u_1 b'-(u_1-g)(b'+d_2)
           =-u_1d_2+g(b'+d_2)\le -u_1d_2+mg .
\]
Summing the positive endpoint Grams proves \eqref{wi:fresh}.

Since $U-x$ determines $U$ for fixed domain, \eqref{wi:fresh}
and \eqref{wi:q} give
\begin{align*}
 \|\mathcal M\|_X^2
 &\le n^{-.99|X|}
 \big(4(2N)^d P^{-u_1d_2}/(\theta q)\big)^2 q_{\bu}Y_{t-d},\\
 \|\mathcal N\|_Z^2
 &\le n^{-.99|Z|} q_{\bt+\bd}Y_{t+d}.
\end{align*}
The second estimate follows as in the short calculation,
using $Y_{t+d+|Z|}/Y_{t+d}=P^{A_* |Z|}=n^{o(|Z|)}$.
Apply \eqref{wi:pair} and \eqref{wi:sign} to \eqref{wi:term},
including the empty graph at unit cost. As $\sqrt{Y_{t-d}Y_{t+d}}=Y_t$, the result for this
displacement including the scalar is at most
\[
 C\,2^{2t}(2N)^d P^{d_1d_2-5000d^2}\theta^{-1}Y_t .
\]
Summing gives at most $P^{O(t+\lambda^2)}\theta^{-1}Y_t$
by completing the square in $d$. Combining this with the
error $n^{-\rho/4}H$ and $H^2\le Y\cR_0$ gives
\[
       H\le P^{O(t)}\theta^{-1/2}\sqrt{Y Y_t}\qquad(t>\lambda^2).
\]
All implied constants here are independent of $A_*$. The
number of bands with $\theta\ge n^{-v}$ is $O(N)$, absorbed by
$P^{O(t)}$ in this range. Sum with weights $(P\theta)^{r-1}$
and use the tail in \eqref{wi:rough}. We obtain for $r=3/2,2$
\[
 q_\bt^{1-r}\sum_{T:\bt}\tr K_T^r
       \le P^{O(t)}\sqrt{Y Y_t}\qquad (t>\lambda^2).
\]
Taking $A_*$ large enough gives $\Gamma=1$, by applying the
last estimate or the short estimate at a maximizing level.
This proves \eqref{wi:mom}.
\paragraph{Inserting the weights.}
At level zero \eqref{wi:wt} follows from the cap on each
origin. Otherwise let $E_\lambda$ project $D$ onto
$[\lambda,2\lambda)$, over positive dyadic $\lambda$.
Each projection respects the origin splitting, so \eqref{wi:mom}
applies to $B_\beta E_\lambda$ by compression.
For $Y_{T,\lambda}=W_T E_\lambda W_T^*$ and
$Z_\lambda=\lambda^2\sum_\beta\|B_\beta E_\lambda\|_{\HS}^2$,
H\"older gives, for $\lambda\ge\mu$,
\[
 \lambda\mu\sum_T\tr Y_{T,\lambda}Y_{T,\mu}
 \le \lambda\mu
  \Big(\sum_T\tr Y_{T,\lambda}^{3/2}\Big)^{2/3}
  \Big(\sum_T\tr Y_{T,\mu}^{3}\Big)^{1/3}
 \le P^{Ct} q_\bt(\mu/\lambda)^{1/3}
                    Z_\lambda^{2/3}Z_\mu^{1/3}.
\]
For the cube we used the cap with the second moment. Sum at
each fixed ratio by H\"older and then geometrically over the
ratios. As $D\preceq 2\sum_\lambda\lambda E_\lambda$ and
$\sum_\lambda Z_\lambda\le\sum_\beta\|B_\beta D\|_{\HS}^2$,
this proves \eqref{wi:wt} after increasing $C$.
\end{proof}

\subsection{Applying the estimate in both directions}\label{wi:pairproof}
\begin{proof}[Proof of Theorem~\ref{wi:pairtheorem}]
Apply Lemma~\ref{wi:wm} with fixed origin sizes $|S|,|w|$
and weight $L_i^{1/2}$ in each block. To prove \eqref{wi:dual}
use the origin $(s,w)$ with $s$ assigning $S$. At endpoint
$\beta$ split by the assignment to $T$ and take the columns of
$\sqrt{q_\beta}X_\beta^{1/2}$ in block $i$ multiplied on the right
by $L_i^{-1/2}$. Thus the column Gram at $\ell$, split by the
assignment to $I$, is exactly
$\mathcal D_{\ell,\bt}^{-1/2} K_{\ell,\bt}\mathcal D_{\ell,\bt}^{-1/2}$,
since the multiplier is $d_{\ell\beta}(i)$.
The cap is \eqref{wi:dc}. The prices $\bar a^t q_\ell$ satisfy
\eqref{wi:q}, with curvature $L^{-d^2}$ since the quadratic
part of the exponent of $L$ is $-(|I|-|z|)^2/2$.
The weighted Gram has the positive eigenvalues of
$\widetilde K_{\ell,\bt}$. The input weight cancels the initial
$L_i^{-1/2}$, giving $Z$ after summation over the origin sizes.
This proves \eqref{wi:dual}.

Reverse the lists and take $(w,s)$ as origin. A row born at
$v'$ carrying exactly $x$ defines endpoint $(v',x)$, with entries
from $\sqrt{q_i}\widehat C_i$. The intermediate assignment at $b=(H,u)$
is $(u,s_H)$ for $s_H$ assigning $H$. The two components of the
displacement are interchanged. The multiplier is now
$P^{(|w|-|u|)(|x|-|H|)/2}$ on passing entries, precisely the one
in $V^H_{u,w}$. The row Gram cap \eqref{wi:pc} gives the same
column cap and the prices $a^t q_b$ again satisfy \eqref{wi:q}.
Thus
\begin{align}
 \sum_b q_b\tr M_{b,\bt}^2 &\le (Ca)^t(Y+Z),\label{wi:phys}\\
 M_{b,\bt}&=\sum_{i\ge b:\,d(b,i)=\bt}\frac{q_i}{q_b}
 \pin_H\big[(V^H_{u,w})^*\widehat C_i L_i^{1/2}
                       \widehat C_i^* V^H_{u,w}\big].\notag
\end{align}
Indeed the input cost is bounded by $Y+\sum_i\tr K_{i,\bzero}=Y+Z$.

\paragraph{Pairing.}
Consider the $i,j$ block at $\beta=(T,y)$ with $i=(S,w)$,
$j=(S',w')$ both strictly below $\beta$. A common endpoint makes $w,w'$ compatible, and
a common row requires the assignments on $S,S'$ to agree on
$S\cap S'$. Hence we may take
\[
 \ell=i\vee j=(S\cap S',w\cup w')=(I,z),\qquad
 b=i\wedge j=(S\cup S',w\cap w')=(H,u).
\]
Write $\bt=d(i,\ell)$ and $\br=d(j,\ell)$. Then
$d(b,i)=\br$, $d(b,j)=\bt$ and $q_\ell q_b=L^{-tr}q_iq_j$.

Let $A_{bi}=(V^H_{u,w})^*\widehat C_i$, and define $A_{bj}$
similarly. On rows at $b$ let $L'$ be the product of the factors
$1+\xi$ from the row labels outside $H$ to $y\sm z$. Let
$\epsilon_{ij}$ be one for comparable indices and zero otherwise.
On the passing assignments at $\beta$ the exact identity is
\begin{equation}\label{wi:rowidentity}
 B[\beta]_{ij} = d_{\ell\beta}(i)d_{\ell\beta}(j)
 P^{(t_1r_2+t_2r_1)/2}\,
               A_{bi}^*(L'-\epsilon_{ij}I) A_{bj} .
\end{equation}

To see this, first use the full $C_i,C_j$. Factor both
transports to $y$ through $z$. The part beyond $z$ gives
$d_{\ell\beta}(i)d_{\ell\beta}(j)L'$, since the tests from $H$
to $y$ have passed. The common row is already available at $u$.
If it carries $l$ labels, the squared product of the multipliers
from $w,w'$ to $z$ has exponent
\[
 (l-|S|)t_2+(l-|S'|)r_2
   =(l-|H|)(r_2+t_2)+t_1r_2+t_2r_1
\]
in base $P$. The first term on the right comes from the two
transports from $u$ normalized at $H$. At a comparable pair,
setting $L'=I$ gives precisely the block subtracted in defining
$B[\beta]$.

The remaining terms can use $\widehat C$ on both sides.
A nonempty graph in $L'$ requires a row label outside $H$.
For the empty graph, a row deleted
from $C_i$ carries exactly $S$ and is born at $w$. If it meets
$C_j$, then $S'\subseteq S$ and $w\subseteq w'$, so $i\le j$.
Such a contribution was subtracted. The argument for $C_j$
is the same.

For fixed $\bt,\br$ write $\Phi(f,g)$ for the sum in
\eqref{wi:coupled} before absolute values with the remaining
graph factor in \eqref{wi:rowidentity} replaced by $f$ on the
row labels outside $H$ at
$b$, times $g$ on $y\sm z$ at $\ell$. For the empty graph we
use $\Phi(1,1)$ only when $t,r\ge1$. We claim
\[
 |\Phi(f,g)|\le (P/L)^{tr/2} [f]_{\mathcal A'}[g]_{\mathcal B'}.
\]
Here, writing $M_b=M_{b,\br}+M_{b,\bt}$, take
$\mathcal A'_{b,x}=\sqrt{q_b}\, M_b^{1/2}D_x M_b^{1/2}$ for
individual rows $x$. Take $\mathcal B'_{\ell,\beta}$ to be
$q_\ell^{-1/2}$ times the contribution of $\beta$ to
$\widetilde K_\ell$ on the union of the lists $\bt,\br$.

To see this, insert $L_i^{1/4},L_j^{1/4}$ at the two ends of the
row pairing and their inverses on the coefficient side. Apply
Cauchy--Schwarz on pairs with weights $q_\ell$ on the row side.
Use $P^{t_1r_2+t_2r_1}q_\ell\le(P/L)^{tr}q_iq_j/q_b$.
The column assignments together fix $H$, allowing pinching there.
Thus the squared row factor is bounded by
\[
 (P/L)^{tr}\sum_b q_b\tr M_{b,\br} f_b M_{b,\bt} f_b
 \le (P/L)^{tr}[f]_{\mathcal A'}^2 ,
\]
where $f_b$ acts diagonally. Enlarging to all pairs at $b$ adds
nonnegative squares. On the coefficient side pinch at $I$ since the rows agree
there. The scalars $d_{\ell\beta}$ and the inverse fourth powers
give the indicated blocks of $\widetilde K_\ell$, weighted by
$g(\ell,\beta)$ before summing in $\beta$. For each fixed $\ell$
a given pair $i,j$ occurs just once, because its meet is
determined by the pair. Extending the sum of squared block norms
to the whole matrix on the two lists gives the asserted bound.

For domains $X,Z'$ we have
\[
 \|\mathcal A'\|_X^2\le 4(Ca)^{t+r}(Y+Z)n^{-.99|X|},
 \qquad
 \|\mathcal B'\|_{Z'}^2\le4(C\bar a)^{t+r} Z n^{-.99|Z'|}.
\]
At the empty domain these are \eqref{wi:phys} and \eqref{wi:dual},
using that the squared norm of a positive two-by-two block matrix
is bounded by twice the sum for its diagonal blocks.
On the first side $X$ off $H$ gives extra pinching. For $g=|X|$
and $b'=(H\cup X,u)$,
\[
 \pin_X M_{b,\bt}\preceq
 P^{mg}(q_{b'}/q_b) M_{b',\bt+(g,0)} .
\]
All previous terms occur with this change in multipliers.
On the other side prescribing $g$ exterior labels off $z$
extends $\ell$ to $\ell'$ by those labels. The selected sum is
a compression of the extended matrix at displacements increased
by $(0,g)$, with the two list factors $P^{t_1g/2},P^{r_1g/2}$
on the corresponding lists, before the scalar $q_\ell^{-1/2}$.
The old coefficient indices already pass to these $g$ labels
in every nonzero selected entry. Thus the extension, which
removes failing assignments, has lost no entries.
In each case the fixed domain allows recovery of the old index.
The price ratio is at most $n^{(-1+v/2)g}$, absorbing the extra
cost $P^{2(k+m)g}(Ca\bar a)^g$.

The empty graphs therefore cost at most
\[
 4(Y+Z)\sum_{t,r\ge1}(1+t)(1+r)
       (P/L)^{tr/2}(C^2a\bar a)^{(t+r)/2} .
\]
This is at most $\eps(Y+Z)/2$ for large enough $L$, since
$2tr\ge t+r$. For nonempty graphs \eqref{wi:sign} saves
$n^{-.18j}$ even when either displacement vanishes.
Summing costs $o(Y+Z)$ since there are at most $n^{2\upsilon j}$
graphs at matching size $j$ and
$(C^2a\bar a)^{k+m}\le n^{.01}$ by choosing $\upsilon$ small.
\end{proof}

\clearpage
\section{Constructing the local spaces}\label{sec:localconstruction}

It remains to prove Lemma~\ref{lem:local}. We are given a single
block, a probability law on its physical rows and a list of vectors.
The answer must contain the given list, up to a common change
of weight on a small set of rows. Two parts of the assertion
are important even for the space with empty tag at level zero.
Every direction in that space needs a representation of bounded
norm in columns, and the columns which give substantial weight
to a fixed label should come with the corresponding tag.
Requiring these properties at one index creates demands at other
indices. For example the spaces reached by restricting a column
at a new position must have the same properties.

We handle all indices simultaneously. At $j$, the sum of the
matrices
\[
               V_{ij} C_i C_i^* V_{ij}^* \qquad (i<j)
\]
measures the coverage already available from the preceding columns
$C_i$. We want to add columns at $j$ only on directions where
this sum is small. As explained in Appendix~\ref{app:incidence},
there can be many repetitions in the list. We will restrict
the coefficient vectors to a subspace of known dimension. Its
defining equations take care of the comparable pairs. Theorem~\ref{wi:pairtheorem}
handles the other pairs.

We next construct the nested spaces with the right dimensions.
At this stage their directions are free. We choose them by
equations. A request to include a direction in a space contributes
a positive matrix on its orthogonal complement. We call such
a matrix a \emph{pressure}. The equations impose an upper bound
on their sum, so a request with multiplier tending to infinity
gives an exact inclusion. Another set of pressures controls the
norms needed in the Gram matrix calculation. A weighted count
of ranks shows that we can afford all the requests. Finally a
continuation argument gives a connected family of solutions to
the equations, starting with the private coordinates.

Here is how the equations fit together. Use a parameter
$\lambda\in[0,1]$ to multiply the given columns. There will
be three sets of unknowns.
\begin{enumerate}
\item At each step and index choose a subspace, given by a frame
of lines and one real number per line. Its equation bounds the
pressure on the orthogonal complement
(Sections~\ref{sec:births} and~\ref{sec:contact}).
\item To represent these subspaces by columns choose two matrices
$W,G$ at each index and step. The first records the incoming
columns on the new part of the space. The second determines which
of their coefficient directions we can use. Their equations and
the resulting rank estimates are in Sections~\ref{if:frame}
and~\ref{if:pressure}.
\item On each physical row choose a scalar $t_x$ multiplying the
given vectors. Where the row estimate has slack its equation
will force $|t_x|=1$. The final weight on the row is $t_x^2$.
\end{enumerate}
All estimates will first be proved for any solution of the
equations. Existence is proved in Section~\ref{sec:birth-continuation}
by continuing from $\lambda=0$. Section~\ref{sec:detectors} treats
a difficulty in this argument. The signs of the new coordinates
are immaterial, and we must exclude solutions fixed by a nontrivial
change of signs.

\subsection{Levels and prices}\label{sec:prices}

Let $P=1/p\ge2$, $N=\log_P n\to\infty$ and $N/2\le K\le C_0 N$.
Use $k$ positions in the block and exterior assignments on at
most $s$ of the remaining positions. Write
$i=(T,w)\le j=(U,y)$ for $T\supseteq U,\ w\subseteq y$.
The displacement is $d(i,j)=(|T\sm U|,|y\sm w|)$, with total
$|d(i,j)|$. Use the prices
\[
 q_i=n^{(-1+\sigma)|T|+(-1+\alpha)|w|}
  L^{-\binom{|T|}2-\binom{|w|}2+|T||w|},\quad
 \gamma=2\sigma,\quad R=\lceil20(K+1)/\gamma\rceil .
\]
We take $\alpha=2\cdot10^{-8}$, $\sigma$ a sufficiently small
fixed reciprocal power of two, and
$\zeta=\sigma\alpha/10^4,\ \varepsilon=\sigma^{6000}$.
Assume $(k+s)(\log_n L+1/N)\le\zeta$ and
$\varepsilon(k+s)\le D/20$, where $D$ is a fixed positive multiple
of $N$ with $D\le K$.

We use one chain, with short steps for the matrix estimates
and longer steps when adding a label. Put
\[
 J=\lfloor\gamma\log_{4096}n\rfloor,\quad
 \beta=n^{\gamma/J}\in[4096,8192],\quad
 \omega_{i,e}=q_i\beta^{-e},\quad -JR\le e\le JhR=:E.
\]
Here $h$ is the number of blocks. In the product construction
level $l$ uses step $Jl$, at price $q_i n^{-\gamma l}$.
For $c_T=\binom{|T|}2$ retain the birth $(i,e)$ precisely when
\begin{equation}\label{eq:apscores}
 \psi_i-e\log_n\beta\le D/2,\quad
 \psi_i=\log_n q_i+(1+\varepsilon)|T|-c_T/N-\varepsilon |w|.
\end{equation}
Write $e_i$ for the first retained step. All indices are
omitted at $-JR$ and retained at $E$. Adding one tag increases
$\psi$ by a number strictly between zero and $\gamma$, and adding
an exterior label decreases it by a number between $1/2$ and $2$.
Thus $e_j\le e_i$ for $i\le j$. Retention persists under adding
one tag and increasing $e$ by $J$, or adding $a$ exterior labels
and decreasing $e$ by $2Ja$. In the latter case the target
step is in range, since any retained source has
$e\log_n\beta\ge -2s-D$ and $\gamma R\ge20(K+1)$. At every retained
birth
\begin{equation}\label{eq:appriced}
 \omega_{i,e}\le n^{.55D-|T|}P^{c_T},\quad
 (\sigma-4\zeta)|T|-|w|-e\log_n\beta\le D .
\end{equation}
The second assertion uses the lower price bound
$\log_n q_i\ge(-1+\sigma-\zeta)|T|+(-1+\alpha-\zeta)|w|$.

\subsection{Choosing the subspaces}\label{sec:births}

We first describe the variables. The equations selecting their
values will come later. Two features of the construction are
useful. It builds all inclusions into the spaces themselves, so
they survive limits. Also, a new direction can move continuously
from a private coordinate to an arbitrary direction in the old
rows. We keep the private coordinate throughout this motion.

\subsubsection{One family of subspaces}

Use $i=(S,w)\le j=(T,y)$ when $S\supseteq T$ and $w\subseteq y$,
including agreement of values. Work separately on each assignment
to $S$. A row at $i$ carries labels on a set $A\supseteq S$,
agrees with the assignment on $S$, and passes all edge tests to
$w$. The transport $V_{ij}$ multiplies this row by
\[
                 p^{-|A\setminus S|\,|y\setminus w|/2}
\]
if it passes to $y$, and kills it otherwise. Its assignment at $j$
is the restriction to $T$. A new private block at $i$ carries
exactly the given labels on $S$. Its coordinates are available
at $j$ precisely for $i\le j$ and passing assignments. All sums
of earlier blocks below use this convention. In particular a
private coordinate is transported from its birth with multiplier
one. On a chain $i\le j\le k$, with $k=(U,z)$, we have
\begin{equation}\label{eq:birth-chain}
 V_{jk} V_{ij}=
       p^{-|S\setminus T|\,|z\setminus y|/2} V_{ik}.
\end{equation}
The factor is the multiplier of $V_{jk}$ on a private coordinate
born at $i$. If the assignment at $i$ fails to pass to $k$,
every row carrying it is killed.

Suppose we start with spaces $K_i$ of available rows, split by
assignment, with $V_{ij}K_i\subseteq K_j$. These can be the
original physical spaces or the outputs of a previous family.
In the physical spaces keep only rows $x$ with $\mu(x)>0$.
Process the indices in any order respecting $\le$. At $i$ take
the span $P_{<i}$ of the earlier columns transported here, and put
\[
 Z_i=\left(K_i\oplus\bigoplus_{j<i}R_j\right)\ominus P_{<i}.
\]
Make a new private copy $R_i$ of $Z_i$, writing
$\iota_i:R_i\to Z_i$ for its identification. This operation at
one assignment will be called a birth. For now $P_i,R_i,Q_i$
denote its output, new private block and orthogonal complement.
We use the same letter for a subspace and its orthogonal projection.

Choose a full orthogonal frame of lines in $Z_i$ with unit
representatives $u_1,\ldots,u_d$. Let $e_a=\iota_i^*u_a$, and
give each line a nonzero real number $b_a$. Add to $P_{<i}$
the columns
\[
                    e_a+b_a^{-1}u_a,\qquad 1\le a\le d,
\]
obtaining $P_i$. Transport these columns to every later index.
Their private coordinates form a triangular matrix with diagonal
one at each passing destination. Indeed the vector $u_a$ uses only input
and earlier rows. Consequently, on each assignment,
\begin{equation}\label{eq:birth-dim}
 \dim P_{<i}=\sum_{j<i}\dim R_j,\qquad
 \dim P_i=\sum_{j\le i}\dim R_j,\qquad
 \dim Z_i=\dim R_i=\dim Q_i=\dim K_i,
\end{equation}
where $Q_i=(Z_i\oplus R_i)\ominus(P_i\ominus P_{<i})$.
Equation~\eqref{eq:birth-chain} gives $V_{ij}P_i\subseteq P_j$.

All spaces can be recorded in fixed Euclidean spaces. At each
birth take a fresh ambient copy of the preceding ambient rows,
and use in it just the copy of $Z_i$. The projection onto this
copy is given by the formula defining $Z_i$. Thus all the
preceding projections have rational entries in local coordinates.
For the projection onto a span, choose independent columns $C$
and use $C(C^*C)^{-1}C^*$. A frame is recorded by the projections
onto its ordered lines. In fact the added columns are the image of
the map $v\mapsto v+\sum_a b_a^{-1}u_a u_a^*\iota_i v$ on $R_i$,
so no choice of orientation is involved.

\paragraph{Taking closures.}
Take the simultaneous closure of the finite constructions,
including the earlier-span projections. We allow $b_a=0$ in
this closure. Later, when passing to limits of the equations,
we also allow $b_a\to\pm\infty$, using the bounded coordinates
\[
       c_a=\frac{b_a}{\sqrt{1+b_a^2}},\qquad
       d_a=\frac{1}{\sqrt{1+b_a^2}} .
\]
A limiting span is the limit of its projections. All the ranks
in \eqref{eq:birth-dim} and all transport inclusions persist by
continuity of the recorded projections. At the birth itself
everything is explicit. The added space has orthonormal basis
$d_a u_a+c_a e_a$, and the map
\begin{equation}\label{eq:birth-unitary}
     \Theta_i:R_i\longrightarrow Q_i,\qquad
     \Theta_i e_a=c_a u_a-d_a e_a
\end{equation}
is an isometry onto $Q_i$. This remains true at every limit
regardless of the behavior of earlier columns. In particular
$b_a=0$ puts $e_a$ entirely in $Q_i$, while $d_a=0$ puts it
entirely in $P_i$. We call a family pure when each birth adds
just its private coordinates. Set $\Psi_i=Z_i\Theta_i$. We have
\begin{equation}\label{eq:birth-vacant}
                \Psi_i^*\Psi_i=R_i P_i R_i.
\end{equation}
One may transfer any positive test $Y$ on $R_i$ to $Q_i$ by
$\Theta_iY\Theta_i^*$ with no change in norm or trace.

\subsubsection{A decreasing construction of the levels}

Use the steps defined above, with $e_-=-JR$ and $e_+=JhR$.
At $e_++1$ take
$\widetilde P_i^{\,e_++1}$ to consist of all available physical rows.
Proceed in decreasing order of $e$. Apply the construction above
with input $\widetilde P_i^{\,e+1}$ and denote its output and
new block by $\widetilde P_i^{\,e}$ and $R_i^e$. At omitted
indices put both equal to zero. This is consistent since there
is then no retained predecessor. After all levels are built put
\[
 P_i^e=\widetilde P_i^{\,e}\oplus
          \bigoplus_{\substack{f<e\\j\le i}}R_j^f
             \quad(e\le e_++1),\qquad
 Q_i^e=P_i^{e+1}\ominus P_i^e .
\]
Restoring the lower private rows gives $P_i^e\subseteq P_i^{e+1}$
and $V_{ij}P_i^e\subseteq P_j^e$. At every retained birth $Q_i^e$
is precisely its complement in \eqref{eq:birth-dim}. For $e\le e_+$
the dimension of $P_i^e$ is the total dimension of the passing
private blocks through level $e$.

At finite nonzero parameters these spaces have simultaneous bases at
each fixed exterior assignment $y$. Use the column of each passing
private coordinate, transported to $y$ with its birth tag.
For $(T,y,e)$ use the sublist born through level $e$ with tag
containing $T$. It is in $P_{T,y}^e$ by transport and nesting.
In decreasing order of birth level, then in order of construction
at that level, its private pivots form a triangular matrix with
diagonal one. The count just proved makes it a basis. Hence all
limiting projections are simultaneously approximable by systems
with these bases.

Since $P_i^{e_-}=0$, we obtain an orthogonal decomposition by setting
\[
 H_i^e=Q_i^{e-1}=P_i^e\ominus P_i^{e-1}
            \qquad (e_-<e\le e_++1).
\]
For $e_-<e\le e_+$ we have
\begin{equation}\label{eq:birth-layers}
 P_i^e=\bigoplus_{f\le e}H_i^f,\qquad
 V_{ij}H_i^e\subseteq\bigoplus_{f\le e} H_j^f,\qquad
 \dim H_i^e=\sum_{j\le i}\dim R_j^e .
\end{equation}
The last space $H_i^{e_++1}$ accounts for the complement at the top
birth. Its dimension is the number of available physical rows at $i$.
The formulas in \eqref{eq:birth-layers} include the first retained
level of each index. There
$H_i^e=P_i^e$ since all predecessors at lower levels were omitted.
At a pure system the input $Z_i$ of each birth equals $K_i$,
a sum of whole earlier coordinate blocks.

We may group simultaneous births by the integer
\[
             1+e_+-e+k-|S|+|w| ,
\]
where $k$ is the size of the block. Indeed every private block
used in the input at $(S,w,e)$ was born either at this same level
at a strict predecessor or at a higher level at a weak predecessor.
All these births have strictly smaller group number.

\subsection{Signs and matrix equations}\label{sec:contact}

Again suppress the level and work at a single birth. An ordered
orthogonal frame of $d$ lines has $\binom d2$ parameters. With
the $d$ numbers $b_a$ this gives $\binom{d+1}2$, precisely the
dimension of a symmetric equation on $Q_i$. We use all the
lines even when some of the $b_a$ coincide.

\paragraph{Changes of coordinates.}
Order is immaterial, so we divide by permutations of the
lines and their parameters. Changing the sign of $b_a$ amounts
to reflecting $e_a$ in the private block. Apply this reflection
at every passing copy. An orthogonal change of the old rows acts
on $Z_i$ and is copied to $R_i$. Apply these rules successively
to the later births. They define a finite group action, since
transport on a private block is scalar and conjugating a
reflection by an isometry gives reflection in the transported
line. Include independent physical signs, acting also on the row
variables $t_x$ by the corresponding signs. Their scalar row
residuals, which use $|t_x|$, are invariant. The action on the
recorded projections and the frame lines is polynomial. Indeed
reflection in the line with projection $L$ has matrix $I-2L$.
The action preserves the finite constructions and hence their
closure.

Both $\Theta_i$ and $\Psi_i$ intertwine these changes. For instance,
negating $b_a$ and reflecting $e_a$ changes the right side of
\eqref{eq:birth-unitary} by precisely the required sign on the
input. This also holds at $b_a=0$. Our reduction tests use $\Theta_i,\Psi_i$.
They omit the bare identification $\iota_i$, which can fail
to intertwine these changes.

A nonidentity symmetry fixing a point acts nontrivially on
the physical or private rows. Indeed either some physical
coordinate is reflected, in which case $t_x=0$ there, or we can
take the first nontrivial birth. Its input is fixed pointwise,
so its distinct frame lines cannot be permuted. It must reflect
one of its private lines with $b_a=0$. This observation concerns
the actual private blocks, excluding the unused part of any
ambient copy.

\paragraph{A fixed positive form.}
We shall arrange that at zero source the equations choose a
unique frame up to signs and permutations. For this purpose
construct a block diagonal positive form $M$, with
$I\preceq M\preceq2I$. Give the physical coordinates and all
births distinct positive integer numbers $r$. On a physical
coordinate put $1+3^{-r}$. At a birth with number $r$ put
\[
                M|_{R_i}=I_{R_i}+3^{-r}\Psi_i^*M\Psi_i .
\]
Here the right side uses only the earlier rows. This construction
is continuous and equivariant. In the pure system with positive
signs $c_a=1$, each $\Psi_i$ simply identifies the new private
block with its input, and this input is a sum of whole earlier
blocks. It follows by induction that the form is independent
of the frames there and has simple spectrum. Indeed distinct
blocks have spectra in the disjoint intervals
$[1+3^{-r},1+2\cdot3^{-r}]$, and simplicity within each new
block follows from simplicity on the preceding rows.

\paragraph{Slack.}
Let $\varepsilon_{\rm sl}>0$. With $M_{Z_i}$ denoting compression to $Z_i$,
set
\[
 B_i=\sum_a b_a e_a e_a^*,\qquad
 L_i=\varepsilon_{\rm sl} \Theta_i B_i\iota_i^*:Z_i\longrightarrow Q_i,\qquad
 S_i=L_i M_{Z_i} L_i^* .
\]
The factor $b_a$ in $B_i$ cancels the private sign introduced
by $\iota_i^*$, so that $L_i$ and $S_i$ are equivariant.
For a continuous positive pressure $T_i^{\rm all}$ on $Q_i$, including
all additional tests, impose the symmetric equation
\begin{equation}\label{eq:birth-contact}
                        I_{Q_i}=T_i^{\rm all}+S_i .
\end{equation}
It implies
\[
   T_i^{\rm all}\preceq I_{Q_i},\qquad
   \varepsilon_{\rm sl} |b_a|\le1,\qquad
   \|S_i R_i\|\le 2\varepsilon_{\rm sl} .
\]
Indeed $L_iL_i^*\preceq S_i\preceq I_{Q_i}$ and
$\|R_iL_i\|=\max_a\varepsilon_{\rm sl}|b_a|d_a\le\varepsilon_{\rm sl}$.
Thus in every limit as $\varepsilon_{\rm sl}\to0$, the slack is zero
on the image of $Q_iR_i$. This is the only complementary
slackness property needed in the rank estimates. For fixed
$\varepsilon_{\rm sl}$ all equations may be considered on the compact
region $|b_a|\le 2/\varepsilon_{\rm sl}$, with no zero on that boundary.

\subsection{The first retained step}\label{sec:first}

At a retained $(i,e)$ we will take a positive contraction
$C_i^e$ on $H_i^e$, extended by zero and split by assignments
at $i$. Put $\mathcal A_i^e=(C_i^e)^2$. Use zero at omitted
indices. To bound the transport back to $i$ we can impose a
pressure on $H_i^e=Q_i^{e-1}$, except at the first retained step
$e_i$. There is no birth at $(i,e_i-1)$ on which to put it.
Here we bound that contribution from the row constraints alone.

Recall that $\mu$ is a mixture of uniform clique laws on subsets
of the internal positions, with arbitrary splitting among copies.
Suppose the columns satisfy
\begin{equation}\label{op:row}
 \sum_{j,r} \omega_{j,r}(\mathcal A_j^r)_{xx}\le n^{D/10}\mu(x)
 \quad\text{on physical rows}.
\end{equation}
Every private row at $a=(S,z)$ carries an internal clique on $S$,
since initially the inputs are clique rows and a new private block
uses an assignment of the tag present on a nonzero input.
Let $\pin_S$ denote pinching by assignments on $S$.
Use the following test at a retained birth $(a,t)$.
\begin{equation}\label{eq:aptest}
 \Xi_a^t=\sum_{\substack{j\ge a,\ r\le t\\(j,r)\ne(a,t)}}
       \frac{\omega_{j,r}}{\omega_{a,t}}\,
       \pin_S(R_a^t \mathcal A_j^r R_a^t).
\end{equation}
Both the same step at strict successors and lower steps at the
same index are included. The exact birth is excluded. If
$O_j^r=\sum_{d\le r}R_j^d$ and
$Y=\sum_{j,r} \omega_{j,r}\rank((I-R_j^r)C_j^r)$, then
\begin{equation}\label{op:trace}
 \sum_{a,t}\omega_{a,t}\tr \Xi_a^t\le
 \sum_{j,r}\omega_{j,r}\tr((I-O_j^r)\mathcal A_j^r)\le Y .
\end{equation}
Indeed the private projections at each fixed $j,r$ on
interchanging sums are orthogonal and supported off $O_j^r$.
This holds on all common reducing summands.

Use the isometry $\Theta_a^t:R_a^t\to Q_a^t$ at the birth.
Add $\kappa_0 \Theta_a^t \Xi_a^t (\Theta_a^t)^*$ to its pressure, for
$0<\kappa_0\le1$. The cap $2I$ gives
$\Xi_a^t\preceq(2/\kappa_0)R_a^t$.
The sum of squared Hilbert--Schmidt norms of the additions with birth
prices is at most $2\kappa_0 Y$ by \eqref{op:trace}.

\begin{lemma}\label{op:boundary}
For $e=e_i$ the following bound holds on the entire row space at
$i$, with an absolute constant $C$ for fixed $0<\kappa_0\le1$.
\begin{equation}\label{eq:apomcap}
 \sum_{\substack{j>i\\ r\le e}}
     2^{e-r}\frac{q_j}{q_i}\pin_T(V_{ij}^*\mathcal A_j^r V_{ij})
       \preceq C\kappa_0^{-1} I .
\end{equation}
\end{lemma}

\begin{proof}
Fix an assignment on $T$ and stack the operators
$(\mathcal A_j^r)^{1/2}V_{ij}$ with the square roots of the displayed
weights. Since $2^{e-r}q_j/q_i\le \omega_{j,r}/\omega_{i,e}$,
we use the latter weights. On the physical rows the squared
norm is at most
\[
  2 n^{D/10-|T|}P^{c_T}/\omega_{i,e}=o(1).
\]
In fact the mass of the assignment weighted by $|V_{ij}|^2$
is at most $2n^{-|T|}P^{c_T}$. Integrate the free vertices of
each internal clique, including their normalized tests to the
new exterior labels. At one vertex the product of the normalized
indicators has mean $1+O(P^{k+s}n^{-.4})$ by the site estimate,
also giving the clique normalization. Now apply Cauchy--Schwarz
at each component with weights $\mu(x)$ and use \eqref{op:row}.
The last bound follows from omission at $e-1$.

Consider a private block $(a,t)$ with $a=(S,z)\le i$, $t\ge e$.
Write $g=|S\sm T|$, $\Delta=c_S-c_T$. At $j=(U,y)>i$ put
$u=|y\sm w|$. There are at most $2n^g P^{-gu-\Delta}$
assignments $x$ on $S\sm T$ contributing to the transport.
Indeed require all edges to the new exterior labels, to $T$
and among the $g$ new labels, integrating as before.
The squared multiplier $P^{gu}$ cancels the exterior part
of this count. Splitting a vector $v=\sum_x v_x$ by these labels
gives
\[
 \|(\mathcal A_j^r)^{1/2}V_{ij}v\|^2
 \le 2n^g P^{-\Delta}\sum_x\|(\mathcal A_j^r)^{1/2}v_x\|^2.
\]
Multiply by $\omega_{j,r}/\omega_{i,e}$, sum, and use
\eqref{eq:aptest}, which applies since $j>i\ge a$.
The squared norm on the block is at most
\[
 4\kappa_0^{-1} n^g P^{-\Delta}\omega_{a,t}/\omega_{i,e}.
\]
For $a=i$ the last factor after $4\kappa_0^{-1}$ is
$\beta^{e-t}$. For $a<i$, retention at $(a,t)$ and omission
at $(i,e-1)$ give
\[
 n^g P^{-\Delta}\omega_{a,t}/\omega_{i,e}
       \le \beta n^{-\varepsilon |d(a,i)|} .
\]
Summing the latter bounds over $a<i$ and $t$ costs at most
$\beta((1+n^{-\varepsilon})^{k+s}-1)$ times a polynomial in
$\log n$, hence $o(1)$. Here $z$ is a subassignment of $w$
and all values on $S$ were already counted together.
Cauchy--Schwarz over the orthogonal blocks proves the claim,
for instance with $C=20$.
\end{proof}

\subsection{A frame for the nested spaces}\label{if:frame}

At a fixed exterior assignment a column can have many descriptions.
A label may already have been recorded when the column was introduced.
It may also have been recorded later by restricting the column.
We need a lower bound on the sum of the Gram matrices coming from
all these descriptions. Simply taking a basis of each new space
modulo the old ones would give no bound on the change of basis.

We make two choices together. At each index we retain a subspace of
the list of earlier coefficients. We also choose new columns on the
rows where this list gives poor coverage. The comparable pairs in
the Gram matrix of the list will pay for restrictions we put on
its coefficients. The estimate for the other pairs is
Theorem~\ref{wi:pairtheorem}. A useful feature is that the same
columns give coverage at every level of the nested family.

\subsubsection{Earlier coefficients}

Use the indices $i=(S,w)\le j=(T,y)$ of the Gram pairing theorem
and write $V_{ij}=V^S_{w,y}$. We work at the subdivided levels
$e_-<e\le e_+$, with prices $\omega_{i,e}=q_i\beta^{-e}$,
$4096\le\beta\le8192$. Recall that
\begin{equation}\label{if:flag}
 H_i^e=P_i^e\ominus P_i^{e-1},\quad
 \dim H_i^e=\sum_{h\le i}\dim R_h^e[w],\quad
 V_{ij} H_i^e\subseteq P_j^e=\bigoplus_{r\le e}H_j^r .
\end{equation}
Here a bracket retains the passing slices of a private block, as
in \eqref{eq:birth-layers}. Write $H_i=\bigoplus_e H_i^e$.
The extra space $H_i^{e_++1}=Q_i^{e_+}$ is needed only when
testing the rows.

We now choose the positive contractions $C_i^e$ of
Section~\ref{sec:first}. The goal is that
all the columns through level $e$, transported from indices up to
$i$, cover $P_i^e$ with a lower bound independent of the number
of steps. The second goal is to control the total price of the
ranks $\rank (I-R_i^e)C_i^e$. On a pure family, $C_i^e=R_i^e$
would achieve both goals. In fact the preceding columns there
give exactly the private directions of the strict predecessors.
We retain the same number of earlier coefficients in general.

At $i$ in level $e$ let $\mathcal K_{<i}^e$ be the direct sum of
the earlier $H_h^e$ on the passing slices. Our unknowns include
subspaces $\mathcal B_i^e\subseteq\mathcal K_{<i}^e$ and maps
\[
 W_i^e:\mathcal B_i^e\longrightarrow H_i^e,\qquad
 G_i^e:\mathcal B_i^e\longrightarrow\mathcal B_i^e,\quad
 G_i^e=(G_i^e)^* .
\]
Use the list multipliers $D_{ij}$ of the Gram pairing theorem.
Require
\begin{align}
 \dim\mathcal B_j^e
   &=\sum_{i<j}\big(\dim H_i^e[y]-\dim\mathcal B_i^e[y]\big)
     =\sum_{i<j}\dim R_i^e[y], \label{if:dim}\\
 v\in\mathcal B_j^e&\ \Longrightarrow\
 w_i=D_{ij}v|_{\mathcal K_{<i}^e}\in\mathcal B_i^e,\qquad
       (W_i^e)^*v_i=G_i^e w_i\quad (i<j).        \label{if:rel}
\end{align}
The formulas hold on each assignment of the recorded labels.
Here $\mathcal B_i^e[y]$ keeps whole assignment summands at
$i$ passing to $y$. In $w_i$ the multiplier $D_{ij}$ extends
by zero on each individual earlier block failing at $j$.
In particular $\dim\mathcal B_j^e\le\dim H_j^e$ by \eqref{if:flag}.

Here is how to include these spaces in the rational parametrization.
Take free matrices on the ambient spaces of the lists, compressing
their inputs and outputs to the indicated subspaces. Work first
where every $W_i^e$ is injective. For fixed $j$ impose
\eqref{if:rel} in increasing order of $i$. The preceding equations
give $w_i\in\mathcal B_i^e$. Indeed for $h<i<j$ the two restrictions
to the list before $h$ differ from direct restriction by the scalar
$P^{|S_h\setminus S_i||y_j\setminus y_i|/2}$, which is also the
multiplier on the $h$ block in $D_{ij}$. Here $S_i,y_i$ are the
internal tag and exterior assignment at $i$. Surjectivity of $(W_i^e)^*$
now gives exactly $\dim\mathcal B_i^e[y]$ independent equations on
the new block $v_i$. This proves the first equality of \eqref{if:dim},
and the second follows by induction. Thus the injective choices are
open and dense, successively in the free matrices. The projections
onto the resulting kernels are rational on these charts. Record
them in the common closure. Both \eqref{if:dim} and \eqref{if:rel}
persist there, even when a pivot loses rank.

All calculations of ranks and traces below also apply on a common
reducing summand, meaning a projection commuting with all the
recorded maps and projections. On a list use its direct sum on the
respective blocks. The projection respects the physical singletons,
private blocks and labels. We use \eqref{if:rel} on such a summand,
but do not assume \eqref{if:dim} there.

\subsubsection{The equations for the columns}

Fix a small absolute threshold $\tau_0=10^{-6}$. All spectral cuts
in this section interpolate linearly between their stated thresholds.
Set
\begin{align}
 U_i^e&=[V_{hi}C_h^e]_{h<i}|_{\mathcal B_i^e},&
 U_{i,te}&=\Pi_{H_i^t} U_i^e,& W_i^e&=U_{i,ee}. \label{if:incoming}
\end{align}
The outputs of $C_i^e$ lie in $H_i^e$, so $U_{i,te}=0$ for $t>e$.
Write $U_i$ for the row of the $U_i^e$, and $U_i^{\le e}$ for
its restriction to input levels at most $e$.
We shall specify positive tests $J_i^e$ on $\mathcal B_i^e$ and
positive contractions $F_i^e$ on $H_i^e$. Use the equations
\begin{align}
 G_i^e={}&16\sum_{t<e}2^{e-t} U_{i,te}^*(C_i^t)^2 U_{i,te}
       +(W_i^e)^*(F_i^e)^2 W_i^e+N_0 J_i^e, \label{if:G}\\
 Z(W,G)={}&\big(\max(W^*W,\tau_0 I)+\delta^{-1}G\big)^{-1},
      \qquad C_i^e=I-W Z(W,G) W^* .             \label{if:col}
\end{align}
In the last formula $W=W_i^e$, $G=G_i^e$ and the identity acts on
$H_i^e$. The maximum is a spectral operation. The parameters are a
large $N_0$ and then a small $\delta>0$, chosen at fixed dimensions.
We have $0\preceq C_i^e\preceq I$ since $W^*W\preceq Z(W,G)^{-1}$.
Let $C_i$ denote the orthogonal sum of these maps.

To see the role of the inverse, set $G=0$ for the moment.
On a left singular vector of $W$ of singular value $a$,
the new column has eigenvalue $(1-a^2/\tau_0)_+$. Thus a
direction already well represented at this level requires
no new column. A positive addition to $G$ enlarges the
new column at a rank cost at most the rank of the addition.

The point of the positive terms in \eqref{if:G} is the following
inequality. In the notation $B[j]$ of the Gram pairing theorem
use the full list with the last block zero, extending coefficients
by zero when needed. For $v\in\bigoplus_e\mathcal B_j^e$ one has
\begin{equation}\label{if:positive}
 \|U_j v\|^2-\langle v,B[j]v\rangle
 \ \ge\ \tfrac12\|v\|^2+
 N_0\sum_{i<j,e}\langle w_i^e,J_i^e w_i^e\rangle .
\end{equation}
Indeed $\|W Z^{1/2}\|\le1$, $\|Z^{1/2}G^{1/2}\|\le\sqrt\delta$.
By \eqref{if:rel},
\[
 \|C_i^e v_i^e-v_i^e\|
          \le\sqrt{\delta\|G_i^e\|}\,\|w_i^e\|.
\]
The left side of \eqref{if:positive} is the sum over $i<j$ of
\[
 \sum_t\|C_i^t v_i^t\|^2+
       2\sum_{t\le e}\langle C_i^t v_i^t,U_{i,te}w_i^e\rangle .
\]
The first sum and the terms $t=e$ give
$\sum_e(\|v_i^e\|^2+2\langle w_i^e,G_i^e w_i^e\rangle)$
up to an error bounded by $o_\delta(1)\|v\|^2$ at fixed dimensions
and $N_0$. All tests used below have fixed finite bounds independent
of $\delta$. For $t<e$ the absolute value including the factor two
is at most
\[
 \tfrac14\,2^{t-e}\|v_i^t\|^2+
            4\,2^{e-t}\|C_i^t U_{i,te}w_i^e\|^2 .
\]
Sum the first terms geometrically and use \eqref{if:G} for the
second ones. This proves \eqref{if:positive}.

\subsubsection{A lower bound at every level}

Part of $J_i^e$ will be a positive test $J_{i,0}^e$ excluding
certain coefficients from the lower bound. Set
\[
 D_i^{\rm filt}=\bigoplus_e(I+N_0 J_{i,0}^e)^{-1/2},
 \qquad \widetilde U_i=U_iD_i^{\rm filt}.
\]
We specify $F_i^e$ so that for every $e$ and $v\in P_i^e$,
\begin{equation}\label{if:cover}
 \|v\|\le 2\|C_i v\|+
          2\tau_0^{-1/2}\|(\widetilde U_i^{\le e})^*v\|.
\end{equation}
For the proof omit $i$. Choose strictly increasing numbers
$.01<d_e<.02$. Proceed in increasing order of $e$ and set
\[
 A_e=d_e I+\tau_0^{-1}\widetilde U^{\le e}
                 (\widetilde U^{\le e})^*
                   -\bigoplus_{t<e}(I-F^t)^2
                 \quad\text{on }P^e .
\]
The last sum is extended by zero on $H^e$. Take $F^e$ to be the
cut on the left singular vectors of $\Pi_{H^e}A_e^{-1/2}$ which
is zero up to singular value $.9$ and one from $1$ on. Thus
\[
 \bigoplus_{t\le e}(I-F^t)^2
     \preceq d_e I+\tau_0^{-1}\widetilde U^{\le e}
                                    (\widetilde U^{\le e})^* .
\]
In fact $\|(I-F^e)\Pi_{H^e}A_e^{-1/2}\|\le1$. This also proves
inductively that each $A_e$ is positive definite, since adding
another input level only increases the Gram on the right.
By \eqref{if:G}--\eqref{if:col},
$\|(I-C^e)F^e\|\le\sqrt\delta$. Apply $I-C$ to $Fv+(I-F)v$
where $F=\bigoplus_t F^t$. The last two bounds and
$\sqrt\delta+\sqrt{.02}<1/2$ give \eqref{if:cover}.

\subsubsection{Counting the new columns}

On the summand under consideration put
\[
 p_i(e)=\dim(R_i^e\cap H_i^e),\quad
 m_i(e)=\dim H_i^e-\dim\mathcal B_i^e-p_i(e),\quad
 y_i(e)=\rank (I-R_i^e)C_i^e .
\]
Here and below dimensions and intersections refer to the indicated
subspaces. Write $M,Y$ for the sums of $m_i(e),y_i(e)$ with
weights $\omega_{i,e}$. The $p_i(e)$ rows are orthogonal to every
incoming column, since no earlier index can use a coordinate
born at $i$. The maps $C_i^e$ and $F_i^e$ fix these rows. For $F_i^e$
this follows from $A_e=d_e I$ there.

Use a decreasing spectral cut $\zeta_0$ equal to one through
$2\tau_0$ and zero from $3\tau_0$ on. Put
\begin{align}
 X_{i,e}&=\zeta_0\big((U_i^{\le e})^*U_i^{\le e}\big),&
 x_i(e)&=\tr X_{i,e},\notag\\
 X_i&=\sum_e c_e X_{i,e},&
 Z&=\sum_i q_i\tr X_i,\label{if:X}
\end{align}
extending the tests by zero on unused inputs. Use
$c_{e_+}=\beta^{-e_+}$ and $c_e=\beta^{-e}-\beta^{-e-1}$ otherwise.
Thus $\sum_{e\ge t}c_e=\beta^{-t}$ and
$X_i\preceq\bigoplus_e\beta^{-e}I$. In particular
\begin{equation}\label{if:small}
               \sum_i q_i\tr X_i U_i^*U_i\le3\tau_0 Z .
\end{equation}

Write $a_i(e)=x_i(e)+\sum_{t\le e}m_i(t)$.
Two dimension estimates explain this particular choice of tests.
\begin{enumerate}
\item If $z_i(e)$ counts eigenvalues of $(W_i^e)^*W_i^e$ below
$\tau_0$, then
\[
             0\le m_i(e)+z_i(e)\le a_i(e).
\]
The first inequality counts the left singular directions after
removing the $p_i(e)$ rows. For the second, take these $z_i(e)$
right singular directions together with all levels $t<e$
of the input. Requiring the output on levels $t<e$ to vanish
leaves dimension at least $z_i(e)-\sum_{t<e}m_i(t)$, since the
$p_i(t)$ rows vanish automatically. On this kernel the squared
norm of $U_i^{\le e}$ is at most $\tau_0$. The minimum principle
gives the claim.
\item We have
\[
 \rank (W_i^e)^*(F_i^e)^2 W_i^e
       \le a_i(e)+\sum_{t\le e}\rank J_{i,0}^t .
\]
For this calculation remove all the $p_i(t)$ rows. They reduce
the recursion for $A_e,F_i^e$ and their removal changes no
incoming column. The rank of the remaining $F_i^e$ is at most
the positive index of $\Pi_{H_i^e}-.81 A_e$, by congruence.
This operator is bounded above by
$I-.81\tau_0^{-1}\widetilde U_i^{\le e}
(\widetilde U_i^{\le e})^*$. The number of left singular
directions below squared threshold $2\tau_0$ for the unfiltered
matrix is at most $a_i(e)$, by subtracting the input dimension
from the remaining row dimension and adding $x_i(e)$. The
filter changes the output Gram by a matrix of rank at most
$\sum_{t\le e}\rank J_{i,0}^t$.
\end{enumerate}

In \eqref{if:col} the rank of $C_i^e$ at $G=0$ is
$\dim H_i^e-\dim\mathcal B_i^e+z_i(e)$. Adding $G$ increases
this rank by at most $\rank G$, by the difference of inverses.
In the first sum of \eqref{if:G} each term has rank at most
$y_i(t)$. Indeed $C_i^t U_{i,te}=C_i^t U_i^e=
C_i^t(I-R_i^t)U_i^e$, since the incoming columns have no component
on $R_i^t$ before projection to $H_i^t$. Hence
\[
 y_i(e)\le 2a_i(e)+\sum_{t<e} y_i(t)
            +\sum_{t\le e}\rank J_{i,0}^t+\rank J_i^e .
\]
Let $J_*,J_{0,*}$ be the weighted sums of the two test ranks.
Since $\sum_{i,e}q_i c_e a_i(e)=M+Z$ and $a_i(e)\ge0$,
\begin{equation}\label{if:rank}
 Y\le \frac{\beta}{\beta-1}\big(2(M+Z)+J_{0,*}\big)
                 +\frac{Y}{\beta-1}+J_* .
\end{equation}
This calculation allows individual $m_i(e)$ to be negative.

\subsubsection{The tests on the earlier lists}

There are two kinds of tests. One excludes the coefficients where
a link correction changes the column. The other enforces the first
cap \eqref{wi:dc} of the Gram pairing theorem. Both enter
$J_i^e$ in \eqref{if:G}.

\paragraph{Link corrections.}
Use the corrections of Proposition~\ref{ang:columns} separately
for each $C_i^e$. In that proposition include in $F$ all private
blocks $R_i^t$ at the same index, regardless of the step $t$.
This choice works also when the steps are grouped into levels.
On a moving coefficient space extend the column by zero in its
fixed ambient space. The corrections preserve the space and its
orthogonal complement by compatibility with reducing sums. Write
\[
 \mathcal R_{i,e}(z)=I+\sum_{\varnothing\ne c\subseteq z}
       \Delta_{i,e,c},\qquad
 \sum_{c\ne\varnothing}q_R^{|c|}\rank\Delta_{i,e,c}
       \le n^{-.03}y_i(e).
\]
Here $q_R=n^{-1+4\rho}$, $\rho=10^{-5}$. The inequality follows
from \eqref{ang:rank} and contractivity. The hypotheses on the
columns follow from the second cap \eqref{wi:pc}, as we check below.
To evaluate the corrections continuously off that locus, divide all
columns by the maximum of one and the norms of all the tests in the
spread and concatenation hypotheses, after normalization by their
allowed bounds. These tests are homogeneous of degree one. This
scalar is invariant under all changes of basis and equals one at
a solution.

At $j$ take $J_{j,0}^e$ to be the compression to $\mathcal B_j^e$
of the block diagonal matrix on earlier indices whose $i$ block is
$\Delta_{i,e,c}^*\Delta_{i,e,c}$ if
$i=(S,w)$ and $j=(S,w+c)$, and zero otherwise. Thus
\begin{equation}\label{if:J0}
 J_{0,*}\le n^{-.03}Y ,
\end{equation}
since $q_j/q_i\le q_R^{|c|}$. This holds on every reducing
summand, by the corresponding assertion in Proposition~\ref{ang:columns}.

\paragraph{The coefficient cap.}
Form $K_\ell$ from the $X_j$ as in the Gram pairing theorem.
For an index $i$ write
\[
 D_i^0=\bigoplus_e\beta^{-e}I,\quad
 M_i=K_{i,\mathbf 0}/q_i,\qquad D_i=D_i^0+\operatorname{diag}_e M_i,
 \qquad L_i=D_i+M_i .
\]
The diagonal keeps the principal blocks on the separate levels.
Use $\mathcal D_\ell=\bigoplus_{i\le\ell}L_i$ on the passing list.
The estimates of the Gram pairing theorem apply to these weights
by homogeneity. Indeed one may multiply all $X_i$ and $D_i$ by
the same constant $\beta^{e_+}$ to ensure $D_i\succeq I$.

Fix $\ell$ and a nonzero displacement $\mathbf d$, of size
$d=|\mathbf d|$. In the corresponding part of the earlier list put
\[
 B=\frac{K_{\ell,\mathbf d}^{>}}{q_\ell \bar a^d},\qquad
 D=\bigoplus_i D_i,\qquad L=\mathcal D_{\ell,\mathbf d},\qquad
 A=D^{-1/2} B D^{-1/2},
\]
where the superscript $>$ omits $j=\ell$, and $\bar a$
is a large fixed power of $P$. Use the level blocks of this list. For $e\ge t$ take
the left singular cut $T_{et}$ of $A_{et}$ from zero at
$2^{t-e}/32$ to one at $2^{t-e}/16$. Define
\[
 T_e=D_{ee}^{-1/2}\Big(\sum_{t\le e}T_{et}\Big)D_{ee}^{-1/2},
                   \qquad T=\bigoplus_e T_e .
\]
The tests satisfy
\begin{align}
 \tr BT=0 &\ \Longrightarrow\ B\preceq L/4, \label{if:Tsmall}\\
 \sum_e\beta^{-e}\rank T_e
       &\le 10^5\|L^{-1/4} B L^{-1/4}\|_{\mathrm{HS}}^2 .
                                                    \label{if:Tcost}
\end{align}

For the first, $\tr BT=0$ gives $T_{et}A_{et}=0$ and hence
$\|A_{et}\|\le2^{t-e}/16$. The sum of the block norms in any
row or column is less than $1/4$. For the second let
$D^0=\bigoplus_e\beta^{-e} I$ on this list. The $(e,t)$ block of
\[
 (D^0)^{1/4} D^{-1/2} L^{1/2} D^{-1/2} (D^0)^{1/4}
\]
has norm at most $\sqrt2\,\beta^{-|e-t|/4}$. Indeed
$(L^{1/2})_{et}(L^{1/2})_{et}^*\preceq L_{ee}\preceq2D_{ee}$
and likewise with $t,e$ interchanged. Summing the geometric rows
gives operator norm at most $3$. Consequently
\[
 \sum_{e,t}\beta^{-(e+t)/2}\|A_{et}\|_{\mathrm{HS}}^2
 \le 9\|L^{-1/4} B L^{-1/4}\|_{\mathrm{HS}}^2 .
\]
Use $\rank T_{et}\le 32^2 4^{e-t}\|A_{et}\|_{\mathrm{HS}}^2$
and $4^{e-t}\le\beta^{(e-t)/2}$ to obtain \eqref{if:Tcost}.

Define $J_\ell^e$ by adding to $J_{\ell,0}^e$ the compressions
to $\mathcal B_\ell^e$ of the $T_e$ just constructed for all
$\mathbf d\ne0$. For $N_0$ large enough and then $\delta$ small
enough the cap \eqref{wi:dc} holds. Indeed apply
\eqref{if:positive} to the columns of $X_j^{1/2}$. For each
$\ell<j$ their restrictions lie in $\bigoplus_e\mathcal B_\ell^e$,
so compressing $T$ to these spaces leaves their quadratic forms
unchanged. Also $T$ preserves the assignment at $\ell$, so the
pinching in $K_\ell$ does not change the trace against $T$.
After summing with weights $q_j$ this gives
\[
                 \tr K_{\ell,\mathbf d}^{>} T=O(1/N_0).
\]
The implied constant is finite at fixed dimensions, since the
columns are contractions and $X_j$ is bounded by the level weights.
Along any sequence $N_0\to\infty$ take a convergent subsequence
of the bounded matrices. By continuity, \eqref{if:Tsmall} gives
the cap for the strict sum with a factor $1/4$ at the limit.
The omitted term is at most $q_\ell D^0$, so there is strict
room for the asserted cap. The case $\mathbf d=\mathbf 0$
holds by the definition of $L_\ell$.

Apply \eqref{wi:dual} to \eqref{if:Tcost}, enlarging the strict
sum to the full sum by monotonicity of the squared Hilbert--Schmidt norm on positive matrices.
The total rank charge added for this displacement is at most
$10^5(C/\bar a)^d Z$, where $C$ is the power of $P$ in
\eqref{wi:dual}. Choosing $\bar a$ sufficiently large and summing over
$d+1$ displacements of size $d$ gives
\begin{equation}\label{if:J}
                  J_*\le J_{0,*}+10^{-4} Z .
\end{equation}

\paragraph{The resulting estimate.}
Suppose the row cap \eqref{wi:pc} holds. In the cost $Y$ of
Theorem~\ref{wi:pairtheorem}, omit from $C_i$ all private rows
at index $i$ with exactly its tag and exterior birth. The
$D_i^0$ part then costs at most our $Y$. The extra diagonal
part costs at most $\sum_i\tr K_{i,\mathbf0}=Z$ by contractivity.
By \eqref{wi:coupled}, \eqref{if:positive} and \eqref{if:small},
\[
       \tfrac12 Z\le 3\tau_0 Z+10^{-5}(Y+2Z).
\]
Thus $Z\le10^{-4}Y$. Inserting this and \eqref{if:J0},
\eqref{if:J} into \eqref{if:rank} proves
\begin{equation}\label{if:estimate}
                        Y+Z\le3M .
\end{equation}
Only the row cap remains to be enforced.

\subsection{Imposing the row bounds}\label{if:pressure}

Write $\mathcal A_i^e=(C_i^e)^2$. For $i=(S,w)$ and
$\mathbf d\ne0$ set
\[
 \Lambda_{i,\mathbf d}^r=
    \sum_{\substack{j>i\\d(i,j)=\mathbf d}}
        \frac{q_j}{q_i}\pin_S(V_{ij}^*\mathcal A_j^r V_{ij}).
\]
Here $\pin_S$ is the sum of both-sided compressions to the
assignments of $S$. For $j>i$ the earlier rows have zero
projection on the private axes at $j$ carrying exactly its tag
and exterior birth. Indeed they either lack that exterior birth
or must carry strictly more labels. Thus the matrices in this
formula are unchanged by deleting these axes from the columns.

At every retained $(i,e)$ use on $Q_i^e=H_i^{e+1}$ the pressure
\begin{equation}\label{if:pressure1}
 T_{i,e}^{\,0}=
 Q_i^e\sum_{\mathbf d\ne0}a_0^{-|\mathbf d|}
        \sum_{r\le e+1} 2^{e+1-r}\Lambda_{i,\mathbf d}^r Q_i^e
       +\kappa_0 \Theta_i^e\Xi_i^e (\Theta_i^e)^* .
\end{equation}
Use the isometry \eqref{eq:birth-unitary} and the private test
\eqref{eq:aptest} in the last term.
Let $c$ be the detector constant, $\kappa_0=c^{-2}$, and choose
$a_0$ a sufficiently large power of $P$ times $c^4$.

Suppose the matrix equations enforce $T_{i,e}^{\,0}\preceq2I$
and the row bound \eqref{op:row}. Then the cap \eqref{wi:pc}
holds with $a=10^6 a_0$. Indeed the square root of
$\Lambda_{i,\mathbf d}^r$ on $H_i^t$ has norm zero for $r>t$
by \eqref{if:flag}, and otherwise at most
\[
                \sqrt{2a_0^{|\mathbf d|}}\,2^{(r-t)/2}.
\]
For a retained $(i,t-1)$ this follows from \eqref{if:pressure1}.
The only other nonzero input is the first retained step,
where \eqref{eq:apomcap} gives the bound. Stack the square roots
over $r$ and sum their block norms by rows and columns.
Each geometric sum costs at most $(1-2^{-1/2})^{-1}$.
Squaring gives the stated cap. No rank estimate was used in
obtaining it.

\paragraph{Checking the angular hypotheses.}
The cap at $(S+\dom x,w)$, retaining the summand from $(S,w)$,
gives
$\|D_x C_{S,w}\|^2\le a^{|x|}q_{S+\dom x,w}/q_{S,w}$
for a nonempty prescription $x$ off $S$. The price ratio is at
most $(n^{-1+\sigma} L^s)^{|x|}$, and $aL^s\le n^\zeta$ by
the choice in Section~\ref{sec:budget}. This proves spread at
rate $p_0=n^{-1+\sigma+\zeta}$. For a fresh
exterior domain of size $l>0$, keep instead all the summands
from $(S,w+u)$ on that domain. Restoring the factors in the
full link to positions off $S$ gives
\[
 \left\|\sum_u D_x\pi_w J_u C_{S,w+u} C_{S,w+u}^*
                         J_u\pi_w D_x\right\|
 \le P^{l|x|}a^{l+|x|}\frac{q_{S+\dom x,w}}{q_{S,w+u}} .
\]
The price on the right is independent of the values of $u$.
The projection $\pi_w$ restricts to rows available at $w$.
One can use any subcollection of the elementary levels. With $\lambda=\sigma^{17}$ here, the ratio
bound from the prices, $P^l\le n^\lambda$ and
$a=n^{o(1)}$ make the last expression at most
\[
      (p_0 n^{2\lambda})^{|x|} n^{(1-.0005\rho)l} .
\]
Here the price exponent on exterior positions is
$\alpha=2\cdot10^{-8}>.0005\rho$. Since $x$ was arbitrary, this proves \eqref{ang:cap}.

\paragraph{Trace cost.}
Apply \eqref{wi:wt} in the reversed order used in
\eqref{wi:phys}, with columns $C_j^r$ at fixed $r$ and identity
input weight. It gives
\[
 \sum_i q_i\tr(\Lambda_{i,\mathbf d}^r)^2
       \le (Ca)^{|\mathbf d|}\sum_j q_j y_j(r)
\]
for a fixed power $C$ of $P$. The hatted columns suffice by
the strict displacement. For the first term of
\eqref{if:pressure1} take the triangle inequality for the
Hilbert--Schmidt norm summed in squares with weights
$\omega_{i,e}$. The result is at most
\[
 \frac{\sqrt{\beta}}{1-2/\sqrt{\beta}}
       \sum_{d\ge1}(d+1)(\sqrt{Ca}/a_0)^d\,\sqrt{Y}.
\]
In fact at fixed $e+1-r=t\ge0$ taking the square root of the
price ratio costs $\beta^{(1-t)/2}$. The second term of
\eqref{if:pressure1} has squared cost at most $2\kappa_0 Y$
by \eqref{op:trace}. Consequently
\begin{equation}\label{if:pressurecost}
   \sum_{i,e}\omega_{i,e}\tr (T_{i,e}^{\,0})^2
                   \le (10^{-5}/c)Y
\end{equation}
for the stated choice of constants.

\subsubsection{Requesting inclusions}

To request a column matrix $B'$ in $P_i^e$, add
\[
                   M_{\rm inc} Q_i^r B'(B')^* Q_i^r
\]
to the pressure at each $r\ge e$, through $e_+$. Use assignment
slices throughout. The multiplier $M_{\rm inc}$ will tend to infinity.
The column must already lie in $P_i^{e_++1}$, and the destination
must be retained. The cost is bounded by $2\omega_{i,e}$ times
the sum of the ranks on the slices, by summing the geometric
prices. We make three requests.

\begin{enumerate}
\item For the given physical columns $B_{\rm in}$ of rank $d_*$ request
$\lambda\operatorname{diag}(t_x)B_{\rm in}$ at the empty index and level
zero. Here $\lambda\in[0,1]$ is the continuation parameter and
$t_x$ are the physical row variables. The cost is at most $2d_*$,
and is zero on any reducing summand where the source vanishes.
\item For each $i=(S,w)$, level $e$ and one new position $a$ in
the block, request $D_{a=v}C_i^e$ at $(S+a,w)$ and level $e+J$
for every $v$, provided $e+J\le e_+$. Every surviving row carries
the new tag and has an admissible exterior birth. The restriction
kills $R_i^e$. Its rank summed over the old assignments for
a fixed $v$ is at most $y_i(e)$. The total cost is at most
\[
         2kn\, n^{-\gamma}
             \max_{S,w,a}\frac{q_{S+a,w}}{q_{S,w}}\ Y=o(Y)
\]
in the sense of a coefficient tending to zero, since
$\gamma>\sigma+\zeta$.
\item For each nonempty correction at $i=(S,w)$ let
$j=(S,w+c)$. Request
\[
              V_{ij} C_i^e\Delta_{i,e,c}
           \quad\text{in }P_j^{\,e-2J|c|}.
\]
Use only exterior arguments in the allowed range. By transport
the column is already in $P_j^e$, so tests at levels $r\ge e$
can be omitted. The omission rule preserves retention at the
target, and the target price divided by the source price is
at most $q_R^{|c|}$, since $\alpha+\zeta+2\gamma<4\rho$.
The cost is at most $2n^{-.03}Y$.
\end{enumerate}

Denote by $T_{i,e}$ the sum of \eqref{if:pressure1} and these
requests. Equations \eqref{eq:birth-contact} will use this
pressure plus the detector term. Since the combined request
is positive and bounded by the identity at a solution, its
squared Hilbert--Schmidt norm is at most its rank. Hence on
every common reducing summand, for sufficiently large $n$,
\begin{equation}\label{if:requestcost}
 \sum_{i,e}\omega_{i,e}\tr T_{i,e}^2
          \le (10^{-4}/c)Y+4d_* .
\end{equation}
The same bound holds with $d_*=0$ when the source is absent.

\subsubsection{The dimension count for the detector}\label{if:score}

It remains to relate $M$ in \eqref{if:estimate} to the ranks
paid for at the births. In the full space the differences
$\dim H_i^e-\dim\mathcal B_i^e$ equal the dimensions of the
new private blocks. We also need the estimate on a reducing
summand. A limiting list can have a different share of its
dimension in that summand, so we keep track of the discrepancy. For a common reducing summand $V$ write
$\tr_V$ and $\dim_V$ for trace and dimension there. Let
$B_i^e$ be the space added by the birth itself, orthogonal to the
preceding span at that birth. Put
\[
 Z_i^e=R_i^e-B_i^e,\qquad
 u_i(e)=\rank_V Q_i^e R_i^e,\qquad
 u(V)=\sum_{i,e}\omega_{i,e}u_i(e).
\]
Set the birth quantities to zero at omitted pairs. Globally
$\tr Z_i^e=0$. On $V$ we have
\[
          \rank_V(I-R_i^e)B_i^e=u_i(e)-\tr_V Z_i^e
\]
by subtracting $\dim_V(R_i^e\cap B_i^e)$ from both dimensions.
There are $\dim_V R_i^e-u_i(e)$ private directions in $P_i^e$.
To be in $H_i^e$ they must also be orthogonal to $P_i^{e-1}$.
In the latter space only the birth at $(i,e-1)$ can use
a coordinate of $R_i^e$. Thus
\[
 p_i(e)\ \ge\ \dim_V R_i^e-u_i(e)-u_i(e-1)+\tr_V Z_i^{e-1}.
\]

Define a symmetric score $G$ on the common row space by the formula
\begin{equation}\label{if:scoreformula}
 2g(V)=2\tr_V G=
 \sum_{i,e}\omega_{i,e}
 \big(\dim_V H_i^e-\dim_V\mathcal B_i^e-\dim_V R_i^e
                              -\tr_V Z_i^{e-1}\big).
\end{equation}
Use the projections for the dimension terms. For a list projection
use the sum of its diagonal blocks on the common rows. This gives
a continuous equivariant matrix and the displayed trace. The
traces on reducing summands lie in a fixed finite set, since the
terms are integer multiples of the fixed weights.
By \eqref{if:dim} and the birth counts, $g(I)=0$. The preceding
inequality gives $M\le2g(V)+(1+\beta^{-1})u(V)$. In particular,
with $\mathcal S=Y+Z$,
\begin{equation}\label{if:account}
                   \mathcal S(V)\le 6(g(V)+u(V)).
\end{equation}

For completeness, impose the row equation with
\[
           h_x=\sum_{i,e}\omega_{i,e}(\mathcal A_i^e)_{xx}
\]
as the quantity tested against the physical ceiling. We have
$\sum_{x\in V} h_x\le Y(V)$ on the physical rows. In every limit
with vanishing slack regularization, the slack annihilates
$\operatorname{im} Q_i^e R_i^e$. Taking the trace of
\eqref{eq:birth-contact} on this image, with the added pressure
$2Q_i^e R_i^e E_a R_i^e Q_i^e$ in group $a$, gives
\[
 u_i(e)\le \tr_V T_{i,e}^2+
              4\tr_V E_a R_i^e Q_i^e R_i^e.
\]
Indeed bound the trace of $T_{i,e}$ on this image by half its
squared Hilbert--Schmidt norm plus half the dimension.
With $Z'_a=\sum_{(i,e)\in a}\omega_{i,e}R_i^e Q_i^e R_i^e$,
\eqref{if:requestcost} gives
\begin{equation}\label{if:activation}
 u(V)\le (10^{-4}/c)\mathcal S(V)+4d_*+
                                      4\sum_a\tr_V E_a Z'_a .
\end{equation}
All rank estimates used here apply directly to the limiting
matrices at fixed $N_0,\delta,M_{\rm inc}$. In particular no positive
lower bound on a singular value of the source is needed.

\subsubsection{The auxiliary equations and the initial point}

Here are precise conventions for imposing \eqref{if:incoming}
and \eqref{if:G} in the continuation. Use one free rectangular
matrix for $W_i^e$ and one free symmetric matrix for $G_i^e$,
on each assignment in the fixed ambient spaces of the corresponding
rows and lists. The residuals are the free matrices minus the
displayed right sides extended by zero. In evaluating the right
sides use the current compressed free matrices in \eqref{if:col}.
This first gives all the $C$, then $U,X$, the link corrections,
the filters and $F$, and the coefficient tests. Thus the equations
do not require an implicit choice of a solution to define their
residuals. For the inverse in \eqref{if:col} take the spectral
maximum of the matrix being inverted with $(\tau_0/2) I$ before
inversion. At a zero $G_i^e\succeq0$, so this makes no change.
The column normalization for the angular tests includes the empty
prescription. It ensures contractivity there even off the zeros.

All formulas are continuous on the recorded spaces and equivariant
under the changes of coordinates at the births. At a zero the
$C_i^e$ are contractions. This gives bounds at fixed $n,N_0$ for
all the right sides, independent of $\delta$, by the displayed
formulas and compactness of the normalized data. Use strictly
larger bounds on the free matrices. For the symmetry tests include
all graph, row and list projections, all masks, transports,
the maps $\Theta_i^e,\Psi_i^e$ of the births, the frame maps $W_i^e$,
$G_i^e,C_i^e$, the tests and corrections, and the Gram on the
rows of the signed source $\lambda\diag(t_x)B_{\rm in}$.
Maps between lists contribute their individual blocks on the
common row space. We use only equivariant records here. In particular
the individual ordered frame lines and the bare identifications
$\iota_i$ are omitted. Every symmetry fixing a zero intertwines
all the listed maps.

Suppose the source is zero and the limiting estimates give
$\mathcal S=u=0$. Every birth is then pure. Each $C_i^e$ is
supported on $R_i^e$ by $Y=0$, hence is its projection since
the incoming columns miss these rows. All nonempty corrections
vanish. Inductively the earlier list at $j$ consists just of
the preceding $R_i^e$ on the passing slices. Indeed $W_i^e$
identifies the earlier own coordinates isometrically with their
copies in $H_i^e$. All off-diagonal level blocks of $U_i$ vanish,
and every $X_i$ and both coefficient tests vanish. On the preceding
coordinates $F_i^e$ is zero by the cut in the coverage argument,
so $G_i^e=0$. Thus \eqref{if:rel} deletes precisely the earlier
coordinates from each $v_i$, and \eqref{if:dim} forces the claimed
list. Equivalently the list at $j$ is forced first by the previous
pivots and then the formulas at $j$ give this same isometry and
zero test. The score $G$ in \eqref{if:scoreformula} is zero as
an operator, by exact cancellation of the earlier coordinates.
The row and ordinary matrix pressures also vanish.

The same pivots are injective on a neighborhood. The cuts
defining $X_i$ are strictly inactive and the nonempty corrections
are identically zero there. Indeed after normalization their rank
bounds tend to zero at fixed dimensions, while any nonzero rank
costs a fixed positive amount. In the calculation of $F_i^e$
the squared singular values at the pure point are
$d_e^{-1}$ on the new coordinates and
$(d_e+\tau_0^{-1})^{-1}$ on the earlier ones. In particular
they are strictly separated from both thresholds in that cut.
The auxiliary equations at the initial parameter can be solved
in increasing order of index, taking $W$ before $G$ at a given
index and $G_i^e$ in increasing order of $e$. In fact $F_i^e$
uses only incoming columns once the first test vanishes. This
gives the required triangular local equations.

\subsection{Excluding fixed points}\label{sec:detectors}

A sign quotient can create an endpoint at a fixed point, as
when a real coordinate is identified with its negative. We must
exclude such points among the solutions. At a fixed solution
the rows moved by the symmetry give a reducing summand on
which the source vanishes. If the rank score vanished on this
summand, the cost estimates would already give the contradiction.
But it is only the total score that we know to be zero.

We therefore use a sequence of matrices $E_j$, one for the physical
rows and one for each group of births. Each matrix detects a
summand with enough positive score to pay for an extra pressure
on that group. At a symmetry the tests have a second use. Once
the earlier groups have been excluded, the private rows in the
next group lie entirely in the complement. We can then exclude
these rows too.

\paragraph{A trace identity.}
Suppose that
$A$ ranges over a fixed finite list of matrices, closed under transpose.
For a symmetric matrix $D$ put
\[
  \mathcal L(D)=\sum_A [A^*,[A,D]].
\]
This is a positive operator on the space of symmetric matrices,
since $\langle D,\mathcal L(D)\rangle=\sum_A\|[A,D]\|_{\HS}^2$.
If $P$ projects onto the largest eigenvalues of $D$, then
\[
 \operatorname{tr}P\mathcal L(D)
 =\sum_{A,a,b}|A_{ab}|^2(P_{aa}-P_{bb})(D_{aa}-D_{bb})\ge0
\]
in an eigenbasis of $D$. The inequality reverses for a low spectral
projection.

\paragraph{Defining the tests.}
Use the common row space with its splitting into physical singletons
and private blocks. Include the maps $\Theta_i,\Psi_i$ from
\eqref{eq:birth-unitary}--\eqref{eq:birth-vacant} among the
reduction tests. All detector matrices are block diagonal for
this splitting. In matrix equations on them, compress both sides
to the block diagonal throughout. Include all the records for
reduction and their transposes in our initial list. Let
$\omega_i$ be the price of a birth, and group births as in
Section~\ref{sec:births}. With $G$ the rank score, write
\[
 Z^{\prime}_j=\sum_{i\text{ in group }j}\omega_i R_iQ_iR_i,\qquad
 G_0=G-\nu_0 B\operatorname{diag}(\mu),\qquad
 G_j=G-c Z^{\prime}_j\quad(1\le j\le H).
\]
Fix $\xi>0$ so small that every strictly positive possible trace
of $G_0$ on a reducing summand, or of $G_j$ on one with no
physical or earlier private rows, exceeds $3\xi$ times the
dimension of the common row space. These traces are drawn from finite lists.
For the latter assertion recall that the map from each new
private block into the earlier rows has squared modulus
$R_i P_i R_i$. Hence if the earlier rows are absent, $Q_i$
is the identity on that private block of the summand.

For $j=0,\ldots,H$ in this order set
\[
 B_0=\operatorname{diag}(t_x^2),\qquad
 B_j=(I-\tfrac43 E_{j-1})_+\quad(j>0).
\]
Here $B_0$ is zero on private rows. Include the $E_a$ already
determined in the list for $\mathcal L_j$. Solve the linear equation
\[
 Y_j+\delta_j^{-1}\big(\mathcal L_j(Y_j)+B_j Y_j+Y_j B_j\big)=G_j .
\]
Set $E_j=f(Y_j)$
where $f$ is zero up to $\xi$, one from $2\xi$ on, and linear
between. Take $\delta_j=\delta_{\rm det}^{\,3^{H-j}}$.
The displayed linear equation has a unique solution by positivity.
All these operations are continuous and equivariant.
Include the pressure $2Q_i R_i E_j R_i Q_i$ at births
in group $j$, and impose on each physical row the scalar equation
\begin{equation}\label{eq:birth-row}
  \max\{|t_x|-1,\ h_x-(1-2(E_0)_{xx})B\mu_x\}=0 .
\end{equation}
We use $\nu_0=10^{-5}$. In particular $|t_x|\le1$ and
$h_x\le B\mu_x$.

On passage to convergent subsequences as $\delta_{\rm det}\to0$,
taking the inner product with $Y_j$ gives
\[
 \|Y_j\|_{\HS}\le\|G_j\|_{\HS},\qquad
 \sum_A\|[A,Y_j]\|_{\HS}^2+2\|B_j^{1/2}Y_j\|_{\HS}^2=O(\delta_j).
\]
The same commutator bound holds for $E_j$ by scalar Lipschitz
continuity in an eigenbasis. Thus in the limit the detectors
commute, reduce all the records, vanish on physical rows with
$t_x\ne0$, and satisfy
\[
 \Omega_j:=\operatorname{supp}E_j
 \ \le\ \mathbf1_{[3/4,1]}(E_{j-1})\qquad(j>0).
\]
At every finite step, test the equation on the upper spectral
projection $P$ of $Y_j$ above $\xi$. The commutator and
$B_j$ terms have nonnegative trace there, so
$\operatorname{tr}P G_j\ge \xi\operatorname{rank}P$.
The same test with the cutoff in a gap just above $\xi$ of the
limiting spectrum yields
$\operatorname{tr}_{\Omega_j}G_j\ge\xi\dim\Omega_j$.
In particular all detectors are zero in a neighborhood where
$\|G\|<\xi$, uniformly in the regularization parameters.
These are the only global estimates needed for the charge argument.

\paragraph{Excluding a fixed point.}
Suppose a sequence of zeros has exact nontrivial symmetries,
and let $J$ at each finite step project onto the orthogonal
complement of their common fixed space. It commutes with all
records and detectors, and its physical rows have $t_x=0$.
Pass to a subsequence on which it converges, retaining the
notation $J$ for its limit. Put
\[
 V_0=J,\qquad V_j=J\mathbf1_{\{1\}}(E_{j-1})\quad(1\le j\le H+1).
\]
The row ceiling excludes any physical row from
$J\mathbf1_{[3/4,1]}(E_0)$. Inductively,
$J\mathbf1_{[3/4,1]}(E_j)$ has no physical or earlier private
rows, by the nesting above. On its group $j$ rows $Q_i$ is the
identity, so the added pressure, of size at least $3/2$, excludes
these rows as well. Thus $V_j$ has no physical or earlier rows
for $j>0$, and $V_{H+1}=0$.

We descend from $j=H$ to $j=0$. Suppose $V_{j+1}=0$. The
linear equation restricts, with an error tending to zero,
to $V_j$. Indeed, at the finite steps take $W=J$ if $j=0$,
and otherwise take $W$ to be $J$ times the spectral projection
of $E_{j-1}$ above a fixed cut in $(3/4,1)$ so close to one
that $W\to V_j$. Then $W B_j=0$ exactly and
$\|[A,W]\|_{\HS}=O(\sqrt{\delta_{j-1}})=o(\delta_j)$ for the list
at $j>0$, by the fixed spectral gap. At $j=0$ the commutators
vanish. Compressing to $W$ thus gives
\[
 W G_j W= W Y_j W+
 \delta_j^{-1}\sum_A[(WAW)^*,[WAW,W Y_j W]]+o(1).
\]
As usual this equality is tested against block diagonal matrices
on $W$. It follows by inserting $W$ between successive factors,
since every discarded term has a factor $WA(I-W)$ or its
transpose or the corresponding factor for $A^*$.

Test first against $W$ itself. The commutators have trace zero,
and $Y_j$ on $V_j$ has spectrum below $2\xi$ since $V_{j+1}=0$.
Thus $\operatorname{tr}_{V_j}G_j\le0$ by discreteness.
Next test on the lower spectral projection of $W Y_j W$ inside
$W$ with a fixed cut just above $\xi$ in a gap of the limiting
spectrum. This gives
\[
 \operatorname{tr}_K G_j\le\xi\dim K,\qquad
 K=V_j\mathbf1_{\{0\}}(E_j).
\]
Every extra pressure vanishes on $K$ by nesting and absence
of earlier rows. For $j=0$ its physical rows attain the ordinary
ceiling since $t_x=0$. The source vanishes on $K\subseteq J$.
By \eqref{if:account} and \eqref{if:activation},
\[
 u(K)\le (10^{-4}/c)\mathcal S(K),\qquad
 g(K)\ge \mathcal S(K)/7.
\]
For $j>0$ we have $\operatorname{tr}_K Z^{\prime}_j\le u(K)$.
For $j=0$ the physical charge $B\mu(K)$ is at most $Y(K)$
by the row equality there. Consequently
$\operatorname{tr}_K G_j\ge \mathcal S(K)/8$.
If $\mathcal S(K)=0$, then $u(K)=0$ and no physical rows
remain. Applying \eqref{eq:birth-vacant} successively to each
group gives $K=0$. Hence $K\ne0$ would give a strictly positive
trace, contradicting the choice of $\xi$. Therefore $K=0$. On the remaining part
$V_j$ all eigenvalues of $Y_j$ exceed $\xi$, contradicting
$\operatorname{tr}_{V_j}G_j=\operatorname{tr}_{V_j}Y_j\le0$
unless $V_j=0$. This proves $J=0$ and excludes the symmetries.

\subsection{Choice of parameters and total cost}\label{sec:budget}

Use one partition into $h=\sigma^{-200}$ blocks, with
$k\le 2 C_0 N/h$ and $s=\lfloor\sigma^{20}N\rfloor$.
Take $D=\sigma^{3500}N$ in the first application and
$D=\sigma^{350}N$ in the second. Fix
\[
 c=\sigma^{-7000},\qquad \kappa_0=c^{-2},\qquad
 B=n^{D/12},\qquad d_*\le n^{D/1000}.
\]
Here $c$ is the coefficient of the detector penalty and $B$
is the physical row allowance. Write $C=P^{A_0}$ for the
constant in weighted incidence. Choose an absolute $A$ much
larger than $A_0+10^4$. We may use
\[
 \bar a=P^A,\qquad a_0=P^A c^4,\qquad
 a=10^6 a_0,\qquad L=(P^A C^2 a \bar a)^8.
\]
The factor $10^6$ is inessential. In particular
$\log_P L=O(1+\log(1/\sigma))\le\sigma^{-1/2}$ and
\[
 (k+s)(\log_n L+1/N)\le\zeta/2,\quad
 \varepsilon(k+s)\le D/20,\quad
 k+\log_2\sum_{j\le s}\binom Kj\le \sigma^{18}N .
\]
The last estimate follows from the binomial bound.
Both price slopes $n^{-1+\sigma}L^s,n^{-1+\alpha}L^k$
are at most $n^{-1+5\cdot10^{-8}}$, and
$(C^2a \bar a)^{k+s}\le n^{.01}$.
Thus weighted incidence and the coupled pairing apply.
All parameter choices are uniform in $P$.

The displacement penalties in the primal pressure use
$a_0^{-d}$ at distance $d\ge1$. At the first retained step
\eqref{eq:apomcap} gives at most $20/(\kappa_0 a_0)$
after this penalty. On the other steps the pressure cap gives
the corresponding estimate directly on $Q_i^{e-1}=H_i^e$.
With the factors $2^{e-r}$ of \eqref{eq:apomcap}, summing
the geometric row and column bounds gives the primal cap at base
$a$. For clarity the three geometric sums governing the dual
trigger ranks, the empty graphs and the pressure square bound
are, up to absolute factors,
\begin{align*}
 &\sum_{d\ge1}(1+d)(C/\bar a)^d,\\
 &\sum_{t,r\ge1}(1+t)(1+r)(P/L)^{tr/2}
                     (C^2a \bar a)^{(t+r)/2},\\
 &\left(\frac{\sqrt\beta}{1-2/\sqrt\beta}
          \sum_{d\ge1}(1+d)(\sqrt{Ca}/a_0)^d\right)^2 .
\end{align*}
The first two can be made smaller than any required absolute
constant by increasing $A$, using $2tr\ge t+r$ in the second.
The last is $O(c^{-4})$ since
$\sqrt{Ca}/a_0=10^3 P^{(A_0-A)/2}c^{-2}$.
The private test adds $O(c^{-2})$ by \eqref{op:trace}.
In particular the coefficient of $Y$ in the activation estimate
can be made at most $10^{-4}/c$.

\paragraph{Detector depth and total cost.}
Order the births in groups indexed by
\[
                         1+E-e+k-|T|+|w| .
\]
The preceding graph at $e+1$ and the strict predecessors at
the same step lie in strictly earlier groups. This includes all
the data used to form a birth. The frame equations impose no
additional order on these inputs. The number of groups satisfies
\[
 H\le (h+1)JR+k+s+1=O_{C_0}(hN\log_2 n).
\]
In particular this does not multiply the number of steps by
the length of an index chain.

We now combine the estimates. Recall
$\mathcal S(V)=Y(V)+Z(V)$ and
$u(V)=\sum_{i,e}\omega_{i,e}\rank_V Q_i^e R_i^e$.
Write $g$ for the score, $E_j$ for the detectors,
$\Omega_j$ for their nested supports and
$Z'_j=\sum_{(i,e)\in j}\omega_{i,e} R_i^e Q_i^e R_i^e$.
Set $z_j=\tr_{\Omega_j}Z'_j$. By \eqref{if:account}, \eqref{if:activation} and the upper
spectral test for the detectors, we have
\begin{align*}
 g(I)&=0,\qquad g(\Omega_j)\ge c z_j \quad(j\ge1),\\
 \mathcal S(V)&\le6\big(g(V)+u(V)\big),\\
 u(V)&\le (10^{-4}/c)\mathcal S(V)+4d_*
                  +4\sum_{j=1}^H\tr_V E_j Z'_j .
\end{align*}
Take $V=I-\Omega_j$. All detector terms at $j$ or later vanish.
As $g(V)=-g(\Omega_j)$, substitution gives
\[
 c z_j \le g(\Omega_j)
       \le 4\left(d_*+\sum_{a<j}z_a\right)
                   -(1/6-10^{-4}/c)\mathcal S(V) .
\]
Thus $d_*+\sum_{a\le j}z_a\le (1+4/c)^j d_*$.
At $V=I$ we obtain
\[
 \mathcal S(I)+u(I)+\sum_{j=1}^H z_j
        \le 100(1+4/c)^H d_* .
\]
The binary logarithm of the multiplier is
$O_{C_0}(1+\sigma^{6800} N\log_2 n)$, at most
$(D/10^4)\log_2 n$ in either application. Thus every cost
above is at most $n^{.0011D}$, leaving room for fixed
multipliers in the product-level rank bound $n^{D/50}$.
At zero source these bounds are zero. Finally
$g(\Omega_0)\ge 10^{-5}B\mu(\Omega_0)$, so the same argument on
$I-\Omega_0$ gives $10^{-5}B\mu(\Omega_0)\le4d_*$.
A physical row outside $\Omega_0$ with $|t_x|<1$ contributes
$B\mu(x)$ to $\sum_x h_x$ by \eqref{eq:birth-row}. This sum
is at most $Y(I)$. Thus the total $\mu$-mass of the rows with
$|t_x|<1$ is at most $n^{-D/14}$ for large $n$.

\subsection{Continuation from the pure system}\label{sec:birth-continuation}

Keep $n$ fixed throughout the construction. First choose $N_0$
large and then $\delta$ small enough for \eqref{if:positive}
and \eqref{wi:dc}. Fix also the multiplier $M_{\rm inc}$ in the
inclusion requests. These choices can be made uniformly in
$\lambda\in[0,1]$. We first send the slack $\varepsilon_{\rm sl}$
and the parameter $\delta_{\rm det}$ in the symmetry tests to
zero. Only after taking this limit will we send $N_0$ and
$M_{\rm inc}$ to infinity, choosing $\delta$ anew for each $N_0$. Use bounded
coordinates $c_a,d_a$ only for taking limits, keeping also
$r_a=\varepsilon_{\rm sl} b_a$. All limiting equalities in the estimates
above apply by \eqref{eq:birth-contact}, since $S_iR_i\to0$.
They hold for every convergent sequence of zeros, even if the
source parameter $\lambda\in[0,1]$ varies. In particular for
sufficiently small parameters all zeros are free. Otherwise a
sequence of nontrivial symmetries would contradict the preceding
symmetry argument. The same compactness argument excludes zeros
on the auxiliary boundaries once they have been excluded in
the limiting estimates.

We verify the initial condition for continuation. At $\lambda=0$
the total rank estimate has zero right side. Hence $Q_iR_i=0$
at every birth in every limit, so the system is pure. There is
no physical contribution to the row tests, and all $|t_x|=1$.
As shown in the column construction, the earlier lists have
their full pivots, the auxiliary equations have their unique
pure solution, and the pressures are zero. The score vanishes
as an operator. In particular the symmetry tests stay identically
zero in a neighborhood, independently of their regularization.

Take the unique sign representatives with $t_x>0$ and $b_a>0$.
These are available at all sufficiently small parameters on the
initial slice, since $|t_x|\to1$ and $d_a\to0$. At a birth write
\[
                    B^0_i=\sum_a r_a u_a u_a^* .
\]
In the pure limit $\Theta_i=\iota_i$ and $Q_i=Z_i$. Equation
\eqref{eq:birth-contact} becomes
\[
                   B^0_i M_{Z_i} B^0_i=I_{Z_i}.
\]
Its unique positive semidefinite solution is
$B^0_i=M_{Z_i}^{-1/2}$, as seen by conjugating with
$M_{Z_i}^{1/2}$ and taking the positive square root. In
particular all $r_a$ lie in $[1/\sqrt2,1]$ at the limit, and
the simple spectrum determines every frame line up to permutation.
There is exactly one possible limiting orbit.

Here is the local calculation around this orbit. Use $r_a$ and
the frame lines as coordinates, so $b_a^{-1}=\varepsilon_{\rm sl}/r_a$.
The graph formulas extend smoothly through $\varepsilon_{\rm sl}=0$
by the triangular pivots. Fix local orthonormal coordinates on
the moving spaces by orthogonal projection from their limiting
positions followed by polar normalization. At $\varepsilon_{\rm sl}=0$
the graphs are pure throughout this chart. The row and auxiliary
equations at the initial parameter are independent of the frames
and the $r_a$ and determine their own variables by triangular
substitution. This holds on a neighborhood. The coefficient
pivots there have full rank, the dual spectral cuts are strictly
inactive and the nonempty link corrections vanish identically.
For the last assertion use the rank bound at fixed dimensions
after the stated normalization. Its right side tends to zero,
while each nonzero correction costs a fixed positive amount. Once solved, the remaining equations are the
displayed symmetric equations in $B_i^0$. The map from a frame
and distinct $r_a$ to $B_i^0$ is locally invertible. Its derivative
in that frame has diagonal entries $dr_a$ and off-diagonal
entries $(r_b-r_a)\Omega_{ab}$ for a skew matrix $\Omega$.
The derivative of the symmetric equation in a direction $Y$ is
\[
                       YM_{Z_i}^{1/2}+M_{Z_i}^{1/2}Y,
\]
which is invertible since each sum of two eigenvalues of
$M_{Z_i}^{1/2}$ is positive. This gives initial index one modulo
two. More explicitly, on a small closed neighborhood of the
orbit with no boundary zeros one may set $\varepsilon_{\rm sl}=0$ by
uniform convergence of these local equations. Freeze the
dependence on the triangular variables at their solution, in
reverse order, as explained after Lemma~\ref{lem:parity}. This gives a single
regular orbit, without requiring differentiability of the
auxiliary equations.

We now apply Lemma~\ref{lem:parity} of Appendix~\ref{app:parity} with $s=\lambda$.
Use the simultaneous closure of the graphs and the earlier
coefficient lists. The smooth charts are given by nonzero
$b_a$ and injective coefficient pivots. Record projections
onto all variable spaces. The rank identities and the rational
charts described above apply to these records. The free auxiliary
matrices have equations of their own dimensions, and
\eqref{eq:birth-contact} has the required dimension at every
birth. The residual spaces are given by the recorded projections,
with the indicated orthogonal actions. Thus there is a compact
connected set of solutions modulo the changes of coordinates
meeting both slices. Compact limits retain connectedness and
the two endpoints. For this last assertion embed the records
with bounded $c_a,d_a,r_a$ and take Hausdorff limits in their
compact quotient. One may repeat this operation for the further
regularizations used in the estimates. The equations and
inclusions required in the conclusion hold on these limits by
the estimates just proved.

\subsection{Passing to the corrections}\label{if:corrected}

After the continuation let $N_0,M_{\rm inc}\to\infty$, taking $\delta$
sufficiently small as above. At fixed $n$ keep the bounded
projections, columns, corrections and filters. We verify what
\eqref{if:cover} gives at any limit of these data.

At $j=(T,y)$ write $v=D_j^{\rm filt}v'$ with $\|v'\|\le1$.
Take $i=(S,w)<j$ and $\varnothing\ne c\subseteq y\setminus w$.
Put $a=(S,w+c)$. If $a=j$ we have
$\|\Delta_{i,e,c}v_i^e\|^2\le 1/N_0$ by the filter. If $a<j$,
the $i$ component of $w_a^e$ in \eqref{if:rel} equals $v_i^e$
because the two internal tags coincide. Hence
\[
 \|\Delta_{i,e,c}v_i^e\|^2\le
 \langle w_a^e,J_a^e w_a^e\rangle=O(1/N_0)
\]
by \eqref{if:positive}. The constants are uniform on the unit
ball at fixed dimensions. Thus in the limit every incoming
coefficient used by the filter is fixed by its correction
$\mathcal R_{i,e}(y\setminus w)$. Including the columns at
$j$ itself and using contractivity of the coefficient restriction
and filter in \eqref{if:cover} gives
\begin{equation}\label{if:finalcover}
 P_j^e\preceq\frac{8}{\tau_0}\!
       \sum_{i\le j,\,r\le e} L_{ij}^r(L_{ij}^r)^*,
 \qquad L_{ij}^r=V_{ij}C_i^r\mathcal R_{i,r}(y\setminus y_i),
\end{equation}
where $y_i$ denotes the exterior assignment of $i$.

All the requested inclusions become exact since on each tested
difference $\|Q_i^r B'\|\le M_{\rm inc}^{-1/2}$. In particular the
restriction of $P_j^e$ to one new internal label belongs to
$P_{j'}^{e+J}$ when the target level exists, where $j'$ adds
this label to the tag. To see this apply the mask to the columns
in \eqref{if:finalcover}. If the label is already recorded at
$i$, use the assignment splitting and transport. Otherwise
first restrict at $i$ by the second request and then transport.
The change of normalization of the link is a scalar. Also, for
a nonempty exterior difference on $f$ the correction in the
transport to $w+z+f$ uses
\[
                \sum_{c\subseteq z}\Delta_{i,e,c+f}.
\]
By the third request, transport and nesting, its image there
belongs to $P_{S,w+z+f}^{\,e-2J|f|}$. This uses the full
difference, including the terms with $c\ne\varnothing$.

Finally use $P_i^{Jl}$ at array level $l$. Take
\[
        p_i^l=q_i n^{-\gamma l},\qquad
        \mathcal C_i^l=\left[C_i^e\right]_{e\le Jl}.
\]
This is the column denoted by $C_i^l$ in Section~\ref{sec:localinput}.
Its branches have orthogonal output spaces, so it is a contraction.
Group the private blocks with $J(l-1)<e\le Jl$ as the private
block at $l$. These choices give exactly the level changes
$+1$ and $-2|f|$ and the cover \eqref{if:finalcover}.
We explain how the common bases pass to these levels.
In a finite approximation, order the groups by decreasing $l$
and within one level put predecessors first. A column born at
$(i,e)$ uses, besides its pivot, private coordinates born only at
indices $j\le i$ and steps $f\ge e$. The pivot matrix is therefore
triangular in the new order of groups. Its diagonal block at
$(i,l)$ is itself triangular with unit diagonal in the old order.
Multiply the columns there by the inverse of this block, separately
on each assignment. They are transported together and always occur
as a whole in the new sublists. This gives identity diagonal
blocks without changing any of the spaces.

The rank of the part of the new private block outside its pure intersection is bounded by the
sum of $u_i(e)$ over its group. The rank of the concatenated
columns after removing the private axes at this index through
$l$ is at most $\sum_{e\le Jl}y_i(e)$. Thus their total cost
at prices $p_i^l$ is at most $u(I)+2Y(I)$, since
\[
       \sum_{l:\ Jl\ge e}p_i^l\le
                 (1-n^{-\gamma})^{-1}\omega_{i,e}.
\]
The same comparison gives the physical row bound with an
extra factor two. All bounds by ranks pass to limits since
rank can only drop there.

For $a=(S,z)$ write $D_{a,u,v}$ for the projection onto its
private block at product level $u$ with fixed label assignment
$v$ on $S$. For $l<u$,
\begin{equation}\label{op:inactive}
 p_j^l\|D_{a,u,v}\mathcal C_j^l\|^2
          \le n^{D-|S|} P^{c_S}.
\end{equation}
Indeed every step $t$ in this private block has $t>Jl$.
For one such step, the squared norm after multiplying by $p_j^l$
is at most $2\omega_{a,t}/\kappa_0$ by \eqref{eq:aptest},
since $p_j^l\le\omega_{j,r}$ for $r\le Jl$. Use
\eqref{eq:appriced} and sum over the at most $J$ steps.

\begin{proof}[Conclusion of the proof of Lemma~\ref{lem:local}]
Use the connected family just obtained, keeping the systems at
the levels $Jl$. Write $p_i^l=q_i n^{-\gamma l}$.
The price bound \eqref{eq:weakprice} follows from the choice
of $L$, and \eqref{eq:apomit} follows from \eqref{eq:appriced}.
The counts and the approximation by bases were proved in
Section~\ref{sec:births}. The preceding argument gives the
inclusions, including the restrictions to new labels and the
differences of the corrections. By \eqref{if:finalcover} and
\eqref{ang:spread} we have \eqref{eq:arrcover}, increasing $b_0$
by a polynomial in $\log n$ for the number of branches. The
rank bound follows from the total cost just calculated, the
physical row estimate from $2B\le n^{D/10}$ and the private
row estimate from \eqref{op:inactive}.

At the final parameter the first request gives the source space
multiplied on each row by $t_x$. Reflect the physical coordinates
with negative $t_x$, and put $w(x)=t_x^2$. The mass estimate for
clipped rows gives $\mu\{w<1\}\le n^{-.05D}$. Unused physical
rows have weight zero. Finally the projections themselves form a connected family.
To see this take the full preimage of the connected set in the
finite quotient. If its projection to the systems of subspaces
were disconnected, pull back a separation and take the side
containing the pure system. It contains an entire orbit, since
all choices of signs and frames there give the same pure
projections. Intersect its translates under the finite group.
This gives a nonempty proper invariant set both open and closed
in the preimage, contradicting connectedness in the quotient.
In particular the final signs can be chosen as above.
\end{proof}

\clearpage
\section{A parity lemma for rational parametrizations}\label{app:parity}

We give a self-contained variant of Leray--Schauder
continuation~\cite[Secs.~15--16]{LS} allowing any number of rational
formulas for orthogonal projections to fail at the same point.

\begin{lemma}\label{lem:parity}
Let $X$ be the Euclidean closure of a relatively open smooth locus
covered by finitely many rational charts of dimension $m+1$. More precisely,
each parametrization and its inverse are rational, with the chart
conditions given by nonvanishing denominators and minors.
All interior real points of the charts are included. The charts
are products with a free coordinate $s$ ranging from $0$ to $1$,
and compact bounds are placed on the
other variables. Form the closure before imposing these bounds,
and work away from the auxiliary boundaries. Assume the resulting
space is compact. A finite group acts by polynomial maps preserving
$s$ and the smooth locus. Let $F$ be a continuous equivariant
section of a rank $m$ Euclidean bundle, given by a polynomial
matrix of orthogonal projections in the ambient coordinates.
The group identifications of the fibers are polynomial isometries.

Assume the zeros are free, avoid the auxiliary boundaries, and at
$s=0$ consist of an odd number of orbits of regular zeros on the
smooth locus. Regularity means that $F$ is continuously
differentiable near these zeros with invertible differential on
the initial slice. Then some connected component of the zeros
modulo the group meets both ends.
\end{lemma}

\begin{proof}
Embed the base by $x\mapsto (g x)_g$, so the group acts
orthogonally, by coordinate permutations. Suppose there is no such
component. In the compact quotient, take all zeros reachable from
the initial ones by finite chains of zeros of step less than
$\eta$. For some $\eta>0$ these avoid the final slice. Otherwise
a Hausdorff limit of chains with step tending to zero would be a
connected compact set meeting both slices. To see this, extract
a subsequence meeting the same boxes of successively finer
finite grids. Two disjoint compact parts of the limit would have
positive separation. The reachable set is separated by at least
$\eta$ from the other zeros. Lift it and take a small invariant
closed neighborhood $U$ avoiding the final slice, the auxiliary
boundaries and all nonfree points, with no zeros on its relative
frontier.

Write $\Pi(x)$ for the bundle projection and $L_g(x)$ for the
isometry from the fiber at $x$ to that at $gx$, extended by zero
on its orthogonal complement. Perturb to a polynomial section
\[
 F_p(x)=\frac1{|G|}\sum_{g\in G} L_g(x)^*p(gx).
\]
The vector polynomial $p$ can approximate $F$ uniformly on $U$
and in $C^1$ near the initial zeros. Indeed extend there in local
coordinates, and away from these zeros use a smooth partition
of unity with constants on sufficiently small balls. Approximate
the resulting differentiable function on a box by Bernstein polynomials.
The derivative convergence follows since the derivatives are
Bernstein averages of first difference quotients. Averaging as
displayed preserves the approximation. In particular the initial
number of orbits stays odd and there is no zero on the relative
frontier. Use all monomials up to some degree at least $|G|-1$.
At every free point, evaluation of the section has rank $m$
as a linear function of its coefficients, by interpolation on
the finite orbit. This also holds over $\mathbb C$, wherever
the orbit is free and the bundle identities hold. In polynomial
identities we extend transpose over the complex numbers without
conjugation.

Here are details of the generic choice and the behavior at the
frontier of the charts. Fix a countable real field $k$ containing
the coefficients of all the charts, actions and bundle formulas.
Choose the coefficients $\theta$ of $p$ algebraically independent
over $k$ in the required open set. In complex space take the union
$Y$ of the algebraic closures of the charts, each defined by all
polynomial identities of its parametrization over $k$.
It contains $X$. A point $x$ of $Y$ has transcendence degree at
most $m+1$ over $k$, since any $m+2$ rational functions of $m+1$
parameters are algebraically dependent. At degree $m+1$ the point
belongs to a chart. Indeed, choose $m+1$ algebraically independent
coordinates of the point. A polynomial not identically zero in
the parametrization is algebraic over the field of the corresponding
coordinate functions. Its minimal polynomial has nonzero constant
term. Clearing denominators shows it cannot vanish at $x$.
This applies to the inverse formulas and all chart conditions.

At a free complex zero of $F_p$ on $Y$ we have
\[
 \operatorname{trdeg}_{k(\theta)}x
 \le \operatorname{trdeg}_k x-m\le 1.
\]
The first inequality follows by solving for $m$ coefficients of
$p$ in terms of $x$ and the others. In particular, the free zeros
outside the charts are algebraic over $k(\theta)$, and there are
only finitely many of them. We recall the elementary justification
of finiteness. If a set defined by polynomial equalities and
nonvanishings over a countable field in $\mathbb C$ has infinitely
many points, take a sequence with one coordinate taking distinct
values. Pass diagonally to a subsequence on which each polynomial
over the field eventually always vanishes or never vanishes. The
eventually vanishing polynomials form a prime ideal. The fraction
field of the quotient embeds into $\mathbb C$ over the original
field, by choosing an independent transcendence basis and extending
algebraically. The resulting point satisfies the same conditions
and its selected coordinate is transcendental. Apply this argument
on each chart closure, setting the product of the required
denominators and minors to zero, and expressing freeness by
nonvanishing of one coordinate difference per group element.

At every free zero in a smooth chart the differential in the
base variables has full rank. For each coefficient of $p$ extend
the corresponding partial derivative over $k$ to the field
$k(\theta,x)$, setting it zero on a further transcendence basis
and differentiating minimal polynomials to extend algebraically.
This is possible in characteristic zero, since irreducible
polynomials have no repeated roots. Differentiating $F_p(x)=0$
now puts every coefficient derivative in the image of the base
differential, using the rational chart for $x$. These derivatives
span the fiber. The same argument at a fixed algebraic value
of $s$ gives transversality on that slice.

At an exceptional real zero $a$ in $U$ we need the analogue of
Sullivan's parity theorem for real analytic curves~\cite[p.~166]{Sullivan}.
We show directly that a small sphere about $a$ of generic squared radius
meets the real zero set transversely in an even number of points.
Write $k'=k(\theta,a)$ and add the
polynomial equation
\[
                  \sum_i (x_i-a_i)^2=t .
\]
For $t$ transcendental over $k'$, at any free complex solution on
$Y$ the coordinates $x$ must be algebraic over $k'(t)$ by the
transcendence degree estimate. Thus there are only finitely many
solutions, and all are in the charts. Differentiation with respect
to $t$, fixing $k'$, gives transversality as above.

View these finitely many solutions as tuples of algebraic functions
of an indeterminate $t$. They give all solutions at every other
transcendental value by the field isomorphism on algebraic closures.
On a small punctured complex disk they form a locally continuous
list, possibly permuted on going around zero. Indeed take the
finite extension of $k'(t)$ generated by the coordinates of all
solutions. Each embedding permutes the list since it preserves
the defining equations and nonvanishings. This extension has one
primitive element, since a generic linear combination of generators
separates all its embeddings. There are as many embeddings as the
degree by counting roots at successive simple extensions.
Use this element and
avoid the zeros and poles of the discriminant of its minimal
polynomial and the finitely many denominators in the coordinate
formulas. Simple roots continue locally by the implicit function
theorem. We may also avoid collisions of distinct tuples by
excluding the zeros of the field norm of one nonzero coordinate
difference for each pair. There are only finitely many possible
finite limits of these tuples at zero. For each coordinate clear
denominators in its polynomial equation and divide out the largest
common power of $t$. Any finite limit solves the resulting nonzero
polynomial at $t=0$.

Choose a small complex ball around $a$ whose boundary misses
all such limits, and shrink the disk once more. The number of
tuples in the ball is constant on this punctured disk. At negative
real transcendental $t$ the solutions occur in conjugate pairs,
so the number is even. At positive real transcendental $t$
the nonreal ones again pair off. For sufficiently small such $t$,
the remaining points are exactly the real intersection with our
sphere. Indeed all are in the smooth charts, and $a$ is away
from every boundary. This proves the assertion.

Remove disjoint small open balls as above around all exceptional
zeros in $U$, using equal radii on each orbit. What remains
of the zero set in $U$ is a compact smooth one-dimensional
manifold with boundary, and so is its free finite quotient.
Each orbit of removed balls contributes an even number of
boundary points to the quotient. The initial slice contributes
an odd number. This contradicts the fact that the boundary of a
compact one-dimensional manifold has even cardinality. Indeed
cover it by finitely many interval charts with compact closures,
cut at the chart ends and at the boundary, and count the ends
of the resulting finitely many arcs.
\end{proof}

\paragraph{Rationality in the application.}
Record an ordered orthonormal frame by its rank-one orthogonal
projections, one at a time. Each line is taken in the complement
of its predecessors. A basis of this complement is given by
a maximal independent sublist of the columns of its projection.
Choose one nonzero basis coefficient of the desired line and
normalize it to one. The remaining coefficients are free and
the projection onto a representative $v$ is $vv^*/(v^*v)$.
The inverse uses only ratios, so these are rational charts.
All other variable linear spaces can likewise use bases selected
by minors. The graph and relation projections are rational on
the locus of full ranks. Reflections in lines are polynomial in
their projections, and their extensions to the successive copies
are given by the same matrices on the copied coordinates.
Include the projections defining the residual spaces among the
recorded coordinates. The bundle hypotheses then hold even
though no algebraicity of the original residuals is needed.

\paragraph{An initial local index.}
One can replace regularity in the lemma by a homotopy of the
initial equations supported in open chart neighborhoods containing
all initial zeros. It suffices that the homotopy avoid zeros on
their boundaries and end with an odd number of regular orbits.
Indeed attach the homotopy on $-1\le s\le0$ and apply the lemma
after rescaling, keeping the homotopy constant near $-1$.
In local coordinates one may carry it out on
smaller balls and use a cutoff in collars where the entire
homotopy is zero-free. The charts in our application are products
with the parameter interval. A chain joining the ends contains
a tail after its last negative parameter, and a Hausdorff limit
of such tails gives a connected set meeting $0$ and $1$ in the
original equations. For continuous triangular equations
$x_j=f_j(x_1,\ldots,x_{j-1})$ this modification is immediate.
Replace each right side in turn by its value at the solution,
using linear interpolation and beginning with the last one.
All zeros are unchanged. If an invertible smooth last equation
depends on the preceding variables, freeze that dependence first
by the same interpolation.

\clearpage
\pdfbookmark[1]{Index of notation}{notation}
\phantomsection\label{sec:notation}
\markboth{Index of notation}{}
\section*{Index of notation}
\begingroup
\small
\newcommand{\symline}[3]{$#1$&#2&\pageref{#3}\\}
\renewcommand{\arraystretch}{1.12}
\noindent\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}lr@{}}
\textsc{Symbol}&\textsc{Use in the proof}&\textit{Page}\\[2pt]
\symline{n,K,p}{Labels per position, number of positions, edge probability}{thm:main}
\symline{P,N}{Reciprocal edge probability and $\log_P n$}{sec:reading}
\symline{\chi,\xi,\eta}{Normalized edge indicator and its two centered forms}{eq:site}
\symline{D_z}{Mask requiring the assignment $z$}{sec:reading}
\symline{A_Y,L_Y}{Exclusion mask and weight at a reading of $Y$}{eq:links}
\symline{\mD_s[I]}{Truncated density with $I$ required in the cover}{eq:trunc}
\symline{K_Y}{Residual polynomial after reading $Y$}{eq:read}
\symline{h,k,s}{Number of blocks, maximum block size, cutoff for readings}{eq:cost}
\symline{J_{ad},\readmap_a}{Transport from $a$ to $d$ and evaluation at $a$}{eq:pull}
\symline{H_a,P_{ad}}{Array space at $a$ and projection for reading $d$ next}{eq:cons}
\symline{\mC,M}{Consistent arrays and the matrix of truncated pairings}{eq:matrix}
\symline{D,A_*,m}{Input budget, extra restrictions and width}{eq:scales}
\symline{i=(T,w)}{Internal tag and exterior assignment in one block}{sec:localinput}
\symline{V^T_{w,y}}{Normalized transport to exterior assignment $y$}{eq:normalV}
\symline{P_i^l,R_i^l}{Local space and private block introduced at level $l$}{eq:column}
\symline{C_i^l,\mathcal R,U^l_{T,w;y}}{Original column, correction and corrected transport}{eq:column}
\symline{p_i^l,B_i^l}{Price and private directions charged to it}{eq:weakprice}
\symline{t(l)}{Width allowance at level $l$ after pruning}{sec:arrprune}
\symline{\varphi(\ell),W}{Charge of a level tuple and map testing consistency}{eq:arrslots}
\symline{E,Q}{Coefficient space and map to the corrected array}{eq:arrQ}
\symline{K_i}{Gram matrix of the columns of a block}{sec:ag2}
\symline{G_i^j,\mathcal F_\ell,r_0}{Gram after removing earlier levels, test space and count}{eq:arrgrade}
\symline{r}{Alternating sum giving the dimension of $\mC$}{sec:apsigns}
\symline{N_y}{Positive matrix used to correct a link}{ang:inverse}
\symline{B[\beta],X_\beta}{Remainder of a Gram matrix and its positive test}{wi:two}
\symline{W_T}{Stack of maps through an intermediate assignment}{wi:W}
\symline{q_i,\omega_{i,e}}{Index price and price at the finer step $e$}{sec:prices}
\symline{J,\beta}{Steps per level and price ratio between steps}{sec:prices}
\symline{Q_i^e,H_i^e}{Consecutive differences above and below step $e$}{eq:birth-layers}
\symline{\mathcal B_i^e,W_i^e,G_i^e}{Earlier coefficient space and the two auxiliary maps}{if:dim}
\symline{E_j,\Omega_j}{Matrix detecting a reducing summand and its support}{sec:detectors}
\end{tabular*}
\endgroup
\clearpage
\pdfbookmark[1]{References}{biblio}
\phantomsection\label{sec:references}
\renewcommand{\bibsection}{\section*{\refname}\markboth{\refname}{}}
\renewcommand{\bibfont}{\small}
\setlength{\bibsep}{5pt}
\bibliographystyle{abbrvnat}
\bibliography{references}
\end{document}